\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
 pdftitle={Density, excluded subgraphs and rigidity of Diophantine graphs},
 pdfauthor={Gerg\H{o} Batta, Lajos Hajdu, Andr\'as Pongr\'acz},
 pdfsubject={Explicit bipartite exclusions, edge density, induced wheels, chromatic examples, and rigidity},
 pdfkeywords={Diophantine graphs, edge density, chromatic number, rigidity, first-order definability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{computation}[theorem]{Reported computation}
\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\newcommand{\Dinf}{\mathfrak D}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\disc}{disc}
\newcommand{\HexagonManuscriptOnly}{}

\newcommand{\CoauthorSourceAvailability}{%
\ifdefined\HexagonManuscriptOnly
The source archive for this version contains the manuscript only.
Executable programs and certificate data belong to a separate computational
supplement. The accompanying \path{COMPUTATIONAL_SUPPLEMENT.txt} records
its package name, any supplied public location, and the availability of
the original search files.
\else
The computational supplement reserves
\path{supplement/coauthor_searches/} for the original files supplied by
the coauthors. In this distribution,
\IfFileExists{supplement/coauthor_searches/wheels.py}
 {\texttt{wheels.py} is included}{\texttt{wheels.py} has not yet been supplied};
\IfFileExists{supplement/coauthor_searches/verify.py}
 {\texttt{verify.py} is included}{\texttt{verify.py} has not yet been supplied}; and
\IfFileExists{supplement/coauthor_searches/audit_source.py}
 {\texttt{audit\_source.py} is included}{\texttt{audit\_source.py} has not yet been supplied}.
The availability record is \path{COMPUTATIONAL_SUPPLEMENT.txt}.
\fi
The original verification and source-audit programs are distinct from
\path{supplement/bipartite/verify.py}, which reconstructs the integer
certificates in Appendix~\ref{bip:app:cert}. The three named files alone
are not asserted to contain all programs, input data, or run logs needed
to reproduce the reported large searches. Their availability does not
assert that those searches have been rerun.
}

\title{Density, excluded subgraphs and rigidity of Diophantine graphs}
\author{Gerg\H{o} Batta\textsuperscript{1}\qquad
Lajos Hajdu\textsuperscript{1,2}\qquad
Andr\'as Pongr\'acz\textsuperscript{1}\\[5pt]
\small\textsuperscript{1}Institute of Mathematics, University of Debrecen\\
\small 4032 Debrecen, Egyetem t\'er 1, Hungary\\[2pt]
\small\textsuperscript{2}HUN-REN DE Equations, Functions, Curves and their Applications Research Group\\[4pt]
\small A. Pongr\'acz: ORCID \href{https://orcid.org/0000-0002-2771-8974}{0000-0002-2771-8974}}
\date{20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\mathfrak D$ be the graph on the positive integers in which
distinct $a,b$ are adjacent when $ab+1$ is an integer square.
We establish finite extremal restrictions and effective definability
for this graph. No finite subgraph contains any of
$K_{8,8}$, $K_{7,10}$, $K_{6,13}$, $K_{5,24}$, or $K_{4,133}$.
Consequently every $n$-vertex subgraph has at most
$\tfrac12 132^{1/4}n^{7/4}+\tfrac32n$ edges. The exclusions follow
from integer determinants, divided differences, and simultaneous
Diophantine approximation, giving an explicit constant independently
of uniform Mordell. In the opposite direction, for every
$\varepsilon>0$ and every sufficiently large prescribed $n$, we
construct an induced $n$-vertex subgraph with more than
$n(\log n)^{2-\varepsilon}$ edges, improving the earlier exponent
$2\log2$ by a mixed moment that weights both endpoints of an edge.
We also prove that every vertex of $\mathfrak D$ has an effectively
constructible parameter-free first-order definition using only
adjacency and equality. Each vertex admits definitions with four
alternating quantifier blocks, starting with either quantifier type;
in particular, $\mathfrak D$ is rigid. Finally, we construct induced
wheels of every rim length at least five; together with the classical
four-vertex clique, these leave the square pyramid as the only
unresolved wheel case.
\end{abstract}


\tableofcontents
\section{Introduction}\label{sec:introduction}

\subsection{The square relation and its graph}
Let $\N=\{1,2,\ldots\}$, and let $\Dinf=(\N,E)$ be the infinite
simple graph in which distinct positive integers $a,b$ are adjacent
when $ab+1$ is an integer square. For a finite set $V\subset\N$, write
$D(V)$ for the induced graph on $V$, called its \emph{Diophantine graph}.
We study the structure imposed
by this arithmetic relation, both on finite sets of integers and on
$\N$ as a whole. How many edges can $D(V)$ have, independently of the
magnitudes of its labels? Which finite configurations can occur?
Does adjacency alone distinguish every individual integer in $\Dinf$?

Our main results give explicit forbidden complete bipartite subgraphs,
a lower edge bound with logarithmic exponent arbitrarily close to two,
and an effective parameter-free definition of every vertex of $\Dinf$.
The last result implies that $\Dinf$ has no nonidentity automorphism.
We also construct all induced wheels except possibly the square
pyramid. The finite extremal results and the infinite-graph definability
result address different aspects of the same relation; their proofs
are independent. We state them first, then discuss the surrounding
literature and the additional finite configurations.

A \emph{Diophantine $m$-tuple} is a set of $m$ distinct positive
integers for which every product of two distinct elements, increased
by $1$, is an integer square. Thus these tuples are precisely the
cliques of $\Dinf$, where a clique is a set of mutually adjacent
vertices. We write $K_m$ for the complete graph on $m$ vertices.
The classical example $\{1,3,8,120\}$ is a quadruple.
Baker and Davenport \cite{BakerDavenport} proved that $120$ is the
only positive integer extending $\{1,3,8\}$ to a quadruple;
Dujella and Peth\H{o} \cite{DujellaPetho} excluded a quintuple
containing $\{1,3\}$. Dujella \cite{DujellaQuintuples} proved
that there are no sextuples and only finitely many quintuples,
and He, Togb\'e and Ziegler \cite{HTZ} subsequently excluded
quintuples. Four is therefore the largest possible clique size.
Dujella's monograph \cite{DujellaBook} treats this history and the
associated Diophantine methods. Batta, Hajdu and Pongr\'acz
\cite{BHP} initiated a systematic study of the graph relation,
including prescribed extensions, representability, edge counts,
and chromatic numbers. The present paper develops the structure
beyond the restriction on cliques.

We write $e(G)$ for the number of edges of a finite graph $G$, and set
\[
 F(n)=\max\{e(D(V)):V\subset\N,\ |V|=n\}\qquad(n\in\N).
\]
This maximum exists because the possible edge counts form a nonempty
subset of $\{0,1,\ldots,\binom n2\}$. The labels themselves are
unbounded. Here \emph{edge density} means $e(G)/|V(G)|$, half the
average degree, rather than the proportion $e(G)/\binom{|V(G)|}{2}$
of possible edges present.

Unless a base is displayed, logarithms are natural. For nonnegative
functions of a parameter tending to infinity, $f\ll g$ means
$f\le Cg$ with a constant independent of that parameter;
$f\gg g$ means $g\ll f$, and $f\asymp g$ means both.
Subscripts record allowed dependence on fixed parameters.
The notation $O(g)$ denotes an absolute-value bound by a constant
times $g$, and $o(g)$ denotes a quantity whose ratio to $g$ tends
to zero. Unless otherwise indicated, statements involving $X$ hold
for all sufficiently large positive real $X$.

\subsection{Uniform exclusions and extremal edge counts}
For positive integers $s,t$, the complete bipartite graph $K_{s,t}$
has two disjoint vertex classes of sizes $s$ and $t$, with every
possible edge between them. To contain it as a subgraph requires
all cross-edges, with no restriction on edges within either class.
Our first theorem gives exclusions uniform in all integer labels.

\begin{theorem}\label{thm:explicit-upper-intro}
No Diophantine graph contains any of
\[
 K_{8,8},\qquad K_{7,10},\qquad K_{6,13},\qquad
 K_{5,24},\qquad K_{4,133}
\]
as a subgraph. Consequently, for every integer $n\ge1$,
\begin{equation}\label{eq:upper-bound-intro}
 F(n)\le\frac{132^{1/4}}2 n^{7/4}+\frac32 n.
\end{equation}
\end{theorem}

For comparison, Bugeaud and Gyarmati
\cite[Theorem~2]{BugeaudGyarmati} obtained $F(n)\le0.4n^2$.
Combining the nonexistence of Diophantine quintuples \cite{HTZ}
with Tur\'an's theorem \cite{Turan}, Batta, Hajdu and Pongr\'acz
\cite[Theorem~2.4]{BHP} obtained $F(n)\le3n^2/8$ and asked
whether $F(n)=o(n^2)$.

The exclusions concern subgraphs, not only induced subgraphs: no
conditions are imposed within either bipartite class. In particular,
they answer negatively the question in
\cite[Problem~6.5 in the arXiv version]{BHP} whether all $K_{t,t}$
can occur. The proof in Section~\ref{bip:sec:intro} combines lower
bounds for nonzero integer determinants, growth estimates from
divided differences, and an upper bound from Bennett's simultaneous
approximation theorem \cite{Bennett}. The bound $132$ is explicit
and uses no uniform Mordell theorem. The elementary
K\H{o}v\'ari--S\'os--Tur\'an count \cite{KST} gives
\eqref{eq:upper-bound-intro} from the exclusion of $K_{4,133}$.
The structural point is that a sufficiently large array of square
roots of products cannot satisfy both the integer-determinant lower
bounds and the approximation upper bounds. This restricts the sizes
of the two vertex classes without bounding their integer labels.

The exponent $7/4$ and the four-common-neighbor strategy already
occur in Pineda Montoya
\cite[Lemma~10.1 and the proof of Theorem~10.2]{PinedaMontoya},
under the uniformity hypotheses used there, via uniform Mordell in
genus five. A genus-two quotient construction
of Stoll \cite[Section~7]{Stoll} also yields this exponent from
genus-two uniformity, with an unspecified constant. We give that
complete comparison in Appendix~\ref{sec:edge-upper}, using the
arithmetic input of \cite{AACUniform}. The contribution of
Theorem~\ref{thm:explicit-upper-intro} is the explicit list of
excluded subgraphs and the resulting numerical edge estimate,
proved without that geometric uniformity input.

Our lower-bound result concerns the opposite direction: constructing
many edges on a prescribed number of vertices.

Dujella's interval count \cite[Theorem~1]{Dujella}, stated below in
\eqref{eq:interval-edges}, gives
$F(n)\gg n\log n$. Batta, Hajdu and Pongr\'acz
\cite[Theorem~2.3]{BHP} improved this by showing that, for every
$\varepsilon>0$, there are arbitrarily large $n$ for which
\begin{equation}\label{eq:old-bound}
 F(n)>n(\log n)^{2\log2-\varepsilon}.
\end{equation}
Their argument retains a small set of integers with many distinct
prime factors while retaining asymptotically all the edges of an
initial interval. They also explicitly propose exploring
prime-factor ranges beyond those in which almost all edges survive
\cite[Section~4.1]{BHP}. Our construction pursues that direction
by estimating an edge count that weights both endpoints, rather
than estimating the degrees of discarded vertices separately.

\begin{theorem}\label{thm:main}
For every real $\varepsilon>0$ there is a positive integer
$n_0=n_0(\varepsilon)$ such that, for every integer $n\ge n_0$, there
is a set $V\subset\N$ of cardinality $n$ satisfying
\[
 e(D(V))>n(\log n)^{2-\varepsilon}.
\]
\end{theorem}

Thus the exponent $2\log2$ in \eqref{eq:old-bound} can be replaced by
$2$, and the lower bound holds for every sufficiently large prescribed
number of vertices. Theorem~\ref{thm:main} does not assert a bound
$F(n)\ge c n(\log n)^2$ with a fixed $c>0$.

We give an explicit description of the selected vertices. For an
integer $a\ge1$, let $\omega(a)$ be the number of its distinct prime
divisors, with $\omega(1)=0$. For a fixed sufficiently small
$\delta>0$, the initial sets used in the proof are
\begin{equation}\label{eq:selected-vertices-intro}
 V_X(\delta)=\{a\in\N:a\le7X,\
 (4-\delta)\log\log X<\omega(a)<(4+\delta)\log\log X\}.
\end{equation}
These are asymptotic constructions; the proof supplies no small
numerical threshold for $X$. At the end of the proof we choose $X$
as a function of a prescribed $n$ and add vertices if needed to obtain
exactly $n$ labels; adding vertices cannot remove existing edges.

Here is the organization of the density argument. After stating the
analytic input in Section~\ref{sec:preliminaries}, we construct a
family $\HH_X$ of ordered Diophantine edges in
Section~\ref{sec:construction}. The mixed moment
$W_X(s,t)$, defined there, weights an edge $(a,b)$ by
$s^{\omega(a)}t^{\omega(b)}$. Section~\ref{sec:lower} proves
$W_X(2,2)\gg X(\log X)^5$ by elementary counting.
Section~\ref{sec:upper} applies the uniform short-sum theorem of
Nair and Tenenbaum \cite{NT} to prove
$W_X(s,t)\ll X(\log X)^{2s+2t-3}$ for $s,t$ near $2$.
Section~\ref{sec:extraction} shows that the two estimates force a
positive proportion of the total edge weight to lie on edges with both
endpoints in \eqref{eq:selected-vertices-intro}; removing the weights then
proves Theorem~\ref{thm:main}. The coprimality estimates needed for
the lower bound, and the coefficient uniformity needed for the upper
bound, are proved or verified explicitly. The independent upper-bound argument in Section~\ref{bip:sec:intro}
proves Theorem~\ref{thm:explicit-upper-intro}. Its asymmetric exclusions
are checked by explicit positive integer combinations of proved
inequalities, recorded in Appendix~\ref{bip:app:cert}. The full
geometric comparison is relegated to Appendix~\ref{sec:edge-upper}.

\subsection{Effective definability and rigidity}
\label{sec:infinite-intro}
The ambient graph $\Dinf$ also has an arithmetic structure detectable
from adjacency alone. A \emph{parameter-free first-order formula}
in its graph language is a finite formula built from equality and
$E$, Boolean connectives, and quantifiers over vertices, with no named
integer constants and no arithmetic operations. Such a formula
$\theta(x)$ \emph{defines} a vertex $a$ if $a$ is its unique solution
in $\Dinf$. An \emph{automorphism} is a permutation of the vertex
set preserving adjacency and nonadjacency. A graph is \emph{rigid}
if its only automorphism is the identity.

\begin{theorem}\label{thm:pointwise}
There is an algorithm that, given $a\in\N$, constructs a parameter-free
first-order formula $\theta_a(x)$, using only equality and $E$, such that
\[
 \theta_a(b)\text{ holds in }\Dinf\quad\Longleftrightarrow\quad b=a
 \qquad(b\in\N).
\]
Consequently, $\Dinf$ is rigid.
\end{theorem}
The subscript $a$ specifies which finite formula the algorithm produces;
it is not a constant symbol inside that formula. This is an effective
\emph{pointwise} definability statement: a separate formula is produced
for each integer. In Proposition~\ref{prop:rigidity-prefix} we also
show that each definition can be constructed with four alternating
quantifier blocks, either $\exists\forall\exists\forall$ or
$\forall\exists\forall\exists$, followed by a quantifier-free formula.
The numbers of variables in the blocks may depend on $a$.
Thus the theorem strengthens rigidity from a restriction on symmetries
to an effective logical recovery of each individual integer.

The proof in Section~\ref{sec:rigidity} combines the unique-extension
theorem of Cipu, Fujita and Mignotte \cite[Theorem~1]{CFM} with the
prescribed-neighbor extension theorem of Batta, Hajdu and Pongr\'acz
\cite[Theorem~2.1(iii)]{BHP}. The former identifies two distinguished
paths inside filtered neighborhoods of $1$ and $2$. The latter, together
with effective finiteness of triple common neighborhoods
\cite[Proposition~2.2]{BHP}, isolates every other integer using finitely
many vertices of those paths. We give the effective finiteness argument
using the effective integral-point bounds of Baker \cite{BakerIntegral}
and the explicit version of Hajdu and Herendi \cite[Theorem~1]{HajduHerendi}.
These arithmetic extension and finiteness statements are the cited
inputs; the construction of parameter-free definitions from them is
our contribution. We are not aware of an earlier pointwise definability
or rigidity theorem for this infinite graph.

Theorem~\ref{thm:pointwise} permits effective removal of named numerical
constants from arbitrary first-order sentences about $\Dinf$
(Corollary~\ref{cor:rigidity-parameters}). Batta, Hajdu and Pongr\'acz
\cite[Problem~6.6]{BHP} ask whether one can decide if a given finite
graph is isomorphic to some $D(V)$. The theorem does not settle this
question: our definitions use universal quantifiers over the whole
infinite graph, whereas a finite graph representation is expressed by
existentially choosing its vertices. Constructing singleton definitions
also does not itself decide arbitrary first-order sentences in $\Dinf$.

\subsection{Induced wheels and restrictions on pyramids}
For an integer $m\ge3$, the \emph{wheel} $W_{m+1}$ consists of a
cycle of length $m$, called its \emph{rim}, and one further vertex
adjacent to every rim vertex, called its \emph{hub} or \emph{apex}.
An induced wheel has no extra edges between nonconsecutive rim
vertices. The \emph{pyramid} is $W_5$. We always require the five
integer labels to be distinct. Thus the absence of the two diagonals
of the rim is part of the representation problem.
An \emph{apex triangle} consists of the apex and the endpoints of
a rim edge; two such triangles are adjacent or opposite according
as their rim edges share a vertex or are disjoint.
Batta, Hajdu and Pongr\'acz \cite[Corollary~3.6]{BHP} proved that
every graph on at most five vertices other than $K_5$ and the pyramid
has a Diophantine representation. The exclusion of $K_5$ follows
from the nonexistence of Diophantine quintuples \cite{HTZ}; their
argument leaves the pyramid as the remaining case.

\begin{theorem}\label{thm:wheel-intro}
For $m=3$ and every integer $m\ge5$, there is a set $V$ of $m+1$
distinct positive integers such that $D(V)$ is isomorphic to $W_{m+1}$.
\end{theorem}

Section~\ref{wheel:sec:construct} gives the constructions and excludes
every unwanted chord. Its parametrization of neighbors of a hub
and regular-extension descent also lead to finite search reductions
for $W_5$. Those reductions do not prove unrestricted pyramid
nonexistence. We separate the reported large computations from
proofs and from computations reproduced in the supplied supplement.

When the apex is $1$, every rim label has the form $h^2-1$ with an
integer $h\ge2$. The following result rules out a particular family
of three-vertex paths on such a rim.

\begin{theorem}[Computer-assisted]\label{thm:apex-one-intro}
Let $s\ge3$ be an integer. The only positive integer $x$ for which
all three numbers
\[
 x+1,\qquad s(s-2)x+1,\qquad s(s+2)x+1
\]
are integer squares is $x=s^2-1$.
Consequently, an induced Diophantine pyramid with apex $1$ cannot
have $s(s-2),s^2-1,s(s+2)$ as three consecutive rim labels.
\end{theorem}

Section~\ref{sec:pyramids} proves this statement by parametrizing
the common neighbors of $s(s-2)$ and $s(s+2)$ with a second-order
integer recurrence. For large $s$, the explicit simultaneous
approximation theorem of Saradha and Sharma \cite[Theorem~1.1]{SaradhaSharma}
bounds the index of a possible additional square. For the remaining
parameters, a bound of Matveev \cite{Matveev}, in the form stated
in \cite[Theorem~9.4]{BMS}, followed by a
Baker--Davenport reduction \cite{BakerDavenport,DujellaPetho},
reduces the problem to finite checks. The accompanying supplement
contains the exact polynomial certificates and rigorous interval
checks needed for this computer-assisted proof.

For a Diophantine triple of positive integers $a,b,c$, its
\emph{lower regular completion} is
\[
 d_-(a,b,c)=a+b+c+2abc
       -2\sqrt{(ab+1)(ac+1)(bc+1)},
\]
where the square roots are positive. This is an integer; it can be
zero. We show in Section~\ref{sec:pyramids} that the excluded
configuration in Theorem~\ref{thm:apex-one-intro} is exactly that
of two adjacent apex triangles having lower regular completion zero.
Two \emph{opposite} such triangles give a different, two-parameter
system. We record its precise formulation and a nonadjacency
obstruction to a natural replacement in Section~\ref{sec:opposite-faces}.
Neither this formulation nor the obstruction proves nonexistence
in the opposite-face case. General pyramid nonexistence, including
the case of apex $1$, remains open here.

\subsection{Related arithmetic configurations}
One generalization replaces $ab+1$ by $ab+h$ and squares by $k$-th
powers. For a nonzero integer $h$, an integer $k\ge2$, and a finite
set $V\subset\N$, write $D_{h,k}(V)$ for the graph joining distinct
$a,b\in V$ when $ab+h=z^k$ for some $z\in\Z$. Thus
$D(V)=D_{1,2}(V)$. The complete subgraphs correspond to the usual
$(h,k)$-Diophantine tuples. Bugeaud and Dujella \cite{BugeaudDujella}
studied the higher-power version of Diophantus' problem, and Bugeaud
and Gyarmati \cite{BugeaudGyarmati} considered both higher powers and
conditions imposed on only some pairs. B\'erczes, Dujella, Hajdu and
Luca \cite{BDHL} further investigated shifted products that are
perfect powers, allowing the exponent to depend on the pair. Their
results distinguish fixing the shift and exponent from allowing
these parameters to vary with the construction.

Filipin and Hajdu \cite{FH} develop the general graph setting
$D_{h,k}(V)$ and study connectedness and sparsity on initial intervals.
For fixed $h\ne0$ and $k\ge3$, their Theorem~2.2 implies
\[
 e(D_{h,k}(\{1,\ldots,N\}))=o(N)\qquad(N\to\infty).
\]
This is very different from the square case: Dujella's count of
Diophantine pairs \cite[Theorem~1]{Dujella} gives
\begin{equation}\label{eq:interval-edges}
 e(D(\{1,\ldots,N\}))=\frac6{\pi^2}N\log N+O(N).
\end{equation}
Filipin and Hajdu also obtain graph representations with a common
shift for any prescribed finite family of graphs when sufficiently
large, varying exponents are allowed \cite[Theorem~2.4]{FH}.
The shift in that result depends on the family; it does not give
representations for the fixed square relation $ab+1=z^2$.

Bipartite conditions supply a further connection with extremal graph
theory. For finite sets $A,B\subset\N$ with at least two elements each, the
corresponding condition is that $ab+h$ be a $k$-th power of a positive
integer for every
$a\in A$ and $b\in B$. When $A$ and $B$ are disjoint, this gives a
complete bipartite subgraph of $D_{h,k}(A\cup B)$. There is no
requirement about pairs within either part, so this need not be an
\emph{induced} complete bipartite graph. Yip \cite{YipBipartite},
Croot and Yip \cite{CY26}, and Tsang and Yip \cite{TY26} obtain
bounds for such bipartite configurations, especially for higher
powers, together with applications to products of sets of integers.
For example, Croot and Yip \cite[Theorem~2.7]{CY26} prove that there
are absolute constants $C_1,C_2>0$ such that, if
$A,B\subset\{1,\ldots,N\}$ have this property,
$1\le |h|\le N$, and $2\le k\le5\log N$, then
\[
 |A|\le C_1\log\log N\quad\hbox{or}\quad
 |B|\le(\log N)^{C_2}.
\]
This includes squares but depends on the label bound $N$.
Tsang and Yip also give bounds for higher-power configurations
in which the elements of one part precede those of the other, and
apply related estimates to multiplicative Hilbert cubes: sets of
products $b_0b_1^{\epsilon_1}\cdots b_d^{\epsilon_d}$ with fixed
positive integers $b_0,\ldots,b_d$ and
$\epsilon_1,\ldots,\epsilon_d\in\{0,1\}$ \cite{TY26}.

To explain one application, for arbitrary sets $A,B\subset\N$ write
$AB=\{ab:a\in A,b\in B\}$.
A factorization of a set of shifted powers as $AB$ creates a
bipartite Diophantine configuration. Yip \cite[Theorem~1.3]{Yip26}
proves a stability form of multiplicative irreducibility: for fixed
$k\ge3$ and $h\ne0$, even changing $o(X^{1/k})$ elements up to $X$
in $\{z^k+h:z\in\N\}\cap\N$ cannot produce a set $AB$ with
$|A|,|B|\ge2$. Here the relevant cross-condition is that $ab-h$
be a $k$-th power. The square case remains outside this theorem.
A finite-field counterpart is developed by Kim, Yip and Yoo
\cite{KimYipYoo}, who study product decompositions of shifted
multiplicative subgroups and their applications to Diophantine tuples.

Over finite fields, the square relation permits a different range of
finite patterns. This provides a useful contrast with the uniform
restrictions over positive integers. Polynomial and hypergraph
versions make that contrast particularly explicit.
Let $q$ be an odd prime power, let $\mathbb F_q$
be the field with $q$ elements, let $r\ge2$, and let
$f\in\mathbb F_q[x_1,\ldots,x_r]$ be symmetric. An
\emph{$f$-Diophantine set} is a subset on which $f$ takes square
values, including zero, whenever its arguments are distinct. The associated
$r$-uniform hypergraph has vertex set $\mathbb F_q$ and an edge
for each $r$-element subset satisfying that condition.
For fixed $r$ and bounded polynomial degree, Kim, Yip and Yoo
\cite{KYY26} prove that these hypergraphs are quasi-random as
$q\to\infty$, under explicit admissibility hypotheses on $f$.
Here quasi-randomness means that every fixed induced hypergraph
has the leading-order count predicted by independent edges of
probability $1/2$. In particular, for $f=x_1\cdots x_r+1$ and fixed integers
$m\ge r\ge2$, they obtain
\[
 \frac{q^m}{m!\,2^{\binom mr}}+o(q^m)
\]
$f$-Diophantine sets of size $m$ as $q$ tends to infinity through odd prime powers
\cite[Corollary~1.6]{KYY26}. This is the count predicted by choosing
each $r$-element edge independently with probability $1/2$.
Here $r$ is the number of variables, not a perfect-power exponent,
and being a square is a condition in $\mathbb F_q$, not in $\Z$.
For $r=2$ over prime fields, the corresponding asymptotic was
proved earlier by Dujella and Kazalicki \cite[Section~6]{DK}; allowing
the vertex $0$ changes their count by only $O_m(q^{m-1})$. Thus finite fields
admit Diophantine sets of every fixed size once the field is
sufficiently large, in contrast to the bound of four over the
positive integers.

These variants also motivate extremal questions for incomplete
configurations. Croot and Yip \cite[Question~2.4]{CY26} ask for
bounds when a prescribed positive proportion of pairs have their
shifted product a $k$-th power. The K\H{o}v\'ari--S\'os--Tur\'an
theorem \cite{KST} connects such questions to forbidden bipartite
subgraphs: excluding a fixed $K_{s,t}$, with $2\le s\le t$, gives
an $O_{s,t}(n^{2-1/s})$ edge bound. For the fixed square relation,
Theorem~\ref{thm:explicit-upper-intro} provides explicit exclusions
independent of label height.

For three fixed positive integers $a<b<c$, Theorem~\ref{bip:three}
also bounds their common neighbors in terms of $c$, the roots of
$z^2\equiv1\pmod c$, and the sizes of those neighbors. These bounds
are label-dependent. Section~\ref{bip:sec:conditional} states a
separate uniform height hypothesis for binary quartics and proves
that it implies an absolute bound for triple common neighborhoods,
hence an $O(n^{5/3})$ edge bound. This implication is conditional;
the hypothesis is not used in any of our unconditional theorems.

\subsection{Finite chromatic examples}
The chromatic number $\chi(G)$ is the least number of colors in a
proper vertex coloring, meaning that adjacent vertices receive
different colors. The earlier paper \cite[Theorem~2.6]{BHP} gives
an 80-vertex Diophantine graph with chromatic number five.
In Section~\ref{sec:chromatic} we exhibit a 66-vertex example with
241 edges and the same chromatic number. We also give an 86-vertex
example with 336 edges that has chromatic number five but contains no
complete graph on four vertices (Theorem~\ref{thm:graph86}). Both
examples are vertex-critical: deleting any single vertex makes them
four-colorable. These finite computations are independent of the
analytic density argument. We specify the certificates and
verification method so that the claimed lower bounds on their
chromatic numbers can be checked without relying on a particular
satisfiability solver.

\paragraph{Organization and dependencies.}
The principal structural results come first: extremal edge counts,
explicit forbidden subgraphs, and effective definitions in the infinite graph. Sections~\ref{sec:preliminaries}--\ref{sec:extraction}
prove the lower density bound, and Section~\ref{bip:sec:intro} proves the
explicit bipartite exclusions and upper bound. Section~\ref{sec:rigidity}
then proves effective pointwise definability and rigidity. The wheel constructions,
pyramid search, and apex-one restrictions are grouped in
Sections~\ref{sec:wheels}--\ref{sec:opposite-faces}.
The finite chromatic examples follow in Section~\ref{sec:chromatic}.
The unconditional theorems do not use the reported large search runs or
the quartic-height hypothesis. The latter is assumed only in
Proposition~\ref{bip:cond}. The original large searches and their
artifacts are distinguished from the finite certificate checks below.
Appendix~\ref{bip:app:cert} contains the
finite integer combinations used in the bipartite proof;
Appendix~\ref{sec:edge-upper} gives an independent geometric comparison.

\paragraph{Computational material.}\label{sec:computational-material}
\CoauthorSourceAvailability

\section{Analytic and elementary preliminaries}\label{sec:preliminaries}
We first record the estimates used later and explain precisely the
uniformity required from the external short-sum theorem. For a prime
$p$, divisibility conditions below always refer to divisibility in
$\Z$. The functions $\phi(q)$ and $\Omega(q)$ denote, respectively,
Euler's totient function and the number of prime factors of $q$
counted with multiplicity. Thus $\omega(q)$ and $\Omega(q)$ need not
coincide. We use $\phi(1)=1$ and $\Omega(1)=0$. For a statement $E$,
$\ind_E$ denotes its indicator: one if $E$ is true and zero otherwise.

\subsection{Elementary harmonic estimates}
We use Mertens' estimates in the forms
\begin{equation}\label{eq:mertens}
 \sum_{p\le y}\frac1p=\log\log y+O(1),\qquad
 \prod_{p\le y}\left(1-\frac1p\right)\asymp\frac1{\log y}
 \quad(y\ge3).
\end{equation}
The products and sums here, and throughout the paper, are over primes
when the index is denoted by $p$; see \cite{Mertens}.

\begin{lemma}\label{lem:harmonic}
For real $Y\ge1$ and an integer $h\ge1$,
\[
 \sum_{\substack{Y\le m<2Y\\h\mid m}}\frac1m\le\frac2h.
\]
For real $1\le A<B$ and an integer $h\ge1$,
\[
 \sum_{\substack{A\le m\le B\\h\mid m}}\frac1m
 \le\frac{\log(B/A)+2}{h}.
\]
For each fixed positive integer $Q$, uniformly as $Y\to\infty$ and
$A\to\infty$ with $B>A$, one also has
\begin{align}
 \sum_{\substack{Y\le m<2Y\\(m,Q)=1}}\frac1m
 &=\frac{\phi(Q)}Q\log2+O_Q(Y^{-1}),\label{eq:rough-dyadic}\\
 \sum_{\substack{A\le m\le B\\(m,Q)=1}}\frac1m
 &=\frac{\phi(Q)}Q\log(B/A)+O_Q(A^{-1}).\label{eq:rough-wide}
\end{align}
Here $(m,Q)=1$ means that $m$ and $Q$ are coprime.
\end{lemma}
\begin{proof}
In the first sum write $m=hk$ and set $T=Y/h$. If $T<1/2$ the
sum over $k$ is empty; if $1/2\le T<1$ it has at most the term $k=1$.
For $T\ge1$, there are at most $T+1$ eligible integers and each
reciprocal is at most $1/T$. This proves the bound $2/h$.
For the second estimate apply the elementary inequality
$\sum_{U\le k\le V}1/k\le\log(V/U)+2$ when $U\ge1$.
If $A/h<1$, use $\sum_{k\le B/h}1/k\le1+\log(B/h)$ when the sum
is nonempty, and observe that $h>A$ implies $B/h<B/A$.

To prove the coprimality estimates, write
$\ind_{(m,Q)=1}=\sum_{d\mid(m,Q)}\mu(d)$, where $\mu(d)$ is the
M\"obius function: it is zero when $d$ has a repeated prime factor
and equals $(-1)^k$ when $d$ is a product of $k$ distinct primes.
For each divisor $d$ of the fixed integer $Q$, summing over multiples
of $d$ gives $(\log2)/d+O(1/Y)$ in the dyadic interval, and
$\log(B/A)/d+O(1/A)$ in the broad interval. Summing these finitely
many expressions and using
$\sum_{d\mid Q}\mu(d)/d=\phi(Q)/Q$ proves
\eqref{eq:rough-dyadic} and \eqref{eq:rough-wide}.
\end{proof}

\subsection{The Nair--Tenenbaum estimate}
For an integer polynomial $P\in\Z[T]$ and a positive integer $m$,
write
\[
 \rho_P(m)=|\{k\in\Z/m\Z:P(k)=0\text{ in }\Z/m\Z\}|.
\]
Let $\|P\|$ be the maximum of the absolute values of its coefficients.
The notation $\disc(P)$ denotes the polynomial discriminant,
with discriminant one for a linear polynomial. A polynomial has
\emph{no fixed prime divisor} when
$\rho_P(p)<p$ for every prime $p$. A nonnegative arithmetic function
$f$ is multiplicative when $f(1)=1$ and $f(mn)=f(m)f(n)$ whenever
$(m,n)=1$.

We state the part of \cite[Corollary~3]{NT} that we need, with the
constant dependencies supplied by \cite[Theorem~1]{NT}.
The restrictions on the arithmetic functions are included because
coefficient uniformity alone would not suffice.

\begin{theorem}[Nair--Tenenbaum, multiplicative special case]
\label{thm:NT}
Let $k\ge1$ be fixed, and let $Q_1,\ldots,Q_k\in\Z[T]$ be pairwise
coprime nonconstant polynomials over $\mathbb Q$ whose product $Q$ has no fixed
prime divisor. Set $g=\deg Q$. Let $Q^*$ be the product of the
distinct primitive irreducible factors of $Q$, and let
$D^*=\disc(Q^*)\ne0$. Define
\[
 D_{\mathrm{NT}}=
 \prod_{\substack{p^\nu\parallel |D^*|\\\rho_Q(p)\ne0}}p^\nu,
\]
where $p^\nu\parallel |D^*|$ means that $p^\nu$ divides $|D^*|$
but $p^{\nu+1}$ does not. An empty product is one.
Fix $A_0,B_0\ge1$, $0<\kappa<1/(8g^2)$ and $0<\tau\le1$.
Suppose that $f_1,\ldots,f_k$ are nonnegative multiplicative functions
satisfying, for all primes $p$, integers $\nu\ge1$ and integers $m\ge1$,
\[
 f_j(p^\nu)\le A_0^\nu,\qquad
 f_j(m)\le B_0m^{\kappa\tau/3}
 \quad(1\le j\le k).
\]
Then
\begin{equation}\label{eq:NT}
 \sum_{x<n\le x+y}\prod_{j=1}^k f_j(|Q_j(n)|)
 \ll y\prod_{p\le x}\left(1-\frac{\rho_Q(p)}p\right)
 \prod_{j=1}^k\left(
 \sum_{m\le x}\frac{f_j(m)\rho_{Q_j}(m)}m\right)
\end{equation}
provided that $x>c_0\|Q\|^\tau$ and
$x^{4g^2\kappa}\le y\le x$. The summation interval is assumed to
contain no integer zero of any $Q_j$.
The implicit constant depends on the displayed fixed parameters,
the numbers and degrees of the irreducible factors, and
$D_{\mathrm{NT}}$. Apart from these quantities it does not depend
on the coefficients. The constant $c_0$ depends only on the displayed
fixed parameters and the numbers and degrees of the factors.
\end{theorem}

The function hypotheses above imply the function-class hypothesis
in \cite{NT}. Indeed, multiplicativity gives
$f_j(mn)=f_j(m)f_j(n)$ for $(m,n)=1$, and the prime-power bound
gives $f_j(m)\le A_0^{\Omega(m)}$. Together with the other bound,
this is the required inequality
$f_j(mn)\le\min\{A_0^{\Omega(m)},B_0m^{\kappa\tau/3}\}f_j(n)$.
Our applications involve primitive linear factors and positive values
on the summation interval, so there is no issue concerning zeros,
contents, or repeated irreducible factors.

\begin{lemma}\label{lem:means}
Uniformly for real $h\in[3/2,5/2]$ and $Y\ge3$,
\begin{equation}\label{eq:dyadic-mean}
 \sum_{Y\le m<2Y}h^{\omega(m)}\ll Y(\log Y)^{h-1},\qquad
 \sum_{Y\le m<2Y}\frac{h^{\omega(m)}}m\ll(\log Y)^{h-1}.
\end{equation}
Also, for real $Y\ge3$,
\begin{equation}\label{eq:fourth-mean}
 \sum_{m\le Y}4^{\omega(m)}\ll Y(\log Y)^3.
\end{equation}
\end{lemma}
\begin{proof}
The multiplicative functions $f_h(m)=h^{\omega(m)}$ satisfy the
hypotheses of Theorem~\ref{thm:NT} with uniform constants for $h$ in
the stated compact interval. To see the subpolynomial bound explicitly,
fix $\xi>0$. For primes $p\ge(5/2)^{1/\xi}$, one has $5/2\le p^\xi$.
The finitely many smaller primes contribute at most a fixed factor
$(5/2)^{\pi((5/2)^{1/\xi})}$, where $\pi(t)$ is the number of primes
at most $t$. Thus $h^{\omega(m)}\le B_\xi m^\xi$ uniformly in $h$.

Apply Theorem~\ref{thm:NT} with $Q_1(T)=T$, $x=y=Y$,
$\tau=1$, and, for example, $\kappa=1/64$.
Here $\rho_{Q_1}(m)=1$ for every $m$, $g=1$ and
$D_{\mathrm{NT}}=1$. Euler products and \eqref{eq:mertens} give
\[
 \sum_{m\le Y}\frac{h^{\omega(m)}}m
 \le\prod_{p\le Y}\left(1+\frac h{p-1}\right)
 \ll (\log Y)^h.
\]
For the last inequality, take logarithms and use
$\log(1+h/(p-1))=h/p+O(p^{-2})$, uniformly for the indicated $h$.
The sieve product in \eqref{eq:NT} contributes a factor
$O(1/\log Y)$. This proves the first estimate in
\eqref{eq:dyadic-mean}, initially for $Y<m\le2Y$.
Changing its endpoint convention affects at most two terms, which
are absorbed by the same bound using the uniform subpolynomial estimate.
Dividing by $m\ge Y$ proves the second estimate.

For \eqref{eq:fourth-mean}, let $\tau_4(m)$ count ordered quadruples
of positive integers with product $m$. The identity
$\tau_4(p^\nu)=\binom{\nu+3}{3}\ge4$ for $\nu\ge1$ and
multiplicativity show that $4^{\omega(m)}\le\tau_4(m)$.
Consequently
\[
 \sum_{m\le Y}4^{\omega(m)}
 \le\sum_{abc\le Y}\left\lfloor\frac Y{abc}\right\rfloor
 \le Y\left(\sum_{a\le Y}\frac1a\right)^3
 \ll Y(\log Y)^3.\qedhere
\]
\end{proof}

\section{A family of ordered Diophantine edges}\label{sec:construction}
Fix once and for all
\[
 \theta=\frac1{100},\qquad
 \alpha=4\theta=\frac1{25},\qquad
 \beta=5\theta=\frac1{20}.
\]
For a positive real $X$, let
\[
 \DD_X=\{2^j:j\in\Z,\ X^\alpha\le2^j\le X^\beta\}.
\]
For large $X$, its cardinality is
$((\beta-\alpha)/\log2)\log X+O(1)$, in particular it is
bounded above and below by positive constant multiples of $\log X$.

We use this collection of scales to keep the two endpoints of each
edge comparable in size while still obtaining a logarithmic number
of scales to sum over. For $D\in\DD_X$, choose odd positive integers
$w,z$ with
\begin{equation}\label{eq:wz-range}
 D\le w,z<2D,\qquad (w,z)=1.
\end{equation}
The Chinese remainder theorem gives a unique residue class modulo
$wz$ satisfying
\begin{equation}\label{eq:basic-CRT}
 r\equiv1\pmod w,\qquad r\equiv-1\pmod z.
\end{equation}
For every integer $r$ in this class with $2X<r\le3X$, put
\begin{equation}\label{eq:edge-map}
 u=\frac{r-1}{w},\qquad v=\frac{r+1}{z},\qquad
 (a,b)=(zu,wv).
\end{equation}
Let $\HH_X$ be the set of all ordered pairs $(a,b)$ obtained this
way, over all the specified $D,w,z,r$. For real $s,t>0$ define
\begin{equation}\label{eq:moment-definition}
 W_X(s,t)=\sum_{(a,b)\in\HH_X}s^{\omega(a)}t^{\omega(b)}.
\end{equation}
This is an auxiliary ordered edge count, not a weighted definition
of the graph $D(V)$.

\begin{lemma}\label{lem:edge-map}
For all sufficiently large $X$, each $(a,b)\in\HH_X$ consists of
distinct positive integers at most $7X$ and satisfies $ab+1=r^2$.
The map from admissible $(D,w,z,r)$ to $(a,b)$ is injective.
Furthermore,
\begin{equation}\label{eq:cross-coprime}
 (z,u)=(w,v)=1,
\end{equation}
and hence
\begin{equation}\label{eq:weight-factorization}
 s^{\omega(a)}t^{\omega(b)}
 =s^{\omega(z)}t^{\omega(w)}s^{\omega(u)}t^{\omega(v)}.
\end{equation}
\end{lemma}
\begin{proof}
The congruences make $u,v$ integers, and $r>2X$ makes them positive
for large $X$. The formulas give
$ab=zwuv=(r-1)(r+1)=r^2-1$. Since $z/w$ and $w/z$ are both less
than $2$, the endpoints are at most $6X+2\le7X$.
If $a=b>0$, the equality $r^2=a^2+1$ would place an integer square
strictly between the consecutive squares $a^2$ and $(a+1)^2$.
Thus the edge is not a loop.

An ordered pair $(a,b)$ determines the positive root
$r=\sqrt{ab+1}$. It then determines the reduced fraction
$a/(r-1)=z/w$. Coprimality in \eqref{eq:wz-range} uniquely determines
the numerator $z$ and denominator $w$. The half-open intervals
$[2^j,2^{j+1})$ are disjoint, so $w$ also uniquely determines $D$.
This proves injectivity. It follows in particular that an unordered
edge is counted at most twice in $\HH_X$.

Any common divisor of $z,u$ divides both $zv=r+1$ and $wu=r-1$,
and therefore divides $2$. Since $z$ is odd, this common divisor
is one. The same argument with $w,v$ proves the other equality in
\eqref{eq:cross-coprime}. Additivity of $\omega$ on coprime products
now gives \eqref{eq:weight-factorization}.
\end{proof}

We will prove the two estimates
\begin{equation}\label{eq:target-moments}
 W_X(2,2)\gg X(\log X)^5,\qquad
 W_X(s,t)\ll X(\log X)^{2s+2t-3}\quad(3/2\le s,t\le5/2).
\end{equation}
The first is a lower bound for one specific moment. The second is
an upper bound for a family of nearby moments. Both are needed:
a large weighted edge count alone would not imply large unweighted
edge density.

\section{An elementary lower bound for the weighted count}\label{sec:lower}
The aim of this section is the first estimate in
\eqref{eq:target-moments}. We first prove a harmonic counting lemma.
It ensures that several divisibility requirements can be imposed
simultaneously without losing a power of $\log X$. We then use those
requirements in the Chinese remainder theorem and account for the
number of times that an edge can be represented.

Set $A=X^\theta$ and $B=X^{2\theta}$, where $\theta=1/100$ was fixed
in Section~\ref{sec:construction}. For $D\in\DD_X$, let
$\mathcal T_D$ be the set of all six-tuples of positive integers
$(w_1,z_1,d,e,w_2,z_2)$ satisfying
\begin{equation}\label{eq:six-ranges}
 \begin{gathered}
 A\le w_1,z_1,d,e\le B,\\
 D/w_1\le w_2<2D/w_1,\qquad
 D/z_1\le z_2<2D/z_1.
 \end{gathered}
\end{equation}
Let $\mathcal T_D^*$ be its subset in which all six entries are odd,
squarefree, and pairwise coprime. Squarefree means that no prime square
divides the entry. For a six-tuple $\mathbf t$ in $\mathcal T_D$, define
its weight by
$q(\mathbf t)=1/(w_1z_1dew_2z_2)$.

\begin{lemma}\label{lem:six-harmonic}
There are constants $c>0$ and $X_0>0$ such that, for all $X\ge X_0$
and every $D\in\DD_X$,
\[
 \sum_{\mathbf t\in\mathcal T_D^*}q(\mathbf t)
 \ge c(\log X)^4.
\]
The constants are independent of $D$.
\end{lemma}
\begin{proof}
We first compute the unrestricted mass and then remove the tuples
that fail the arithmetic conditions. Write
\[
 F_D=\sum_{\mathbf t\in\mathcal T_D}q(\mathbf t),\qquad
 H=\log(B/A)=\theta\log X.
\]
The two conditional dyadic intervals in \eqref{eq:six-ranges}
have lower endpoints at least $X^{2\theta}$, because
$D\ge X^{4\theta}$ and $w_1,z_1\le X^{2\theta}$.
Consequently their reciprocal sums are $\log2+O(X^{-2\theta})$,
uniformly in the four outer variables. Each broad interval has
reciprocal sum $H+O(A^{-1})$. Summing over the two inner variables
first, and then the four outer variables, gives
\begin{equation}\label{eq:free-mass}
 F_D=(1+o(1))H^4(\log2)^2,
\end{equation}
with the error uniform in $D$.

Choose a real cutoff $P\ge3$, which will be fixed independently of
$X$ after an inequality below has been established. Let
$Q=\prod_{p\le P}p$ and $\gamma_P=\phi(Q)/Q$.
First require that each of the six entries be coprime to $Q$.
By \eqref{eq:rough-dyadic}, each conditional inner sum is
$\gamma_P\log2+O_Q(X^{-2\theta})$, uniformly in its parent variable.
By \eqref{eq:rough-wide}, each broad sum is
$\gamma_PH+O_Q(A^{-1})$. Thus the mass $F_{D,P}$ after these six
restrictions satisfies
\begin{equation}\label{eq:small-prime-mass}
 F_{D,P}=(1+o(1))\gamma_P^6F_D
\end{equation}
for each fixed $P$, uniformly in $D$ as $X\to\infty$.
This step handles all primes at most $P$, including $2$.

We next bound the loss from square divisibility and shared prime
divisors at primes $p>P$. These bounds will be taken in the larger
unrestricted set $\mathcal T_D$, so they also bound the losses from
the set already restricted by $Q$. Lemma~\ref{lem:harmonic} gives
an upper bound $2/h$ for the mass of multiples of $h$ in either
conditional inner interval, uniformly in the parent variable.
It gives $(H+2)/h$ for a broad interval. Without a divisibility
condition the corresponding bounds are $2$ and $H+2$.

For a specified outer entry, the mass on which it is divisible by
$p^2$ is therefore at most
$4(H+2)^4/p^2$: sum the two inner variables without restrictions,
use $(H+2)/p^2$ for that outer entry, and use $H+2$ for each of the
other three. For a specified inner entry, use $2/p^2$ for its
conditional sum and $2$ for the other inner sum, obtaining the same
bound. Thus each of the six possible square-divisibility events
has mass $O(H^4/p^2)$ for large $X$.

There are fifteen pairs of entries. If both specified entries are
outer variables, their two restricted harmonic sums give a factor
$p^{-2}$, while the conditional inner sums remain bounded by $2$.
If one is outer and one is inner, sum the inner variable first with
its bound $2/p$, uniformly in all outer variables; the selected
outer entry then contributes its further factor $1/p$.
This reasoning includes the dependent pair $w_1,w_2$: after $w_1$
has been fixed with $p\mid w_1$, the sum over multiples of $p$ in
$[D/w_1,2D/w_1)$ is still at most $2/p$.
It also includes $z_1,z_2$, and the pairs in which the outer entry
is not the parent of the inner interval. Finally, for the pair
$w_2,z_2$, fix the four outer variables and multiply the two
conditional bounds $2/p$. In every case the total mass is
$O(H^4/p^2)$, with constants independent of $p,P,D,X$.

The union of the six square events and fifteen pair events,
over all primes $p>P$, consequently has mass at most
\begin{equation}\label{eq:bad-mass}
 C_1F_D\sum_{p>P}\frac1{p^2}
 \le\frac{C_1F_D}{P-1}
\end{equation}
for a fixed constant $C_1$; here \eqref{eq:free-mass} absorbs the
factor $H^4$. By \eqref{eq:mertens}, $\gamma_P\asymp1/\log P$.
Since $(\log P)^6/(P-1)\to0$, choose $P$ large enough that
\[
 \frac{C_1}{P-1}<\frac14\gamma_P^6.
\]
Keep this $P$ fixed. Now increase $X_0$, if necessary, so that
\eqref{eq:small-prime-mass} is at least
$(3/4)\gamma_P^6F_D$ for every $D\in\DD_X$ and $X\ge X_0$.
After subtracting \eqref{eq:bad-mass}, at least
$(1/2)\gamma_P^6F_D$ remains. These surviving tuples are odd,
squarefree and pairwise coprime. Equation~\eqref{eq:free-mass}
proves the asserted uniform lower bound.
\end{proof}

\begin{proposition}\label{prop:lower}
There are constants $c>0$ and $X_0>0$ such that
$W_X(2,2)\ge cX(\log X)^5$ for all $X\ge X_0$.
\end{proposition}
\begin{proof}
For each $D\in\DD_X$ and each six-tuple in $\mathcal T_D^*$ put
$w=w_1w_2$ and $z=z_1z_2$. The range conditions imply
$D\le w,z<2D$, and the arithmetic restrictions imply that $w,z$
are odd and coprime. The two moduli $wd$ and $ze$ are also coprime,
because all six entries are pairwise coprime. The Chinese remainder
theorem therefore gives one residue class modulo $M=wzde$ satisfying
\begin{equation}\label{eq:decorated-CRT}
 r\equiv1\pmod{wd},\qquad r\equiv-1\pmod{ze}.
\end{equation}
Moreover,
\[
 M<4D^2B^2\le4X^{14\theta}.
\]
Since $14\theta<1$, the interval $(2X,3X]$ contains at least
$X/M-1\ge X/(2M)$ representatives, uniformly in all the chosen
variables, when $X$ is sufficiently large.
Each such representative defines an edge in $\HH_X$ by
\eqref{eq:edge-map}; the stronger congruences additionally imply
$d\mid u$ and $e\mid v$.

We call a six-tuple together with one such representative $r$ a
decorated representation. Counting these representations first gives
at least
\begin{equation}\label{eq:decorations-lower}
 \frac X2\sum_{D\in\DD_X}
 \sum_{\mathbf t\in\mathcal T_D^*}q(\mathbf t)
 \gg X(\log X)^5
\end{equation}
representations, by Lemma~\ref{lem:six-harmonic} and
$|\DD_X|\asymp\log X$.

To compare this count with $W_X(2,2)$, fix an ordered edge $(a,b)$
that has a decorated representation. Lemma~\ref{lem:edge-map}
determines $D,w,z,r,u,v$ uniquely. Because $w$ is squarefree, it
has $2^{\omega(w)}$ divisors, so there are at most that many ordered
factorizations $w=w_1w_2$; restrictions on their ranges can only
decrease this count. The corresponding bound for $z=z_1z_2$ is
$2^{\omega(z)}$. For any positive integer $u$, its squarefree
divisors correspond to subsets of its distinct prime divisors, so
there are $2^{\omega(u)}$ possibilities for $d$ before range and
coprimality restrictions. Similarly there are at most
$2^{\omega(v)}$ possibilities for $e$.
Thus the multiplicity of the fixed ordered edge is at most
\[
 2^{\omega(w)+\omega(z)+\omega(u)+\omega(v)}
 =2^{\omega(a)+\omega(b)},
\]
where the equality uses \eqref{eq:cross-coprime}.
Summing this upper bound on multiplicities over the edges shows
that the number in \eqref{eq:decorations-lower} is at most
$W_X(2,2)$. This proves the proposition.
\end{proof}

\section{Uniform upper mixed moments}\label{sec:upper}
The lower bound just proved could, by itself, be concentrated on a
small collection of edges with extremely large weights. We now
bound nearby moments in order to control that possibility. The
important arithmetic fact is that after fixing $w,z$, the two
remaining factors $u,v$ are linear polynomials in one integer
parameter, and the discriminant of their product is always $4$.

\begin{proposition}\label{prop:upper}
There are constants $C>0$ and $X_0>0$ such that, for every $X\ge X_0$
and every pair of real numbers $s,t\in[3/2,5/2]$,
\[
 W_X(s,t)\le C X(\log X)^{2s+2t-3}.
\]
In particular, both constants can be chosen independently of $s,t$
in this compact parameter set.
\end{proposition}
\begin{proof}
We first bound the sum over $r$ for fixed admissible $D,w,z$.
Choose the unique representative $r_0$ in $[0,wz)$ of the class
\eqref{eq:basic-CRT}, and write
\[
 r=r_0+wzk,\qquad
 u=zk+u_0,\quad v=wk+v_0,\qquad
 u_0=\frac{r_0-1}{w},\quad v_0=\frac{r_0+1}{z}.
\]
The numbers $u_0,v_0$ are integers. For large $X$ we have $w,z>2$,
so $r_0$ is neither $0$ nor $1$: the former would violate the
congruence modulo $w$, and the latter would force $z\mid2$.
It follows that $0<u_0<z$ and $0<v_0\le w$.
Define integer polynomials
\[
 Q_1(T)=zT+u_0,\qquad Q_2(T)=wT+v_0,\qquad Q=Q_1Q_2.
\]
The relation
\begin{equation}\label{eq:determinant-two}
 zv_0-wu_0=2
\end{equation}
follows by subtracting $r_0-1$ from $r_0+1$.
It has several consequences needed for Theorem~\ref{thm:NT}.

First, $Q_1$ is primitive because any common divisor of $z,u_0$
divides $2$, while $z$ is odd. Likewise $Q_2$ is primitive.
They have distinct roots over $\mathbb Q$ by
\eqref{eq:determinant-two}, so they are coprime irreducible linear
polynomials. The discriminant of their quadratic product is
\[
 (zv_0+wu_0)^2-4zwu_0v_0=(zv_0-wu_0)^2=4.
\]
Thus $Q^*=Q$ and $D^*=4$ in Theorem~\ref{thm:NT}.
Their coefficient bounds also give $\|Q\|\ll D^2$.

For an odd prime $p\nmid wz$, both linear factors have a root
modulo $p$, and these roots are distinct by
\eqref{eq:determinant-two}. Hence $\rho_Q(p)=2$.
If $p\mid z$, then $Q_1$ is a nonzero constant modulo $p$
by primitivity, while $Q_2$ has exactly one root; the case $p\mid w$
is analogous. These cases cannot occur together because $(w,z)=1$.
At $p=2$, both slopes are odd, and \eqref{eq:determinant-two}
shows that $u_0,v_0$ have the same parity. The roots coincide, so
$\rho_Q(2)=1$. We have proved
\begin{equation}\label{eq:root-counts}
 \rho_Q(p)=
 \begin{cases}
 1,&p=2\text{ or }p\mid wz,\\
 2,&p>2\text{ and }p\nmid wz.
 \end{cases}
\end{equation}
In particular $Q$ has no fixed prime divisor, and its discriminant
parameter in Theorem~\ref{thm:NT} is $D_{\mathrm{NT}}=4$.
This value does not depend on $D,w,z$.

The interval for $k$ has the form $x<k\le x+y$ with
\[
 x=\frac{2X-r_0}{wz},\qquad y=\frac X{wz}.
\]
Since $wz<4D^2\le4X^{2\beta}=o(X)$, we have $y\le x$ and
$x,y\asymp X/D^2$. In particular their logarithms are bounded
above and below by positive constant multiples of $\log X$.
For the coefficient condition of Theorem~\ref{thm:NT}, take
$\tau=1$. Then
\[
 \frac{x}{\|Q\|}\gg\frac X{D^4}\ge X^{1-4\beta}\longrightarrow\infty.
\]
Take $\kappa=1/64$. With $g=2$, this satisfies
$\kappa<1/(8g^2)$ and $4g^2\kappa=1/4$; hence
$y\ge x^{1/4}$ for all sufficiently large $X$.
The polynomials are positive on this interval.
Finally use $f_1(m)=s^{\omega(m)}$, $f_2(m)=t^{\omega(m)}$.
The uniform growth verification in Lemma~\ref{lem:means} supplies
the needed constants with exponent $\kappa\tau/3=1/192$.
All hypotheses and all uniformity conditions of the external
theorem have now been checked.

We next bound its right-hand side, retaining the local factors at
primes dividing $wz$. Primitivity gives, for every positive integer $m$,
\[
 \rho_{Q_1}(m)=\ind_{(m,z)=1},\qquad
 \rho_{Q_2}(m)=\ind_{(m,w)=1}.
\]
Indeed the congruence $zT+u_0=0\pmod m$ has exactly one solution
when $(m,z)=1$, and has no solution otherwise. All primes dividing
$wz$ are at most $2D<x$ for large $X$, since
$x/(2D)\gg X/D^3\to\infty$.
An upper bound by a finite Euler product therefore gives
\begin{equation}\label{eq:linear-harmonic}
 \sum_{m\le x}\frac{s^{\omega(m)}\rho_{Q_1}(m)}m
 \le\prod_{\substack{p\le x\\p\nmid z}}
       \left(1+\frac s{p-1}\right)
 \ll(\log x)^s
       \prod_{p\mid z}\left(1+\frac s{p-1}\right)^{-1}.
\end{equation}
The inequality follows by expanding the Euler product into its
nonnegative terms; every integer in the sum occurs among them.
The final bound follows from \eqref{eq:mertens} as in
Lemma~\ref{lem:means}. The analogous estimate for $Q_2$ uses $t,w$.
By \eqref{eq:root-counts} and \eqref{eq:mertens},
\begin{equation}\label{eq:sieve-product}
 \prod_{p\le x}\left(1-\frac{\rho_Q(p)}p\right)
 \ll(\log x)^{-2}
       \prod_{p\mid wz}\frac{p-1}{p-2}.
\end{equation}
There is no prime $2$ in the last product because $w,z$ are odd.
For completeness, the product over odd primes of $1-2/p$ has
order $(\log x)^{-2}$: its ratio to
$\prod_{2<p\le x}(1-1/p)^2$ is a product of
$1-1/(p-1)^2$, which converges to a positive constant.

At a prime $p\mid z$, multiplication of the corresponding factors
in \eqref{eq:linear-harmonic} and \eqref{eq:sieve-product} gives
\begin{equation}\label{eq:local-cancellation}
 \frac{(p-1)^2}{(p-2)(p-1+s)}.
\end{equation}
For $p\ge5$ and $s\ge3/2$ this is at most one. Subtracting its
numerator from its denominator gives
$(s-1)p-2s+1\ge(p-4)/2>0$.
At $p=3$ it is bounded by an absolute constant for the whole
parameter interval. The same computation applies to $p\mid w$
with $t$ replacing $s$. Because $(w,z)=1$, the prime $3$ can occur
in at most one of these products. Thus the total correction factor
is bounded independently of $w,z$; no unrecorded factor depending
on their prime divisors remains.

Theorem~\ref{thm:NT} now yields the uniform inner bound
\begin{equation}\label{eq:inner-moment}
 \sum_{\substack{2X<r\le3X\\r\equiv1\pmod w\\r\equiv-1\pmod z}}
 s^{\omega((r-1)/w)}t^{\omega((r+1)/z)}
 \ll\frac X{wz}(\log X)^{s+t-2}.
\end{equation}
We used $\log x\asymp\log X$, with all exponents in a fixed bounded
interval, to express the answer in terms of $X$.

It remains to sum over $w,z,D$. By
\eqref{eq:weight-factorization} and injectivity, the contribution
to $W_X(s,t)$ of a fixed $D$ is at most
\[
 C X(\log X)^{s+t-2}
 \left(\sum_{D\le z<2D}\frac{s^{\omega(z)}}z\right)
 \left(\sum_{D\le w<2D}\frac{t^{\omega(w)}}w\right).
\]
Here dropping oddness and coprimality gives an upper bound because
all summands are nonnegative. Lemma~\ref{lem:means} bounds this
expression by $C'X(\log X)^{2s+2t-4}$, since
$\log D\asymp\log X$ uniformly in $\DD_X$.
There are $O(\log X)$ choices of $D$. Summing proves the proposition,
including its uniformity on the stated compact square.
\end{proof}

\section{Removing the weights}\label{sec:extraction}
We now turn the two moment estimates into an unweighted edge count.
The purpose of the nearby moments is to rule out the possibility that
most of $W_X(2,2)$ comes from endpoints with exceptionally many or
exceptionally few prime divisors.

The weights and the centre of the window have specific roles.
The choice $2^{\omega(a)}$ is supplied by the elementary identity
counting squarefree divisors, which was used in the multiplicity
argument of Section~\ref{sec:lower}. Replacing the first endpoint's
weight $2$ by $2(1+h)$ changes the exponent in the upper mixed-moment
bound from $5$ to $5+4h$. For a threshold $c\log\log X$, with
fixed $c>0$, the corresponding exponential penalty contributes
$-c\log(1+h)$ to that exponent. The first-order terms balance
exactly at $c=4$. This explains the window centred at $4\log\log X$;
the tail estimates below supply the proof. Concentration here always
means concentration of the \emph{weighted edge mass} in $\HH_X$,
not a claim about a uniformly chosen integer or unweighted edge.
Finally, the vertex bound uses $4^{\omega(a)}$. Its lower bound on
the window has logarithmic exponent $(8-2\delta)\log2$, while the
edge-weight upper bound has exponent $(8+2\delta)\log2$.
Their common central contribution $8\log2$ cancels when the edge and
vertex estimates are divided, leaving the loss $4\delta\log2$.

\begin{proposition}\label{prop:extraction}
Fix a real number $0<\delta<1/4$, and let $V_X(\delta)$ be the set in
\eqref{eq:selected-vertices-intro}. Then, for all sufficiently large $X$,
\begin{align}
 |V_X(\delta)|&\ll X(\log X)^{3-(8-2\delta)\log2},
 \label{eq:vertex-bound}\\
 e(D(V_X(\delta)))&\gg_\delta
 X(\log X)^{5-(8+2\delta)\log2}.
 \label{eq:edge-bound}
\end{align}
In particular, writing $n_X=|V_X(\delta)|$, one has $n_X\to\infty$ and
\begin{equation}\label{eq:density-X}
 \frac{e(D(V_X(\delta)))}{n_X}
 \gg_\delta (\log X)^{2-4\delta\log2}.
\end{equation}
\end{proposition}
\begin{proof}
Write $L=\log\log X$. We first estimate the weighted edges whose
first endpoint violates the upper condition defining $V_X(\delta)$.
For $0<h<1/4$, every such edge satisfies
\[
 2^{\omega(a)+\omega(b)}
 \le (1+h)^{-(4+\delta)L}
       [2(1+h)]^{\omega(a)}2^{\omega(b)}.
\]
Summing over these edges and then over the larger set $\HH_X$, and
using the upper moment estimate of Proposition~\ref{prop:upper}, gives
\begin{align}
 \sum_{\substack{(a,b)\in\HH_X\\\omega(a)\ge(4+\delta)L}}
 2^{\omega(a)+\omega(b)}
 &\le(1+h)^{-(4+\delta)L}W_X(2(1+h),2)\notag\\
 &\ll X(\log X)^{5+4h-(4+\delta)\log(1+h)}.
 \label{eq:upper-tail}
\end{align}
The function $4h-(4+\delta)\log(1+h)$ vanishes at zero and has
right derivative $-\delta$ there. Consequently there is a fixed
$h\in(0,1/4)$, depending only on $\delta$, for which this function
is strictly negative. For that choice, \eqref{eq:upper-tail} is
$o(X(\log X)^5)$.

For the lower violation, $\omega(a)\le(4-\delta)L$, the analogous
pointwise inequality uses $1-h<1$ and reverses the relevant comparison
of powers:
\[
 2^{\omega(a)+\omega(b)}
 \le (1-h)^{-(4-\delta)L}
       [2(1-h)]^{\omega(a)}2^{\omega(b)}.
\]
It follows that
\begin{equation}\label{eq:lower-tail}
 \sum_{\substack{(a,b)\in\HH_X\\\omega(a)\le(4-\delta)L}}
 2^{\omega(a)+\omega(b)}
 \ll X(\log X)^{5-4h-(4-\delta)\log(1-h)}.
\end{equation}
Here $-4h-(4-\delta)\log(1-h)$ also vanishes at zero and has
right derivative $-\delta$. Choosing a sufficiently small fixed
$h>0$ therefore makes \eqref{eq:lower-tail} another
$o(X(\log X)^5)$ bound. Both moment parameters used above lie in
$[3/2,5/2]$, as required. Applying precisely the same arguments to
the second endpoint uses $W_X(2,2(1+h))$ and $W_X(2,2(1-h))$,
and bounds the two remaining violations.

By the union bound, the total weight of edges with at least one
endpoint outside $V_X(\delta)$ is $o(X(\log X)^5)$.
Proposition~\ref{prop:lower} gives a constant $c>0$ such that
$W_X(2,2)\ge cX(\log X)^5$ for large $X$. Subtracting the four
tail bounds shows that the ordered edges with both endpoints in
$V_X(\delta)$ have total weight at least $(c/2)X(\log X)^5$.
Each of these edges has weight at most
\[
 2^{2(4+\delta)L}=(\log X)^{(8+2\delta)\log2}.
\]
Thus their number is at least a positive constant times the expression
on the right of \eqref{eq:edge-bound}. Lemma~\ref{lem:edge-map}
shows that each unordered edge occurs at most twice, proving that
inequality for the induced graph.

For the vertex count, every $a\in V_X(\delta)$ satisfies
\[
 4^{\omega(a)}>(\log X)^{(8-2\delta)\log2}.
\]
The last estimate of Lemma~\ref{lem:means}, with $Y=7X$, therefore gives
\[
 |V_X(\delta)|(\log X)^{(8-2\delta)\log2}
 \le\sum_{a\le7X}4^{\omega(a)}\ll X(\log X)^3.
\]
This proves \eqref{eq:vertex-bound}. Dividing the edge lower bound
by the vertex upper bound gives \eqref{eq:density-X}.
Finally, the right side of \eqref{eq:edge-bound} tends to infinity,
since it is $X$ times a fixed power of $\log X$. As a simple graph
on $n_X$ vertices has at most $n_X(n_X-1)/2$ edges, this also proves
$n_X\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It suffices to prove the assertion for $0<\varepsilon<1$, since a
smaller positive value of $\varepsilon$ gives a stronger assertion
once $n>e$. Fix such an $\varepsilon$, and choose
\[
 0<\delta<\min\left\{\frac14,\frac{\varepsilon}{4\log2}\right\}.
\]
Put
\[
 \gamma=(8-2\delta)\log2-3>0,\qquad
 \lambda=5-(8+2\delta)\log2.
\]
Then $\gamma+\lambda=2-4\delta\log2>2-\varepsilon$.
Proposition~\ref{prop:extraction} supplies constants $C,c>0$, depending
at most on $\delta$, for which
\[
 |V_X(\delta)|\le C X(\log X)^{-\gamma},\qquad
 e(D(V_X(\delta)))\ge cX(\log X)^\lambda
\]
for all sufficiently large $X$.

To obtain exactly a prescribed number $n$ of vertices, fix
$\eta=\min\{1,1/(2C)\}$ and choose
\[
 X=\eta n(\log n)^\gamma.
\]
As $n\to\infty$, this choice has $X\to\infty$ and
$\log X/\log n\to1$. Since $\gamma>0$, it also has $X\ge n$
for all sufficiently large $n$. Thus
\[
 |V_X(\delta)|\le C\eta n\frac{(\log n)^\gamma}{(\log X)^\gamma}
 \le C\eta n\le n/2.
\]
Enlarge $V_X(\delta)$ to a set $V\subset\N$ of exactly $n$ elements
by adjoining any $n-|V_X(\delta)|$ different positive integers not
already in the set. For example, choose consecutive integers greater
than $7X$. The graph $D(V_X(\delta))$ is an induced subgraph of
$D(V)$, so every edge already counted remains present.

For the fixed real exponent $\lambda$, the limit
$\log X/\log n\to1$ implies
$(\log X)^\lambda\ge\tfrac12(\log n)^\lambda$ for large $n$.
Consequently
\[
 e(D(V))\ge\frac{c\eta}{2}\,n(\log n)^{\gamma+\lambda}.
\]
The exponent difference $\gamma+\lambda-(2-\varepsilon)$ is
strictly positive, so
$\tfrac12 c\eta(\log n)^{\gamma+\lambda-(2-\varepsilon)}>1$
for every sufficiently large $n$. This proves the asserted strict
inequality, uniformly for all integers $n$ beyond a fixed threshold.
\end{proof}

\newcommand{\BipLog}{\log_2}
\newcommand{\BipD}{\mathsf D}
\newcommand{\BipG}{\mathsf G}
\newcommand{\BipB}{\mathsf B}
\newcommand{\BipT}{\mathsf T}
\newcommand{\BipP}{\mathsf P}
\newcommand{\BipV}{\mathcal V}
\newcommand{\BipPos}[1]{(#1)_+}
\newcommand{\BipRad}{\operatorname{rad}}

\section{Explicit complete bipartite exclusions}\label{sec:excluded-subgraphs}\label{bip:sec:intro}

We prove explicit complete bipartite exclusions, independently of
uniform Mordell. These yield an absolute numerical coefficient in
the upper edge bound. The proof combines determinant lower bounds,
growth of common neighbours, and an approximation theorem of Bennett.

Batta, Hajdu and Pongr\'acz asked whether $K_{t,t}$ occurs as
a subgraph of a Diophantine graph for every positive integer $t$
\cite[Problem~6.5 in the arXiv version]{BHP}. The distinction between
subgraphs and induced subgraphs matters here. Write
\[
 A=\{a_1<\cdots<a_m\},\qquad B=\{b_1<\cdots<b_n\}
\]
for sets of positive integers. The subgraph question requires exactly
\begin{equation}\label{bip:cross}
 a_i b_j+1=r_{ij}^{\,2},\qquad r_{ij}\in\Z_{>0}
 \quad(1\le i\le m,\ 1\le j\le n).
\end{equation}
Indeed, $u^2+1$ lies strictly between $u^2$ and $(u+1)^2$, so
\eqref{bip:cross} already implies $A\cap B=\varnothing$. An induced copy
requires in addition that both classes be independent. We impose no conditions on pairs within a class in any of our exclusions.

\begin{theorem}\label{bip:main}
No Diophantine graph contains any of
\[
 K_{8,8},\qquad K_{7,10},\qquad K_{6,13},\qquad
 K_{5,24},\qquad K_{4,133}
\]
as a subgraph. Equivalently, if \eqref{bip:cross} holds, then neither
$(m,n)$ nor $(n,m)$ dominates one of these five pairs of indices
coordinatewise.
\end{theorem}

Thus the answer to the question of Batta, Hajdu and Pongr\'acz is negative.
In the terminology of Tsang and Yip \cite{TY26}, condition \eqref{bip:cross}
is the property $\mathrm{BD}_2(1)$. Their Question~1.3 concerns
uniform bounds for one class when the size of the other is prescribed,
with a general exponent and shift. Theorem~\ref{bip:main} gives such a
bound for four fixed labels in the square case with shift one.
The case of three labels is more delicate. Even the existence of six
distinct labels satisfying the nine cross conditions for $K_{3,3}$ is
a problem in its own right \cite[Problem~1.4]{DujellaOpen}.

\begin{corollary}\label{bip:edges}
If $G$ is a Diophantine graph on $N\ge1$ vertices with $e$ edges, then
\[
 2e\le 3N+132^{1/4}N^{7/4}.
\]
\end{corollary}
\begin{proof}
Write $d(v)$ for the degree of a vertex $v$. By Theorem~\ref{bip:main},
every set of four vertices has at most $132$ common neighbours:
$133$ such neighbours, together with the four vertices, would give
a $K_{4,133}$. These two sets are disjoint because the graph has no loops.

Count pairs $(v,S)$, where $v$ is a vertex and $S$ is a four-element
subset of its neighbourhood. Counting first by $v$, and then by $S$,
gives
\[
 \sum_{v\in V(G)}\binom{d(v)}4\le132\binom N4.
\]
For a real number $t$, put $t_+=\max(t,0)$. For every integer $d\ge0$,
\[
 (d-3)_+^4\le d(d-1)(d-2)(d-3)=24\binom d4
\]
when $d\ge4$; the same inequality holds with both sides zero when
$0\le d\le3$. Consequently
\[
 \sum_{v\in V(G)}(d(v)-3)_+^4
 \le132\cdot24\binom N4\le132N^4.
\]
H\"older's inequality, applied to the $N$ nonnegative numbers
$(d(v)-3)_+$, now gives
\[
 \sum_{v\in V(G)}(d(v)-3)_+
 \le N^{3/4}\left(\sum_{v\in V(G)}(d(v)-3)_+^4\right)^{1/4}
 \le132^{1/4}N^{7/4}.
\]
Finally, $d(v)\le3+(d(v)-3)_+$ and
$\sum_{v\in V(G)}d(v)=2e$. Summing the former inequality proves the claim.
\end{proof}

\begin{theorem}\label{bip:three}
Suppose that \eqref{bip:cross} holds for
$A=\{a<b<c\}$ and $B=\{y_1<\cdots<y_n\}$, with $n\ge3$. Put
$\rho(c)=\#\{z\bmod c:z^2\equiv1\pmod c\}$. Then
\begin{align}
 n&\le 6+\tfrac12\rho(c),\label{bip:rhobd}\\
 n&<12+8\,\frac{\log c}{\log y_3}.\label{bip:logbd}
\end{align}
If $n\ge8$, then $y_{n-7}<c^{8/9}/4$. In particular, $n\le7$
whenever $c<y_1$ or $c$ is an odd prime power.
\end{theorem}

The bounds in Theorem~\ref{bip:three} depend on the labels. In
Section~\ref{bip:sec:conditional} we isolate a uniform height estimate for
binary quartics that would suffice to bound $n$ absolutely.
Section~\ref{bip:sec:search} records two exhaustive searches for a
$K_{3,3}$ and the necessary conditions obtained from them. Neither the height
hypothesis nor the searches enter the proofs of Theorems~\ref{bip:main}
and~\ref{bip:three}.

\subsubsection*{Outline of the proof}
A matrix of square roots in \eqref{bip:cross} is close, after rescaling, to
a matrix of rank one. Its square minors nevertheless have nonzero integer
determinants. Bounding them from above forces rapid growth of the labels
in the two classes together. Divided differences give a second growth
estimate within a single class. A simultaneous approximation to two
square roots gives an upper bound in the opposite direction. For $K_{8,8}$
two lower bounds for the sixth pair of labels suffice to contradict this
upper bound. For the asymmetric cases we also use determinants with
polynomial multiples of three rows. Appendix~\ref{bip:app:cert} gives all
the integer linear combinations used in those cases.

\subsection{Determinants of square roots}\label{bip:sec:det}

Write $\BipV(t_1,\ldots,t_r)=\prod_{i<j}(t_j-t_i)$.
We first keep track of the differences between labels in a minor of
order three. This will give stronger bounds for the finite searches
than the general estimate below.

\begin{lemma}\label{bip:det3}
Let $a<b<c$ and $x<y<z$ be three labels from each class in
\eqref{bip:cross}, and let $R=(\sqrt{1+uv})_{u\in\{a,b,c\},\,v\in\{x,y,z\}}$
with rows and columns in increasing order. Then
\begin{equation}\label{bip:v3}
 1\le|\det R|<
 \frac{\BipV(a,b,c)\BipV(x,y,z)}{16(abcxyz)^{3/2}}.
\end{equation}
In particular,
\begin{equation}\label{bip:gap3}
 cz>256(ax)^3by,\qquad \sqrt{cz}>108(ax)^2.
\end{equation}
\end{lemma}
\begin{proof}
Divide column $v$ by $\sqrt{cv+1}$. Its entries become
$f(u_v),u_v,1$, where
\[
 u_v=\sqrt{\frac{bv+1}{cv+1}},\quad f(t)=\sqrt{\alpha t^2-\beta},
 \qquad \alpha=\frac{c-a}{c-b},\quad \beta=\frac{b-a}{c-b}.
\]
We have $u_x>u_y>u_z>\sqrt{b/c}$ and $f(t)>\sqrt{a/c}$ on
$[u_z,u_x]$. Since $f''(t)=-\alpha\beta/f(t)^3$, the formula for
the second divided difference gives, for some $\xi\in(u_z,u_x)$,
\[
 |\det R|=\prod_v\sqrt{cv+1}\,
 \frac{\alpha\beta}{2f(\xi)^3}
 \prod_{v<w}(u_v-u_w)>0.
\]
Here and below $v,w$ range over $\{x,y,z\}$. Substituting
\[
 u_v-u_w=\frac{(c-b)(w-v)}
 {(cv+1)(cw+1)(u_v+u_w)}
\]
gives the exact expression
\[
 |\det R|=
 \frac{\BipV(a,b,c)\BipV(x,y,z)}
 {2f(\xi)^3\prod_v(cv+1)^{3/2}\prod_{v<w}(u_v+u_w)}.
\]
The lower bounds for $f$ and $u_v$ give \eqref{bip:v3}, since $\det R$
is an integer. Using $\BipV(a,b,c)<bc^2$ and $\BipV(x,y,z)<yz^2$
now gives $1<\sqrt{cz}/(16(ax)^{3/2}\sqrt{by})$.
Alternatively, use $\BipV(a,b,c)<(b-a)c^2$ and
\[
 \frac{b-a}{b^{3/2}}\le\frac{2}{\sqrt{27a}},
\]
which follows by maximizing $(t-1)t^{-3/2}$ at $t=3$.
The same estimate for $(y-x)y^{-3/2}$ gives
$1<\sqrt{cz}/(108(ax)^2)$.
\end{proof}

\begin{lemma}\label{bip:vand}
For $0<t_1<\cdots<t_r$ and integers $0\le k_1<\cdots<k_r$,
\[
 0<\det(t_i^{k_j})_{i,j=1}^r\le\prod_{i=1}^r t_i^{k_i}.
\]
If $t_1=0$ the upper bound still holds, and the determinant is positive
exactly when $k_1=0$, with $0^0=1$.
\end{lemma}
\begin{proof}
A nontrivial linear dependence of the columns would give a polynomial
with at most $r$ terms and $r$ distinct positive roots, contrary to
Descartes' rule of signs. Thus the sign is constant on the connected
region of ordered positive nodes. Factor $t_i^{k_1}$ from row $i$ and
let $t_1$ tend to zero. Expansion along the first row and induction
show that the sign is positive. This also proves positivity of every
minor with its rows and columns in their original order.

In elimination with the top left entry as pivot, every minor of the
Schur complement is the corresponding minor bordered by the pivot row
and column, divided by the pivot. Thus all minors remain positive.
At each step the remaining diagonal entries decrease, since positive
quantities are subtracted. The product of the pivots is therefore at
most the product of the original diagonal entries. The assertion at
zero follows by continuity and expansion along the first row.
\end{proof}

\begin{lemma}\label{bip:general}
For two increasing lists of $r$ labels satisfying \eqref{bip:cross},
renumbered from $1$ to $r$, put $R=(r_{ij})_{1\le i,j\le r}$ and
$\kappa_d=|\binom{1/2}{d}|$. Then
\[
 1\le|\det R|\le C_r\prod_{i=1}^r(a_i b_i)^{1/2-(r-i)},\qquad
 C_r=\left(\frac32\right)^r\prod_{d=0}^{r-1}\kappa_d .
\]
\end{lemma}
\begin{proof}
Put $t_i=1/a_i$, $u_j=1/b_j$. Factoring $\sqrt{a_i}$ from row $i$
and $\sqrt{b_j}$ from column $j$ gives
\begin{equation}\label{bip:scale}
 \det R=\left(\prod_{i=1}^r a_i b_i\right)^{1/2}
 \det\bigl(\sqrt{1+t_i u_j}\bigr)_{i,j=1}^r .
\end{equation}
We use two different series expansions, first to determine the sign,
then to bound the absolute value.

Set $T=t_1$, $x_i=T-t_i$ and $v_j=u_j/(1+Tu_j)$. Then
\[
 \sqrt{1+t_i u_j}=\sqrt{1+Tu_j}\sqrt{1-x_i v_j}.
\]
The first factor is constant down column $j$. We have
$0=x_1<\cdots<x_r$, $v_1>\cdots>v_r>0$, and $0\le x_i v_j<1$.
Write $\sqrt{1-s}=\sum_{d\ge0}\beta_ds^d$, so $\beta_0=1$
and $\beta_d<0$ for $d\ge1$. By Cauchy--Binet the determinant
of the matrix of partial sums through degree $M$ equals
\[
 \sum_{0\le k_1<\cdots<k_r\le M}
 \left(\prod_{\ell=1}^r\beta_{k_\ell}\right)
 \det(x_i^{k_\ell})_{i,\ell}\det(v_j^{k_\ell})_{j,\ell}.
\]
Only $k_1=0$ can contribute. By Lemma~\ref{bip:vand}, reversing the order
of the $v_j$ shows that every nonzero term has sign
$(-1)^{r-1+\binom r2}$. The term with $k_\ell=\ell-1$ is nonzero
for all $M\ge r-1$. Its absolute value is a positive lower bound
independent of $M$. Entrywise convergence and continuity of the
determinant prove nonvanishing in \eqref{bip:scale}.

For the upper bound apply Cauchy--Binet directly to the partial sums
of $\sqrt{1+t_i u_j}$. Both lists are decreasing. By
Lemma~\ref{bip:vand}, after reversal the product of the two monomial
determinants is bounded in absolute value by
$\prod_{i=1}^r(t_i u_i)^{k_{r+1-i}}$.
Write $k_\ell=\ell-1+e_\ell$ with $e_\ell\ge0$. Since $\kappa_d$
is nonincreasing and $t_i u_i\le1/3$ by \eqref{bip:cross}, the absolute
value of each term is at most
\[
 \prod_{\ell=1}^r\kappa_{\ell-1}\,
 \prod_{i=1}^r(t_i u_i)^{r-i}\,3^{-\sum_\ell e_\ell}.
\]
Dropping the ordering of the $e_\ell$ and summing $r$ geometric
series gives the asserted bound by \eqref{bip:scale}. The lower bound
follows from integrality.
\end{proof}

From now on $\BipLog$ denotes the logarithm to base two. Put $A_i=\BipLog a_i$ and $B_j=\BipLog b_j$.
For later reference, $\BipD(r,i,j)$ denotes the inequality below
when $3\le r\le\min(i,j)$, $i\le m$ and $j\le n$.
\begin{equation*}\tag{D}\label{bip:D}
 A_i+B_j-\sum_{h=1}^{r-1}(2h-1)(A_{i-h}+B_{j-h})
 \ge
 \begin{cases}8& r=3,\\10& r\ge4.\end{cases}
\end{equation*}
For $r=3$ this follows from \eqref{bip:gap3}. For $r\ge4$ use the two
blocks of length $r$ ending at $i$ and $j$ in Lemma~\ref{bip:general}.
Indeed, $C_4=81/4096<1/32$ and $C_{r+1}/C_r=3\kappa_r/2<1$
for $r\ge4$. Squaring and taking logarithms proves \eqref{bip:D}.

\subsection{Growth of common neighbours}\label{bip:sec:gap}

We now fix labels on one side and compare two labels on the other.
A lower bound uses the integrality of a scaled divided difference.
The upper bound uses only three of the fixed labels.

\begin{lemma}\label{bip:growth}
Let $h_1<\cdots<h_r$ be $r\ge3$ positive integers with two distinct
common neighbours $X<Y$. Then
\begin{equation}\label{bip:gap}
 Y>64X^{2r-3}\prod_{\ell=1}^r h_\ell^{4-2\ell}.
\end{equation}
\end{lemma}
\begin{proof}
Set $t_i=1/h_i$, $f(t)=\sqrt{(X+t)(Y+t)}$ and
$V=\BipV(h_1,\ldots,h_r)$. The divided difference of order $r-1$ satisfies
\[
 \frac{V}{\prod_i h_i}f[t_1,\ldots,t_r]
 =\sum_{i=1}^r
 \frac{Vh_i^{r-3}}{\prod_{j\ne i}(h_j-h_i)}
 \,h_i f(t_i)\in\Z .
\]
Indeed, the denominator divides $V$ up to sign, and
$h_i f(t_i)=\sqrt{(h_i X+1)(h_i Y+1)}$ is an integer.
Moreover,
\[
 f''(t)=-\frac{(Y-X)^2}{4}(X+t)^{-3/2}(Y+t)^{-3/2}.
\]
Every derivative of the product on the right has a strict constant
sign on $t>0$, by the product rule. Thus the displayed integer is
nonzero by the mean value theorem for divided differences.

Let $s=r-3$. Bound $(Y-X)^2$ by $Y^2$ and each additional denominator
from differentiation by $X$ from below. The sum of the coefficients
in the product rule, divided by $s!$, is the coefficient of $z^s$ in
$(1-z)^{-3/2}(1-z)^{-3/2}$, namely $\binom{s+2}{2}$. Hence
\[
 \frac{|f^{(s+2)}(t)|}{(s+2)!}
 <\frac{\sqrt Y}{4X^{s+3/2}}\frac{s!}{(s+2)!}\binom{s+2}{2}
 =\frac{\sqrt Y}{8X^{s+3/2}}.
\]
It follows that $1<(\prod_i h_i^{i-2})\sqrt Y/(8X^{r-3/2})$
since $V<\prod_i h_i^{i-1}$. Squaring gives \eqref{bip:gap}.
\end{proof}

For the rest of this section a subscript $a$ means that the fixed
labels are the $a_i$, and a subscript $b$ means they are the $b_i$.
Let $H_\ell=\BipLog h_\ell$ for the fixed class and let $L_1,\ldots,L_p$
be the increasing logarithms to base two in the opposite class.
Thus $(H,L,p)=(A,B,n)$ for subscript $a$ and $(B,A,m)$ for subscript
$b$, where $A,B$ in this convention denote the lists of logarithms.
Let $h$ be the size of the fixed class, so that $h=m$ for subscript
$a$ and $h=n$ for subscript $b$. For $3\le r\le h$ fixed initial
labels and $2\le i\le p$,
$\BipG_a(r,i)$ or $\BipG_b(r,i)$ denotes
\begin{equation*}\tag{G}\label{bip:G}
 L_i-(2r-3)L_{i-1}+\sum_{\ell=1}^r(2\ell-4)H_\ell\ge6,
\end{equation*}
which follows from Lemma~\ref{bip:growth} for consecutive neighbours.

\subsubsection{An upper bound by simultaneous approximation}
We use the following specialization of Bennett's theorem
\cite[Theorem~3.2]{Bennett}, also stated in
\cite[Lemma~11]{DujellaAbsolute}. We include the parameters to specify the
constants in our application.

\begin{theorem}[Bennett]\label{bip:benn}
Let $0=c_0<c_1<c_2=M$ be integers, $M\ge3$, and let $N>M^9$ be an
integer. Set
\[
 d=\max(c_1,M-c_1),\quad \gamma=\frac{M^2d^2}{M+d},\quad
 \Delta=c_1M(M-c_1),\quad
 \lambda=1+\frac{\log(33N\gamma)}{\log(1.7N^2/\Delta^2)}.
\]
For $p_0,p_1,p_2\in\Z$ and $q\in\Z_{>0}$ one has
\[
 \max_{0\le i\le2}\left|\sqrt{1+c_i/N}-\frac{p_i}{q}\right|
 >\frac{q^{-\lambda}}{130N\gamma}.
\]
\end{theorem}

\begin{lemma}\label{bip:upper}
Let $a<b<c$ have two common neighbours $X<Y$. Put $H=4abc$ and
$w=\log_H X$. If $w\ge9$, then
\begin{equation}\label{bip:ub}
 \log_H Y<7w+70+\frac{528}{w-8}.
\end{equation}
\end{lemma}
\begin{proof}
We use the simultaneous approximants of \cite[\S3]{TY26}, estimating
the exponent in terms of $w$. For $i=a,b,c$ let $r_i=\sqrt{iX+1}$
and $s_i=\sqrt{iY+1}$. Take
\[
 \begin{aligned}
 N&=ab r_c^2,& c_1&=a(c-b),& c_2&=b(c-a),\\
 q&=ab r_c s_c,& p_1&=ac r_b s_b,& p_2&=bc r_a s_a
 \end{aligned}
\]
and $p_0=q$. These are integers by hypothesis. We have
$c_2-c_1=c(b-a)>0$, $M=c_2\ge4$ and $N>X\ge H^9>M^9$.

Define $\theta_i(T)=\sqrt{(1+1/(iT))/(1+1/(cT))}$ for $i=b,a$.
In this order the two approximations compare
$\theta_i(X)$ with $\theta_i(X)\theta_i(Y)$, since
\[
 \left(\sqrt{1+c_1/N},\sqrt{1+c_2/N}\right)
 =(\theta_b(X),\theta_a(X)),\qquad
 \left(\frac{p_1}{q},\frac{p_2}{q}\right)
 =(\theta_b(X)\theta_b(Y),\theta_a(X)\theta_a(Y)).
\]
As $\theta_i(X)<2$ and $0<\theta_i(Y)-1<1/(2iY)$, both errors
are less than $1/Y$. Also
\begin{equation}\label{bip:estimate}
 q\le H\sqrt{XY},\qquad
 130N\gamma\le H^4X,\qquad
 1.7N^2/\Delta^2>X^2/H^4.
\end{equation}
For the first bound use $cT+1\le2cT$ at $T=X,Y$. For the second,
$d<M$ gives $\gamma<M^3/2<(bc)^3/2$, and $N\le2abcX$.
For the third use $N>abcX$ and
$\Delta=abc(c-a)(c-b)(b-a)<abc\cdot bc^2\le abcH^2$.

Now $\lambda\le 1+(w+4)/(2w-4)=3w/(2w-4)<2$.
Theorem~\ref{bip:benn} and \eqref{bip:estimate} give
$Y<H^4X(H\sqrt{XY})^\lambda$. Thus $v=\log_H Y$ satisfies
\[
 v<4+w+\frac{3w}{2w-4}\left(1+\frac{w+v}{2}\right).
\]
Since $w>8$, rearranging yields
$v<(7w^2+14w-32)/(w-8)$, which is \eqref{bip:ub}.
\end{proof}

\subsubsection{Combining the bounds}
Return to the notation of \eqref{bip:G}. Fix $3\le r\le h$, $1\le j<p$ and
an integer $s\ge9$. Set
\[
 \begin{aligned}
 C&=2+H_1+H_2+H_3,& R&=\sum_{\ell=4}^r(2\ell-4)H_\ell,\\
 Q&=2r-3,& D&=Q^j-7,\qquad E=\sum_{\ell=0}^{j-1}Q^\ell .
 \end{aligned}
\]
Suppose $D>0$ and put
\[
 U=\max\left\{Ds,\ 70+2E+\left\lceil\frac{528}{s-8}\right\rceil\right\}.
\]
We claim that
\begin{equation*}\tag{B}\label{bip:B}
 UC+ER-DL_{p-j}\ge0 .
\end{equation*}
Indeed, \eqref{bip:G} gives $L_i\ge QL_{i-1}-2C-R$, as
$6+2H_1-2H_3\ge-2C$. Iterating yields
$L_p\ge Q^jL_{p-j}-E(2C+R)$. If $L_{p-j}\ge sC$, apply
Lemma~\ref{bip:upper} with $H=2^C$, $X=2^{L_{p-j}}$ and $Y=2^{L_p}$.
This gives
\[
 L_p<7L_{p-j}+\left(70+\frac{528}{s-8}\right)C.
\]
Comparison gives \eqref{bip:B}. If $L_{p-j}<sC$, the same inequality
follows from $U\ge Ds$ and $R\ge0$.
We write $\BipB_a(r,j)$ or $\BipB_b(r,j)$ for \eqref{bip:B} with the value
of $s$ specified in Table~\ref{bip:params}.

\begin{table}[htbp]
\caption{Parameters for the upper bound \eqref{bip:B}.}\label{bip:params}
\centering
\begin{tabular*}{.78\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$r$&$j$&$s$&$D$&$E$&$U$\\\midrule
4&2&12&18&6&216\\
3&3&12&20&13&240\\
7&1&25&4&1&104\\
9&1&17&8&1&136\\
14&1&12&18&1&216\\
22&1&10&34&1&340\\\bottomrule
\end{tabular*}
\end{table}

\subsection{Excluding complete bipartite subgraphs}\label{bip:sec:proof}

\subsubsection{The balanced case}
We give a direct proof for $K_{8,8}$. Assume that \eqref{bip:cross}
holds with $m=n=8$ and let $P_i=A_i+B_i$. Adding $\BipB_a(4,2)$
and $\BipB_b(4,2)$ gives
\begin{equation}\label{bip:upper6}
 18P_6\le216(4+P_1+P_2+P_3)+24P_4 .
\end{equation}
We will match the coefficient of $P_4$ using two lower bounds for $P_6$.
First, $\BipD(4,5,5)$ gives $P_5\ge10+5P_2+3P_3+P_4$.
Adding $\BipG_a(4,6)$ and $\BipG_b(4,6)$ yields
\begin{align*}
 P_6&\ge5P_5+12+2P_1-2P_3-4P_4\\
    &\ge62+2P_1+25P_2+13P_3+P_4.
\end{align*}
Second, $\BipD(4,6,6)$ gives
\[
 P_6\ge10+5P_3+3P_4+P_5\ge20+5P_2+8P_3+4P_4.
\]
Take sixteen times the first lower bound and twice the second. Then
\[
 18P_6\ge1032+32P_1+410P_2+224P_3+24P_4.
\]
Subtracting this from the right side of \eqref{bip:upper6} forces
\[
 0\ge168+184(P_2-P_1)+10P_2+8P_3,
\]
which is impossible since $0\le P_1<P_2<P_3$. This proves the
first assertion of Theorem~\ref{bip:main}.

\subsubsection{A determinant with polynomial multiples}\label{bip:sec:polynomial}
When one part is small, we can still form a large square matrix by
multiplying the three rows belonging to its first three labels by
powers of the opposite labels. We must first show that the extra
rows preserve linear independence. The decisive point is a zero bound:
a nonzero linear combination of these polynomial multiples cannot vanish
at all the chosen common neighbours. This turns the three fixed labels
into a nonzero integer determinant of larger size, to which the
approximation bounds can then be applied.

\begin{lemma}\label{bip:multiply}
Let $k\ge1$ and let $h_1<h_2<h_3$ have $3k$ common neighbours
$y_1<\cdots<y_{3k}$. Form the $3k$ by $3k$ matrix
\[
 W_{(u,j),\ell}=y_\ell^j\sqrt{1+h_u y_\ell}
 \qquad(1\le u\le3,\ 0\le j<k,\ 1\le\ell\le3k).
\]
Then
\begin{equation}\label{bip:Tbound}
 1\le|\det W|\le 2^{3k}(h_1h_2h_3)^{k/2}
 \prod_{\ell=1}^{3k}y_\ell^{\ell-2k-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Put $\alpha_u=1/h_u$. A dependence of the rows over the reals would
give $3k$ distinct positive zeros of
\[
 \sum_{u=1}^3 P_u(y)\sqrt{y+\alpha_u},
\]
where the $P_u$ are real polynomials of degree at most $k-1$, not
all zero. Set $z=1/(y+\alpha_1)$ and $d_i=\alpha_1-\alpha_i$
for $i=2,3$. Thus $0<d_2<d_3<\alpha_1$. Multiplication by
$z^{k-1/2}$ gives
\[
 Q_1(z)+Q_2(z)\sqrt{1-d_2z}+Q_3(z)\sqrt{1-d_3z},\qquad
 Q_u(z)=z^{k-1}P_u(1/z-\alpha_1).
\]
This change of polynomials is invertible in degree at most $k-1$.
Both radicands are positive on $0<z<1/\alpha_1$. The case
$Q_2=Q_3=0$ is impossible by the degree bound on $Q_1$.

After $k$ differentiations, Rolle's theorem gives at least $2k$
distinct zeros in the same interval for
\[
 R_2(z)(1-d_2z)^{1/2-k}+R_3(z)(1-d_3z)^{1/2-k}.
\]
Each $R_i$ has degree at most $k-1$, and the map $Q_i\mapsto R_i$
is injective. Indeed, on the basis $(1-d_i z)^j$, $0\le j<k$,
it multiplies the $j$th basis vector by
$(-d_i)^k\prod_{\nu=0}^{k-1}(j+1/2-\nu)\ne0$.
Divide by $(1-d_2z)^{1/2-k}$ and substitute
$w=(1-d_2z)/(1-d_3z)$. This is a strictly increasing positive
function of $z$, with inverse $z=(w-1)/(d_3w-d_2)$.
Multiplying by $(d_3w-d_2)^{k-1}$ now gives
\[
 S_2(w)+w^{k-1/2}S_3(w)
\]
with $\deg S_i\le k-1$ and at least one $S_i$ nonzero. Taking
$w=t^2$ gives a nonzero polynomial with at most $2k$ monomials,
since the two groups of exponents have different parity.
Its $2k$ distinct positive roots contradict Descartes' rule.
Thus $\det W$ is a nonzero integer.

For the upper bound factor $\sqrt{h_u}$ from each row $(u,j)$
and $y_\ell^{k-1/2}$ from column $\ell$. The remaining row is
the evaluation of $t^{k-1-j}\sqrt{1+t/h_u}$ at $t_\ell=1/y_\ell$.
Its power series has sum of absolute coefficients at most $2$, since
$\sum_{d\ge0}|\binom{1/2}{d}|=2$ by the series for $1-\sqrt{1-t}$
at $t=1$. Expand the determinant by multilinearity in the rows.
Equal exponents give a zero determinant. For distinct exponents,
sorting them and reversing the nodes gives, by Lemma~\ref{bip:vand},
an absolute bound $\prod_\ell y_\ell^{-(3k-\ell)}$, since the
$j$th smallest exponent is at least $j-1$ and $t_\ell\le1$.
Absolute convergence justifies summation. Restoring the factors
proves \eqref{bip:Tbound}.
\end{proof}

Taking the first three fixed labels and a block of $3k$ opposite
labels starting at index $i$, we obtain $\BipT_a(k,i)$ or $\BipT_b(k,i)$
by squaring \eqref{bip:Tbound} and taking logarithms. For $1\le i\le p-3k+1$ this gives
\begin{equation*}\tag{T}\label{bip:T}
 k(6+H_1+H_2+H_3)+
 \sum_{\ell=1}^{3k}(2\ell-4k-1)L_{i+\ell-1}\ge0 .
\end{equation*}

\subsubsection{The asymmetric cases}
We also use $\BipP_a(i)$ or $\BipP_b(i)$ to denote
\begin{equation*}\tag{P}\label{bip:P}
 H_i\ge\lfloor\BipLog i\rfloor,
\end{equation*}
since $h_i\ge i$. In fact, the only such row needed is $B_{36}\ge5$.

\begin{proof}[Completion of the proof of Theorem~\ref{bip:main}]
For each remaining pair $(m,n)$ suppose that \eqref{bip:cross} holds
with those sizes. Add the positive multiples of
\eqref{bip:D}, \eqref{bip:G}, \eqref{bip:B}, \eqref{bip:T} and \eqref{bip:P} in
Table~\ref{bip:weights} of Appendix~\ref{bip:app:cert}. Write the result as
\begin{equation}\label{bip:combined}
 \sum_{i=1}^m u_i A_i+\sum_{j=1}^n v_j B_j\ge b_0 .
\end{equation}
Let $U_i=\sum_{\ell=i}^m u_\ell$, $V_j=\sum_{\ell=j}^n v_\ell$.
Table~\ref{bip:totals} gives $b_0=336,5102,4,460$ in the order of the
four pairs in the theorem. The sums $U_i,V_j$ are all nonpositive,
as detailed in the appendix. With $A_0=B_0=0$ the left side of
\eqref{bip:combined} equals
\[
 \sum_{i=1}^m U_i(A_i-A_{i-1})+
 \sum_{j=1}^n V_j(B_j-B_{j-1})\le0,
\]
a contradiction. Passing to subsets and interchanging the two classes
proves the asserted coordinatewise exclusions.
\end{proof}

\subsection{Common neighbours of three labels}\label{bip:sec:three}

We now fix $A=\{a<b<c\}$ and write $B=\{y_1<\cdots<y_n\}$.
The key point is that all but at most seven neighbours must be small
compared with $c$. This makes it possible to count them by residue
classes or by size.

\begin{lemma}\label{bip:small}
If $n\ge8$, then $y_{n-7}<c^{8/9}/4$.
\end{lemma}
\begin{proof}
Set $H=4abc$ and $g=64a^2/c^2$. Inequality $\BipB_a(3,3)$ gives
$20\BipLog y_{n-3}\le240\BipLog H$, whence $y_{n-3}\le H^{12}$.
By \eqref{bip:gap} with $r=3$ we have $y_{i+1}>g y_i^3$.
Put $x=y_{n-7}$. By \eqref{bip:gap3} applied to $x,y_{n-6},y_{n-5}$,
\[
 y_{n-5}>\frac{256a^3b}{c}\,x^3 y_{n-6}>gHx^4.
\]
Applying the cubic inequality twice yields
$H^{12}\ge y_{n-3}>g^{13}H^9x^{36}$. Consequently
\[
 x^{36}<H^3/g^{13}=\frac{b^3c^{29}}{2^{72}a^{23}}
 <\frac{c^{32}}{2^{72}} .
\]
Taking $36$th roots proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bip:three}]
Since $c\ge3$, the residues $\pm1$ are distinct modulo $c$. This
proves \eqref{bip:rhobd} if $n\le7$. Otherwise Lemma~\ref{bip:small}
implies $c>4$ and $y_i<c/4$ for $1\le i\le n-7$.
As $c-4y_i\ge1$, we have $c^2/4-cy_i\ge c/4>1$. Thus
\[
 1<z_i=\sqrt{cy_i+1}<c/2 .
\]
The $z_i$ and $1$ are $n-6$ distinct integers below $c/2$ giving
solutions to $z^2\equiv1\pmod c$. Their negatives give another
$n-6$ distinct residues, proving \eqref{bip:rhobd}. For an odd prime
power $c$, the factors $z-1,z+1$ have no common odd prime divisor,
so $\rho(c)=2$. The assertion for $c<y_1$ follows at once from
Lemma~\ref{bip:small}.

It remains to prove \eqref{bip:logbd}. We may assume $n\ge10$.
Write $t=\BipLog y_3$, $U=\BipLog c$, $R=U/t$ and
$S=\BipLog(64abc)$. We have $R>1$ by Lemma~\ref{bip:small}.
The first inequality of \eqref{bip:gap3} gives
$cy_3>256(ay_1)^3by_2>64ab$. Hence $S<2U+t$.

Consider the $n-9$ logarithms $\BipLog y_i$ for $3\le i\le n-7$.
They belong to $[t,U)$, which is covered by the intervals
$[2^jt,2^{j+1}t)$ for $0\le j<J=\lceil\BipLog R\rceil$.
If an interval $[u,2u)$ contains $M$ such logarithms, take
$k=\lfloor M/3\rfloor$. For $k\ge1$ apply \eqref{bip:T} to the
first $3k$ of them. The negative coefficients sum to $-4k^2$
and the positive ones to $k^2$, by summing consecutive odd integers.
Thus $0\le kS-4k^2u+2k^2u$, and
$M\le3S/(2u)+2$. This last inequality also holds for $k=0$.
Summing the geometric series gives
\[
 n-9<3S/t+2J<8R+3,
\]
where $J\le 2^{J-1}<R$. This proves \eqref{bip:logbd}.
\end{proof}

In particular, $c\le y_3^K$ for a fixed $K>0$ implies $n<12+8K$.
Thus a uniform bound for the relative size of $c$ and $y_3$ would
suffice for a uniform bound on the number of common neighbours.

\subsection{A conditional uniform bound}\label{bip:sec:conditional}

In this section $\log$ denotes the natural logarithm. For an integer
$u\ne0$, let $\BipRad|u|$ be the product of its distinct prime divisors.
For a primitive integral binary form $F$ let $h(F)$ denote the logarithm
of the largest absolute value of its coefficients.

\begin{hypothesis}\label{bip:hyp}
There is a constant $C_*\ge0$ such that for every primitive integral
binary quartic $F$ with four distinct projective roots over
$\overline{\mathbb{Q}}$ and every positive integer $M$ with $F(M,1)\ne0$,
\begin{equation}\label{bip:height}
 \frac74\log M\le\log\BipRad|F(M,1)|+C_*(1+h(F)).
\end{equation}
\end{hypothesis}

This is the specialization to $\mathbb{Q}$, degree four, $\eta=1/4$ and
$P=(M:1)$ of the moving binary form estimate stated in
\cite[Theorem~B]{MovingABC}. Primitivity ensures that the counting term over
$\mathbb{Q}$ is exactly $\log\BipRad|F(M,1)|$. We treat \eqref{bip:height} as an
explicit hypothesis. Uniformity in the coefficients is essential,
since the form below varies with the first three neighbours.

\begin{proposition}\label{bip:cond}
Under Hypothesis~\ref{bip:hyp}, every triple of positive integers with
distinct entries has fewer than $60+128C_*$ common neighbours.
Consequently Diophantine graphs on $N$ vertices have
$O_{C_*}(N^{5/3})$ edges under the same hypothesis.
\end{proposition}
\begin{proof}
It suffices to bound the size $n\ge3$ of an arbitrary finite set
of common neighbours in the notation of Theorem~\ref{bip:three}. Take
\[
 F(U,V)=V\prod_{i=1}^3(y_iU+V).
\]
The coefficient of $V^4$ is one, and the four linear factors are
pairwise nonproportional. Since all coefficients are nonnegative,
\[
 \exp h(F)\le F(1,1)=\prod_{i=1}^3(1+y_i)
 \le(y_3-1)y_3(y_3+1)<y_3^3 .
\]
Also $F(c,1)$ is a positive square by \eqref{bip:cross}. The distinct integers $y_1,y_2,y_3$ satisfy $y_i\le y_3-3+i$.
Consequently
\[
 F(c,1)\le(cy_3-2c+1)(cy_3-c+1)(cy_3+1)
 \le(cy_3-1)(cy_3)(cy_3+1)<(cy_3)^3.
\]
Since the radical of a positive square is at most its square root,
$\BipRad F(c,1)\le\sqrt{F(c,1)}<(cy_3)^{3/2}$.
Taking $M=c$ in \eqref{bip:height} gives
\[
 \tfrac14\log c<\tfrac32\log y_3+C_*(1+3\log y_3)
 \le(\tfrac32+4C_*)\log y_3,
\]
as $y_3\ge3$. The result follows from \eqref{bip:logbd}.
For the edge bound repeat the proof of Corollary~\ref{bip:edges} with
three neighbours, using $\BipPos{d-2}^3\le6\binom d3$.
\end{proof}

The argument gives no numerical value for $C_*$. In particular, this
proposition does not supply an unconditional numerical threshold for
$K_{3,n}$ independent of the labels.

\subsection{Finite searches for six labels}\label{bip:sec:search}

Write the two triples as $a<b<c$ and $x<y<z$, interchanging them
if necessary so that $a<x$. Define the height $N_0=\max(c,z)$ and
the ratio $L_0=\max(c/a,z/x)$.

\begin{computation}\label{bip:comp}
The searches described below found no solution of \eqref{bip:cross}
for $m=n=3$ in either of the ranges
\[
 N_0\le10^{11}\qquad\text{or}\qquad L_0\le10^{10}.
\]
\end{computation}

The reductions below justify the finite search ranges; the numerical
outcomes are reported from the coauthors' computations. Original search
artifacts belong in \path{supplement/coauthor_searches/}; the
\hyperref[sec:computational-material]{computational-material note in the introduction}
and \path{COMPUTATIONAL_SUPPLEMENT.txt} describe their availability.
The separately supplied integer-certificate checker does not run these
$K_{3,3}$ searches, and the two original verification scripts are not
identified here as the search executors.

Thus the reported exclusions apply to every choice of three labels
from each side of a larger configuration. The second search has no
separate height cutoff. Its finiteness follows from the second bound
in \eqref{bip:gap3}.

\subsubsection{Reduction to finite lists}
Write $k=ax=r^2-1$ with $r\ge2$. For the height bound $N_0\le N$,
\eqref{bip:gap3} gives $N^2\ge cz>256k^3by>256k^4$, so $16k^2<N$.
For the ratio bound $L_0\le L$ we have $cz\le L^2 k$, whence
$108^2 k^3<L^2$. In fact
$L_0\ge\sqrt{cz/k}>108^{1/4}(cz)^{3/8}$.
For each admissible $r$, the divisors $a<r$ of $r^2-1$ give
exactly the factor pairs with $a<x$.

Set $(C,Z)=(N,N)$ in the height search and $(C,Z)=(La,Lx)$
in the ratio search. For a fixed label $u$ all its neighbours $v$
in an interval $(s,t]$ are enumerated by
\[
 v=(d^2-1)/u,\quad d^2\equiv1\pmod u,\quad
 \sqrt{us+1}<d\le\sqrt{ut+1}.
\]
Each residue class is traversed in steps of $u$. This also works for
$u=1$. Enumerate neighbours $b$ of $x$ in $(a,C]$ and $y$ of $a$
in $(x,Z]$, retaining only
\[
 by\le\left\lfloor\frac{CZ}{256k^3}\right\rfloor .
\]
Test $by+1$ for squareness. For a surviving pair put $P=256k^3by$.
Any completion satisfies
\[
 \max(b,P/Z)<c\le C,\qquad \max(y,P/C)<z\le Z .
\]
List the common neighbours $c$ of $x,y$ and $z$ of $a,b$ in these
respective intervals. Each pair of entries in the resulting lists
has passed eight square tests. The last test is whether $cz+1$
is a square. All filters are necessary for a solution, and a
successful last test would give all nine cross edges.

\begin{table}[htbp]
\caption{Counts in the two searches. The final square test succeeded
zero times in each row.}\label{bip:counts}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Bound & $r_{\max}$ & $(a,x)$ & Tests of $by+1$ & Squares $by+1$ & Tests of $cz+1$\\
\midrule
$N=10^6$    &15&55&122\,234&957&2\,023\\
$N=10^8$    &50&333&16\,780\,657&10\,140&19\,277\\
$N=10^9$    &88&728&178\,880\,939&26\,815&45\,388\\
$N=10^{10}$ &158&1\,646&1\,853\,255\,595&65\,165&96\,382\\
$N=10^{11}$ &281&3\,555&18\,895\,051\,178&147\,032&184\,805\\
\midrule
$L=10^8$    &97&849&66\,165\,378&28\,701&40\,341\\
$L=10^9$    &209&2\,421&743\,402\,775&80\,943&98\,204\\
$L=10^{10}$ &452&6\,618&8\,013\,607\,427&207\,363&212\,940\\
\bottomrule
\end{tabular*}
\end{table}

\subsubsection{Arithmetic and checks}
Table~\ref{bip:counts} records counts after the indicated filters. In
particular, the last column counts surviving candidates, and need
not count every configuration with eight cross edges. The program
skips a middle label when its complete neighbour list has no larger
entry. In the ratio search the $y$ list can be truncated at the
product bound divided by the smallest possible $b$, so the $z$ list
is generated separately.

The implementation uses unsigned integers. For the listed runs,
$k\le452^2-1$ and the quantities $xC+1$ and $aZ+1$ used to
generate neighbour lists fit in 64 bits. The bound on $by$ is at
most $10^{22}/(256\cdot3^3)$ in the height search and
$10^{20}/(256\cdot3^2)$ in the ratio search. Both fit in 64 bits.
The products $CZ$, $P$ and all square tests use up to 128 bits.
Indeed $CZ\le\max(10^{22},10^{20}k)$, and even the square of the
largest possible label is below $10^{31}$. A preliminary test modulo
$64$ uses only the low six bits. For values fitting in 64 bits a
second sieve uses residues modulo $64\cdot9\cdot5\cdot7$.
Floating point supplies only an initial square root estimate. Exact
integer comparisons correct it in both directions.

As an independent check, a second program constructs $D(\{1,\ldots,N\})$
directly from the factor pairs of $(r-1)(r+1)$ for $2\le r\le N$.
It intersects neighbourhoods of triples without the determinant bounds.
For $N=10^5$ it gives $657\,504$ edges and no $K_{3,3}$.
For $N=10^3$ its adjacency lists were also checked against every pair.
The search algorithms and the counts at each principal filtering step
are recorded above.

\subsubsection{One missing edge and local conditions}
There is an induced $K_{3,3}$ with one edge deleted. On the classes
$\{1,5,40\}$ and $\{3,24,168\}$ the matrix of cross products plus one is
\[
 \begin{pmatrix}
 2^2 & 5^2 & 13^2\\
 4^2 & 11^2 & 29^2\\
 11^2 & 31^2 & 6721
 \end{pmatrix},
 \qquad 81^2<6721<82^2 .
\]
The six within-class values are $6,41,201,73,505,4033$, all nonsquares.

No fixed finite list of moduli can exclude the cross conditions by
square residues alone, even if the two classes must be independent.
Write the least common multiple of the moduli and $3$ as $3^e L$
with $3\nmid L$. Choose all labels congruent to zero modulo $L$,
and choose those in the two classes congruent to $1$ and $-1$,
respectively, modulo $3^e$. The Chinese remainder theorem gives
arbitrarily many distinct positive representatives. Every cross
product plus one is $0$ modulo $3^e$ and $1$ modulo $L$, hence a
square modulo the least common multiple. Every within-class product
plus one is $2$ modulo $3$. This construction leaves the global
square conditions unresolved.

\subsubsection{What the finite bounds imply}
In the notation of Theorem~\ref{bip:three}, apply Computation~\ref{bip:comp}
to any $y_i<y_j<y_k$ in the second class. Then
\[
 \max(c,y_k)>10^{11},\qquad \max(c/a,y_k/y_i)>10^{10}.
\]
In particular, if $c/a\le10^{10}$, then $y_{i+2}>10^{10}y_i$
for every $i\le n-2$. Iterating over the odd indices gives
$y_{2j+1}>10^{10j}y_1$ for $j\ge1$ with $2j+1\le n$.
If also $n\ge10$, Lemma~\ref{bip:small} yields
\[
 10^{10\lfloor(n-8)/2\rfloor}y_1<c^{8/9}/4 .
\]
This implication uses the ratio search. The preceding bounds from
Theorem~\ref{bip:three} hold independently of Computation~\ref{bip:comp}.

\section{Rigidity and effective definitions in the infinite graph}
\label{sec:rigidity}
We prove Theorem~\ref{thm:pointwise} for the infinite graph
$\Dinf=(\N,E)$ discussed in Section~\ref{sec:infinite-intro}.
All variables in the formulas below range over $\N$. The notation
$\Dinf\models\varphi(b)$ means that the formula $\varphi(x)$ is true
in this graph when $x$ is assigned the value $b$.
Arithmetic calculations are used to establish what our formulas define;
the formulas themselves use only equality and adjacency.

The proof has three stages. First we filter each neighborhood by asking
which triangles have a unique common neighbor. A uniqueness theorem for
Diophantine triples makes the filtered neighborhoods of $1$ and $2$
one-way infinite paths and distinguishes them from every other case.
Second, the endpoints of these paths let us define $1,2$ and every
neighbor of either vertex. Third, four suitably chosen such neighbors
isolate any prescribed remaining integer. Effective bounds for integral
points ensure that the choices in the last stage are algorithmic.

\subsection{The arithmetic input}
We use two extension theorems. A positive integer has \emph{square-free
part} $s$ if it can be written as $su^2$ with $s$ square-free and
$u\in\N$; this determines $s$ uniquely. A common neighbor of a set of
vertices means a vertex adjacent to every member of that set.

\begin{theorem}[Cipu--Fujita--Mignotte {\cite[Theorem~1]{CFM}}]
\label{thm:rigidity-cfm}
Let $A,K\in\N$ and $\varepsilon\in\{-1,1\}$. If the set
\[
 \{K,A^2K+2\varepsilon A,(A+1)^2K+2\varepsilon(A+1)\}
\]
consists of three distinct positive integers, then it is a Diophantine
triple and has exactly one positive common neighbor in $\Dinf$.
\end{theorem}
This is the case $\varepsilon=\pm1$ of their theorem, which also
treats the shifted square condition $uv+4$. It holds for every positive $A,K$ subject to the displayed
positivity and distinctness requirements. The arithmetic square roots
for the three pairs are, up to sign,
$AK+\varepsilon$, $(A+1)K+\varepsilon$, and
$A(A+1)K+\varepsilon(2A+1)$. Existence of an extension also follows
from the regular-extension identities in the proof of
Lemma~\ref{lem:rigidity-euler}; uniqueness is the substantive cited result.

\begin{theorem}[Batta--Hajdu--Pongr\'acz {\cite[Theorem~2.1(iii)]{BHP}}]
\label{thm:rigidity-extension}
Let $W\subset\N$ be finite, and let $r,a\in W$ be distinct integers
with different square-free parts. There are infinitely many
$z\in\N\setminus W$ adjacent to $r,a$ and to no other member of $W$.
Each such $z$ can additionally be required to have square-free part
different from that of every member of $W$.
\end{theorem}
We will also need the effective finiteness of the common neighbors of
three distinct labels. This is \cite[Proposition~2.2]{BHP}; we give the
elliptic-curve reduction explicitly in Lemma~\ref{lem:rigidity-finite}
so that the effectivity required here is recorded.

\subsection{Triangles with one common neighbor}

For variables $r,a,b,z$ ranging over $\N$, write the following formulas as
abbreviations:
\begin{align*}
T(r,a,b)&:=E(r,a)\wedge E(r,b)\wedge E(a,b),\\
C(r,a,b,z)&:=E(r,z)\wedge E(a,z)\wedge E(b,z),\\
U(r,a,b)&:=T(r,a,b)\wedge
 \exists z\bigl(C(r,a,b,z)\wedge
       \forall w(C(r,a,b,w)\rightarrow w=z)\bigr).
\end{align*}
Thus $U(r,a,b)$ says that the triangle on $r,a,b$ has exactly one common
neighbor in the whole infinite graph, not merely in a displayed finite
subgraph. For fixed $r\in\N$, put $N(r)=\{a\in\N:E(r,a)\}$ and let $H_r$
be the graph on $N(r)$ whose edges are the pairs $a,b$ satisfying
$U(r,a,b)$. Thus $H_r$ is obtained from the induced neighborhood graph
by retaining only the edges whose triangle with $r$ has exactly one
common neighbor. This distinction matters: $3$ and $120$ are adjacent
in the neighborhood of $1$, but their edge is absent from $H_1$,
because $\{1,3,120\}$ has the two common neighbors $8$ and $1680$.

\begin{lemma}\label{lem:rigidity-euler}
If $U(r,a,b)$ holds, then, with $s=\sqrt{ra+1}\in\N$,
\[
b=r+a+2s\quad\hbox{or}\quad b=r+a-2s.
\]
Consequently, if also $t=\sqrt{rb+1}$, then
$t=r+s$ or $t=|r-s|$.
\end{lemma}
\begin{proof}
For any Diophantine triple $\{x,y,z\}$, put
$p=\sqrt{xy+1}$, $q=\sqrt{xz+1}$, $s=\sqrt{yz+1}$, and
\[
\delta_\pm=x+y+z+2xyz\pm2pqs.
\]
These are integers. Direct expansion gives
\[
x\delta_\pm+1=(xs\pm pq)^2,
\]
and the analogous identities for $y$ and $z$. If $c$ is the largest
entry of the triple, then $c\geq3$, and $c\delta_-+1\geq0$ implies
$\delta_-\geq0$, because $\delta_-$ is an integer. Also $\delta_+>0$
and $\delta_+\ne\delta_-$.
Whenever $\delta_->0$, both $\delta_-$ and $\delta_+$ are common
neighbors, distinct from all three entries: equality with an entry $v$
would make $v^2+1$ a square. Therefore a triangle with exactly one common
neighbor must have $\delta_-=0$.

Expansion also yields
\[
\delta_-\delta_+=(z-x-y)^2-4(xy+1).
\]
Applying this to $(x,y,z)=(r,a,b)$ gives
$(b-r-a)^2=4(ra+1)$, as required. Substitution then gives
$rb+1=(r\pm s)^2$.
\end{proof}

\begin{lemma}\label{lem:rigidity-rays}
The graph $H_1$ is exactly the one-way infinite path
\[
3,8,15,24,35,48,\ldots,
\]
whose vertices are $n^2-1$ for $n\geq2$, in that order. The graph
$H_2$ is exactly the one-way infinite path
\[
4,12,24,40,60,84,\ldots,
\]
whose vertices are $2n(n+1)$ for $n\geq1$, in that order.
For every integer $r\geq3$, the graph $H_r$ has at least
two distinct vertices of degree one: $r-2$ and $r+2$.
\end{lemma}
\begin{proof}
Every neighbor of $1$ is $a=n^2-1$ for a unique $n\geq2$.
Lemma~\ref{lem:rigidity-euler} shows that its possible $U$-neighbors have roots
$n+1$ and $n-1$. The latter produces a positive label only if $n\geq3$.
Every consecutive pair actually is a $U$-edge: apply
Theorem~\ref{thm:rigidity-cfm} with $K=1$, $A=n-1$, and $\varepsilon=1$. These observations
prove the entire first path, including absence of isolated vertices or
additional edges.

Similarly, $2a+1$ is a square precisely when
$a=2n(n+1)$ for an integer $n\geq1$; its positive square root is $2n+1$.
Lemma~\ref{lem:rigidity-euler} permits exactly the neighboring indices $n-1,n+1$
when positive. Theorem~\ref{thm:rigidity-cfm} with $K=2$, $A=n$, and
$\varepsilon=1$ supplies every consecutive edge.

For $r\geq3$, take $a=r-2$. Here $ra+1=(r-1)^2$, and
Lemma~\ref{lem:rigidity-euler} permits only $b=0$ or $b=4r-4$.
Only the latter is positive. It does occur, since the triple
$\{r,r-2,4r-4\}$ is the instance of Theorem~\ref{thm:rigidity-cfm} with $K=r$, $A=1$,
$\varepsilon=-1$. Its entries are positive and distinct, including
when $r=3$. Thus $r-2$ has degree exactly one. Likewise, for $a=r+2$
the only positive possible neighbor is $4r+4$, and Theorem~\ref{thm:rigidity-cfm} with
$K=r$, $A=1$, $\varepsilon=1$ supplies that edge. Hence $r+2$ also
has degree exactly one. These two endpoints are distinct.
No claim is made about additional components or endpoints when $r\geq3$.
\end{proof}

\subsection{Naming the first two integers}

Define
\begin{align*}
\operatorname{End}(r,a):={}&E(r,a)\wedge
\exists b\bigl(U(r,a,b)\wedge
\forall c(U(r,a,c)\rightarrow c=b)\bigr),\\
P(r):={}&\exists a\bigl(\operatorname{End}(r,a)\wedge
\forall b(\operatorname{End}(r,b)\rightarrow b=a)\bigr).
\end{align*}
The formula $\operatorname{End}(r,a)$ says that $a$ has degree one
in $H_r$, and $P(r)$ says that $H_r$ has exactly one such vertex.
Lemma~\ref{lem:rigidity-rays} therefore proves that $P$ defines
exactly the set $\{1,2\}$.
To distinguish these two vertices, compare the endpoint of $H_r$ with
the other vertex satisfying $P$. If $r=1$, this pair is $3,2$, which
has common neighbor $40$, since $3\cdot40+1=11^2$ and
$2\cdot40+1=9^2$. If $r=2$, the pair is $4,1$, which has no positive
common neighbor. Indeed, $z+1=s^2$ and $4z+1=t^2$, with $z,s,t\in\N$,
would imply
\[
 (2s-t)(2s+t)=3.
\]
Both factors are positive integers, with the first smaller than the
second. They must therefore equal $1,3$, respectively, forcing
$s=t=1$ and $z=0$, a contradiction.

Accordingly, define
\[
\begin{split}
\alpha_1(r):=P(r)\wedge\exists q\exists a\bigl(&
P(q)\wedge q\ne r\wedge\operatorname{End}(r,a)\\
&{}\wedge\exists z(E(a,z)\wedge E(q,z))\bigr),\\
\alpha_2(r):=P(r)\wedge\exists q\exists a\bigl(&
P(q)\wedge q\ne r\wedge\operatorname{End}(r,a)\\
&{}\wedge\forall z\neg(E(a,z)\wedge E(q,z))\bigr).
\end{split}
\]
The formula $\alpha_1$ has the unique solution $1$, and $\alpha_2$
has the unique solution $2$. All the abbreviations in these formulas
expand into finite formulas using only equality and $E$. In particular,
the subscripts $1,2$ name two formulas; they are not constant symbols
inside the formulas.

\subsection{Naming every integer}

Once $r=1$ or $r=2$ has been named, each vertex of $N(r)$ can be named
by its finite path distance from the unique endpoint of $H_r$.
For a fixed nonnegative integer $k$, this distance is expressed by
existentially quantifying a path of length $k$ from that endpoint and
requiring its vertices to be pairwise distinct. In a one-way infinite
path there is exactly one such endpoint-to-vertex path of length $k$.
Explicitly, put $\operatorname{Path}_0(r,x):=\operatorname{End}(r,x)$,
and for each fixed integer $k\geq1$ put
\[
\begin{split}
\operatorname{Path}_k(r,x):=\exists x_0\cdots\exists x_k\biggl(&
\operatorname{End}(r,x_0)\wedge x_k=x\\
&{}\wedge\bigwedge_{i=0}^{k-1}U(r,x_i,x_{i+1})
\wedge\bigwedge_{0\leq i<j\leq k}x_i\ne x_j\biggr).
\end{split}
\]
For the fixed choice $r=1$ or $r=2$, the parameter-free singleton
formula is $\exists u(\alpha_r(u)\wedge\operatorname{Path}_k(u,x))$.
The index $k$ specifies the finite length of the conjunctions, rather
than a numerical parameter in the graph-language formula. The named
vertex is $(k+2)^2-1$ for $r=1$, and $2(k+1)(k+2)$ for $r=2$.
Thus every member of $N(1)\cup N(2)$ has an effectively constructible
parameter-free formula. Given its numerical label, the path index is
obtained from the explicit sequences in Lemma~\ref{lem:rigidity-rays}.

\begin{lemma}[Effective common-neighbor finiteness]
\label{lem:rigidity-finite}
Given three distinct positive integers $b,c,d$, one can compute their
complete, finite set of common neighbors in $\Dinf$.
\end{lemma}
\begin{proof}
For a common neighbor $x$ of $b,c,d$, set
\[
 X=bcd\,x,\qquad
 Y=bcd\sqrt{(bx+1)(cx+1)(dx+1)}.
\]
Both coordinates are integers, and multiplication gives
\[
 Y^2=(X+bc)(X+bd)(X+cd).
\]
Write the cubic on the right as $f(T)=T^3+AT^2+BT+C$, where
$A,B,C\in\Z$ are computed from $b,c,d$. Its roots $-bc,-bd,-cd$
are distinct. Effective bounds for such integral points originate with
Baker \cite{BakerIntegral}. For a specific explicit version, we use
Hajdu and Herendi \cite[Theorem~1]{HajduHerendi}: if $P,Q\in\Z$
and $T^3+PT+Q$ has nonzero discriminant, all integral solutions of
$\eta^2=\xi^3+P\xi+Q$ admit a computable bound in terms of $P,Q$.
To put our curve in this form, take
\[
 \xi=9X+3A,\qquad \eta=27Y,
\]
which gives
\[
 \eta^2=\xi^3+(81B-27A^2)\xi+54A^3-243AB+729C.
\]
The coordinates and coefficients are integers. The new cubic has the
distinct roots $3A-9bc$, $3A-9bd$, $3A-9cd$, so its discriminant is
nonzero. The cited theorem therefore gives a computable bound for
$\xi$, hence for $x=(\xi-3A)/(9bcd)$. Compute an integer larger
than the resulting bound, and test every positive integer up to this
cutoff for each of the three original square conditions.
Every common neighbor occurs in this finite search, and the separate
square tests discard any extra points introduced by multiplying the
conditions. This proves both finiteness and effectivity, as used in
\cite[Proposition~2.2]{BHP}.
\end{proof}

\begin{lemma}\label{lem:rigidity-four}
For any two distinct positive integers $r,a$ with different square-free
parts, there are four distinct positive integers $z_1,z_2,z_3,z_4$ such
that their common-neighbor set in $\Dinf$ is exactly $\{r,a\}$.
They may be chosen pairwise nonadjacent and with pairwise different
square-free parts.
These four integers can be found effectively from $r,a$.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:rigidity-extension} three times, including the previously chosen
vertices in the old finite set and prescribing precisely the two neighbors
$r,a$ at each step. This supplies three distinct, mutually nonadjacent
common neighbors $z_1,z_2,z_3$ with fresh square-free parts.
Let $F$ be their full common-neighbor set.
It is finite and effectively computable by Lemma~\ref{lem:rigidity-finite},
and contains $r,a$. Apply Theorem~\ref{thm:rigidity-extension} to
the finite set $F\cup\{z_1,z_2,z_3\}$, prescribing adjacency exactly
to $r,a$. It supplies a new vertex $z_4$ adjacent to $r,a$ and to no
other member of $F$ or of $\{z_1,z_2,z_3\}$, with a new square-free part.
Therefore
\[
\bigcap_{i=1}^4N(z_i)=F\cap N(z_4)=\{r,a\}.
\]

For effectivity, choose $z_1,z_2,z_3$ successively by increasing exhaustive
search, testing their prescribed adjacencies and square-free parts.
Theorem~\ref{thm:rigidity-extension} guarantees that each search terminates.
Compute $F$ by Lemma~\ref{lem:rigidity-finite}. A fourth exhaustive
search with the finite set $F\cup\{z_1,z_2,z_3\}$ then finds $z_4$.
Thus the four vertices can be found by an algorithm that terminates
for every permitted input $r,a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise}]
The integers $1$ and $2$ were already defined. For any other positive
integer $a$, choose $r=1$ if $a$ is not a square, and $r=2$ if $a$ is a
square. Then $r,a$ have different square-free parts. By
Lemma~\ref{lem:rigidity-four}, find $z_1,\ldots,z_4\in N(r)$ whose common-neighbor
set is exactly $\{r,a\}$.
Each $z_i$ has an effectively constructed parameter-free definition
$\eta_i$, because it belongs to $N(1)$ or $N(2)$.
The formula
\[
\exists u\exists v_1\cdots\exists v_4\left(
\alpha_r(u)\wedge x\ne u\wedge
\bigwedge_{i=1}^4\bigl(\eta_i(v_i)\wedge E(x,v_i)\bigr)\right)
\]
therefore defines exactly $a$. Here $\alpha_r$ means the already written
formula $\alpha_1$ or $\alpha_2$, according to the chosen anchor; it is
not a variable numerical parameter. This proves the algorithmic assertion.

An automorphism preserves atomic formulas by definition, hence Boolean
combinations of them; bijectivity also preserves truth under each
existential or universal quantifier. It therefore preserves every
parameter-free definable singleton set and fixes every vertex. This proves Theorem~\ref{thm:pointwise}.
\end{proof}

\begin{corollary}\label{cor:rigidity-parameters}
There is an algorithm that transforms a first-order sentence in the
graph language with finitely many named positive integers into a
parameter-free first-order sentence having the same truth value in
$\Dinf$.
\end{corollary}
\begin{proof}
Let $\varphi$ be the given sentence. For each distinct named integer
$a$ appearing in $\varphi$, construct its singleton definition
$\theta_a$. Replace that constant everywhere by a fresh variable $u_a$,
conjoin $\theta_a(u_a)$, and existentially quantify all the fresh
variables outside the resulting formula. Bound variables are renamed
first to avoid capture. Since each $\theta_a$ has exactly one solution,
the new sentence has the same truth value as $\varphi$.
\end{proof}

\subsection{A uniform bound on quantifier alternation}

We next bound the number of quantifier alternations in the definitions.
For an integer $j\geq1$, a formula is called $\Sigma_j$ if it has a
prenex presentation (all quantifiers placed before the matrix) with $j$ alternating quantifier blocks, beginning
with an existential block, and a quantifier-free matrix. The notation
$\Pi_j$ has the analogous meaning with a universal first block.
These are classes of formulas in the graph language, not the arithmetic
hierarchy. Blocks may be padded with unused variables, since the domain is
nonempty. Finite conjunctions and disjunctions preserve each of these
classes after renaming bound variables; $\Sigma_j$ is also closed
under existential quantification.

\begin{proposition}\label{prop:rigidity-prefix}
For each $a\in\N$, a parameter-free definition of the singleton $\{a\}$
in $\Dinf$ can be effectively constructed in each of the classes
$\Sigma_4$ and $\Pi_4$.
\end{proposition}
\begin{proof}
Every triangle has the positive regular common neighbor $\delta_+$.
Consequently, in $\Dinf$ the relation $U$ is equivalent to the
$\Pi_1$ formula
\[
T(r,a,b)\wedge\forall z\forall w\bigl(
(C(r,a,b,z)\wedge C(r,a,b,w))\longrightarrow z=w\bigr).
\]
For the remainder of this quantifier-prefix calculation, replace each
occurrence of $U$ by this $\Dinf$-equivalent formula. Its negation is
then $\Sigma_1$. The definition of
$\operatorname{End}$ has the form
\[
E(r,a)\wedge\exists b\bigl(
U(r,a,b)\wedge\forall c(c=b\vee\neg U(r,a,c))\bigr),
\]
which is $\Sigma_3$. In the definition of $P$, the first endpoint
condition is $\Sigma_3$, while
$\forall b(b=a\vee\neg\operatorname{End}(r,b))$ is $\Pi_3$.
Their conjunction, with the outer existential quantifier, is $\Sigma_4$.

The formulas $\alpha_1,\alpha_2$ above are both $\Sigma_4$:
their common-neighbor tests are $\Sigma_1$ and $\Pi_1$, respectively,
and their other ingredients are $P$, $\operatorname{End}$, and
inequalities. All belong to $\Sigma_4$ after adding unused quantifiers.

The finite path definitions use only existential quantification and
conjunctions of $\operatorname{End}$, $U$, and inequalities. Conjoining
the appropriate $\alpha_r$ therefore gives $\Sigma_4$ definitions
for each vertex of $N(1)\cup N(2)$. Substituting these definitions
in the four-neighbor construction again uses only existential
quantification and finite conjunctions. Every singleton definition
can consequently be chosen effectively in $\Sigma_4$, as claimed.
The integral-point computation chooses the four vertices while constructing
the formula; it is not an additional predicate inside that formula.
In fact, if $\delta_a(x)$ is the constructed $\Sigma_4$ singleton
definition, then
\[
\forall y\bigl(\delta_a(y)\longrightarrow x=y\bigr)
\]
is an equivalent $\Pi_4$ definition, since $\delta_a$ has exactly one
solution. Both forms are obtained effectively. The block lengths may depend on
$a$, and no optimality of the number of blocks is asserted.
\end{proof}

\section{Induced wheels}\label{sec:wheels}

For an integer $m\ge3$, write $W_{m+1}$ for the graph formed
by joining a new vertex, the \emph{hub} (or apex), to every vertex of a cycle
of length $m$, the \emph{rim}. Realizing a wheel as $D(V)$ requires
every pair of nonconsecutive rim vertices to be nonadjacent.
Batta, Hajdu and Pongr\'acz asked whether the square pyramid $W_5$
has such a realization \cite[Problem~6.3 in the arXiv version]{BHP}.

\begin{theorem}\label{wheel:wheels}
For $m=3$ and every integer $m\ge5$ there is a set $V$ of $m+1$
distinct positive integers for which $D(V)\cong W_{m+1}$.
\end{theorem}

The case $m=3$ is the classical Diophantine quadruple
$\{1,3,8,120\}$. An example for $m=5$ has hub $2$ and rim
\[
 12,\quad 420,\quad 48\,010\,200,\quad 47\,990\,604,\quad 2380
\]
in cyclic order. The square roots of the five spoke products plus
one are $5,29,9799,9797,69$. For the rim edges the corresponding
roots are $71,142001,48000401,337961,169$ in order, and all five
diagonals give nonsquares.

Our treatment of longer rims starts with a
parametrization of all neighbours of a fixed hub. In this
parametrization an arithmetic progression provides many consecutive
edges, and a descent argument rules out chords. The same descent
also restricts the possible configurations at the largest label of
a square pyramid.

The construction theorem is independent of the finite search for $W_5$
in Section~\ref{wheel:search-section}. We first give the elementary
root transformation used to verify every edge and exclude every chord.

\subsection{Adjacency in a neighbourhood}\label{wheel:sec:local}

Fix a positive integer $A$. Its neighbours correspond bijectively
to integers $p\ge2$ with $p^2\equiv1\pmod A$, via
\[
 v_A(p)=\frac{p^2-1}{A}.
\]
We call these integers $p$ the roots at $A$. No $v_A(p)$ equals
$A$ since $A^2+1$ is not a square. We say that two roots are adjacent
when their labels are adjacent. For real $p,u\ge2$ put
\[
 F_A(p,u)=pu+\sqrt{(p^2-1)(u^2-1)+A^2}.
\]
This function is strictly increasing in each variable and
$F_A(p,u')-F_A(p,u)\ge p(u'-u)$ for $u'>u\ge2$.

\begin{lemma}\label{wheel:root}
Let $A$ be a positive integer and let $2\le p<q$ be roots at $A$.
\begin{enumerate}
\item If $q-p=A$ or $p+q=A$, then $p$ and $q$ are adjacent.
\item If $q>A$ and the roots are adjacent, then either $q=p+A$
or there is a root $u\ge2$ adjacent to $p$, with
\begin{equation}\label{wheel:child}
 u\equiv pq\pmod A,\qquad
 q=F_A(p,u)=pu+At,\qquad t=\sqrt{v_A(p)v_A(u)+1}\in\Z_{\ge2}.
\end{equation}
\item Conversely, for any two adjacent roots $p,u$, the integer
$F_A(p,u)$ is a root adjacent to both.
\end{enumerate}
\end{lemma}
\begin{proof}
We have
\[
 A^2(v_A(p)v_A(q)+1)=(pq)^2-p^2-q^2+1+A^2 .
\]
This is $(pq-1)^2$ when $q-p=A$, and $(pq+1)^2$ when $p+q=A$.
The corresponding roots are divisible by $A$, which proves the first
claim.

For the second, put $u=pq-A\sqrt{v_A(p)v_A(q)+1}$. This is the
smaller root of $f(X)=X^2-2pqX+p^2+q^2-1-A^2$.
Since $q>A$, we have $f(0)>0$, whereas
$f(q/p)=(p^2-1)(1-q^2/p^2)-A^2<0$. Hence $0<u<q/p$.
Moreover $u\equiv pq\pmod A$, so $u^2\equiv1\pmod A$ and
$A\mid q-pu$. The identity
\begin{equation}\label{wheel:id}
 (q-pu)^2=(p^2-1)(u^2-1)+A^2
\end{equation}
now gives $q=p+A$ if $u=1$, and \eqref{wheel:child} otherwise.
The latter case excludes $u=p$, since $v_A(p)^2+1$ is not a square.
Conversely $q=F_A(p,u)$ for adjacent roots is integral and
$q\equiv pu\pmod A$. Thus $q$ is a root. Expanding \eqref{wheel:id}
gives $(pq-u)^2=(p^2-1)(q^2-1)+A^2$, and $A\mid pq-u$.
The same reasoning with $p,u$ interchanged proves the last assertion.
\end{proof}

\subsection{Constructions of induced rims}\label{wheel:sec:construct}

Each list below is cyclic and consists of roots at the specified
hub $A$. Applying $v_A$ entry by entry gives the rim labels.
We verify both the required edges and the absence of chords.

\subsubsection{Even lengths}
Let $m=2k+2$ with an integer $k\ge2$. The Diophantine quadruple
$\{k-1,k+1,4k,16k^3-4k\}$ suggests taking
\[
 A=16k^3-4k,\qquad x=4k^2-2k-1,\qquad w=4k^2+2k-1,\qquad z=8k^2-1 .
\]
Direct substitution gives $v_A(x)=k-1$, $v_A(w)=k+1$ and
$v_A(z)=4k$. The list is
\begin{equation}\label{wheel:even}
 x,\ z,\ A-z,\ 2A-z,\ \ldots,\ 2kA-z .
\end{equation}
The roots are distinct since $2\le x<w<z<A/2$.
The first edge follows from $4k(k-1)+1=(2k-1)^2$. The next pair
sums to $A$, and the subsequent steps have length $A$. Finally,
$xw=kA-z$ and $(k-1)(k+1)+1=k^2$, so
$F_A(x,w)=2kA-z$ gives the closing edge.

For the pair $x,A-z$ the product of the labels plus one equals
\[
 (k-1)v_A(A-z)+1=(4k(k-1))^2+2k-1,
\]
strictly between consecutive squares. Any remaining chord would have
larger root $q=jA-z$ for $2\le j\le2k$. A difference of $A$ gives
only consecutive terms, so \eqref{wheel:child} applies with smaller root
$p$. We distinguish the three possible positions of $p$.
\begin{itemize}
\item For $p=x$ we have $u\equiv-xz\equiv w\pmod A$, using
$xw\equiv-z$ and $x^2\equiv1\pmod A$. Thus $u\ge w$, forcing
$q\ge F_A(x,w)=2kA-z$. Equality gives only the closing edge.
\item For $p=z$ we have $u\equiv-1\pmod A$, so
$q>z(A-1)>2kA$.
\item For $p=iA-z$ with $1\le i<j$ we have $u\equiv1\pmod A$.
As $u\ge2$, this gives $q>(A-z)(A+1)>2kA$.
\end{itemize}
The last two inequalities follow from $z>4k$ and $A>2z$.
Thus \eqref{wheel:even} is an induced cycle.

\subsubsection{Lengths congruent to one modulo four}
For $m=4A+5$ with an integer $A\ge1$, take
\[
 2A+1,\ 3A+1,\ \ldots,\ (4A+6)A+1 .
\]
Consecutive differences equal $A$. With $p_0=2A+1$ and $u_0=A+1$
the closing edge follows from
$F_A(p_0,u_0)=2p_0u_0-1=(4A+6)A+1$.
For any adjacent pair $p<q$ in the list with $q-p>A$,
Lemma~\ref{wheel:root} gives $u\equiv1\pmod A$, hence $u\ge u_0$.
Since $p\ge p_0$, the strict monotonicity of $F_A$ permits only
the closing edge.

\subsubsection{Lengths congruent to three modulo four}
Write $m=4n+3$, where $n$ is an integer with $n=5$ or $n\ge7$. Put
\[
 h=\begin{cases}
 1&n\ \text{odd},\\
 2&4\mid n,\\
 4&n\equiv2\pmod4,
 \end{cases}
 \quad A=\frac{n^2-4}{h},\qquad x=\frac{A-n}{2},\qquad z=\frac{A+n}{2}.
\]
In each case $A\equiv n\pmod2$ and $A+h\equiv2n\pmod4$.
Consequently $x,z$ are integers with
$v_A(x)=(A-2n+h)/4$ and $v_A(z)=(A+2n+h)/4$ integral.
We have $2\le x<z<A$ and $x^2>4n$. Indeed $x=8,19,11,34$
for $n=5,7,8,9$, respectively. For $n\ge10$,
$x\ge(n^2-4n-4)/8\ge7n/10>2\sqrt n$.

Let $P=2x(A+x)-1$ and $Q=2z(A+z)-1$. Both are congruent to
$1$ modulo $A$ and $Q-P=4An$. Use the list
\begin{equation}\label{wheel:odd}
 x,\ z,\ Q,\ Q-A,\ Q-2A,\ \ldots,\ P .
\end{equation}
The first pair sums to $A$. For $p=x,z$ we have
$F_A(p,p+A)=2p(p+A)-1$, giving the edges $x,P$ and $z,Q$.
The $4n$ steps between $Q$ and $P$ complete a cycle on $4n+3$
vertices, since $P>A+z$.

A chord between $p<q$ in $[P,Q]$ would give
$u\equiv1\pmod A$ in \eqref{wheel:child}, so
$q-p\ge Ap\ge AP>4An=Q-P$. Now let $p=x$ or $z$ and suppose
$q\in[P,Q]$ is adjacent to $p$. We have $q>p+A$ and
$u\equiv p\pmod A$. Since $0<p<A$ and $u\ne p$, we have $u\ge p+A$.
Equality gives the known edge. If $u>p+A$, apply \eqref{wheel:child}
again to $p,u$. Its auxiliary root $v$ satisfies
$v\equiv pu\equiv1\pmod A$, so $v\ge A+1$ and
$u\ge p(A+1)+2A$. Hence
\[
 q-F_A(p,p+A)\ge p(u-p-A)>p^2A>4nA.
\]
This contradicts $q\le Q$ and completes the chord check.

\subsubsection{The remaining six lengths}
Write $[a,b]_s$ for $a,a+s,\ldots,b$ with the endpoint included.
The following lists complete the construction.
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrl@{}}
\toprule
$m$ & $A$ & Roots in cyclic order\\
\midrule
5 & 2 & $5,29,9799,9797,69$\\
7 & 1 & $181,4,3,11,10,179,180$\\
11 & 8 & $129,5,3,[65,121]_{8}$\\
15 & 3 & $79,5,[19,7]_{-3},[55,76]_{3}$\\
19 & 3 & $175,8,5,[19,10]_{-3},[139,172]_{3}$\\
27 & 4 & $153,7,[41,9]_{-4},[89,149]_{4}$\\
\bottomrule
\end{tabular*}
\end{center}
For completeness, write $p_i$ for the entries of a row in order.
They are distinct and $p_i^2\equiv1\pmod A$. For each $i<j$ set
$T_{ij}=v_A(p_i)v_A(p_j)+1$. Direct integer evaluation gives
$\lfloor\sqrt{T_{ij}}\rfloor^2=T_{ij}$ precisely for $j-i=1,m-1$.
The numbers of nonadjacent rim pairs are respectively
$5,14,44,90,152,324$.\par\smallskip
\noindent\begin{minipage}{\linewidth}
The following check, with \texttt{isqrt} denoting the integer square root,
gives the complete calculation for each expanded row.
\small
\begin{verbatim}
    assert len(p) == len(set(p)) == m and min(p) >= 2
    assert all((u*u-1) % A == 0 for u in p)
    v = [(u*u-1)//A for u in p]
    for j in range(m):
        for i in range(j):
            T = v[i]*v[j] + 1
            assert (isqrt(T)**2 == T) == (j-i in (1, m-1))
\end{verbatim}
\end{minipage}\par\smallskip
Together with the quadruple for $m=3$, these lists and the three
families prove Theorem~\ref{wheel:wheels}.
The standalone program \path{supplement/wheels/verify_examples.py}
performs these exact tests for every exceptional row and also verifies
the quadruple for $m=3$. It checks all spoke edges, all rim pairs,
positivity and distinctness. It uses only Python's standard-library
integer square root; no numerical tolerance enters the test. Run it
from the manuscript directory with
\begin{quote}\small\ttfamily
python3 supplement/wheels/verify\_examples.py
\end{quote}

\section{A finite search for square pyramids}\label{wheel:search-section}

We next give a reduction of the square-pyramid problem to a finite
enumeration for each bound on the labels. The following numerical
outcome is recorded separately as a reported computation.

\begin{computation}\label{wheel:wheelsearch}
No set $V\subseteq\{1,\ldots,10^{24}\}$ gives
$D(V)\cong W_5$.
\end{computation}

The counts below refer to the exhaustive searches documented by the
search implementation and its logs. Section~\ref{wheel:sec:reduce}
proves the reduction, and Section~\ref{wheel:sec:enum} describes
the enumeration and checks. The proof of Theorem~\ref{wheel:wheels}
uses only the constructions in Section~\ref{wheel:sec:construct}.

The original program has the reserved path
\path{supplement/coauthor_searches/wheels.py}; its associated input data
and run logs must accompany it for reproduction. The
\hyperref[sec:computational-material]{computational-material note in the introduction}
and \path{COMPUTATIONAL_SUPPLEMENT.txt} record the supplied artifacts.
The small checker \path{supplement/wheels/verify_examples.py} verifies
only the seven explicit wheels, not the large pyramid search.

\subsection{Reduction by the largest label}\label{wheel:sec:reduce}

\subsubsection{Descent on triples}
A \emph{Diophantine triple} is a set of three pairwise adjacent
labels. For $a<b<c$ in such a triple let
$r=\sqrt{ab+1}$, $s=\sqrt{ac+1}$ and $t=\sqrt{bc+1}$. Recall
the regular extensions \cite{Dujella}
\begin{equation}\label{wheel:extensions}
 d_{\pm}(a,b,c)=a+b+c+2abc\pm2rst .
\end{equation}
These expressions are symmetric in $a,b,c$. We call the triple
regular if $c=a+b+2r$.

\begin{lemma}\label{wheel:descent}
Let $a<b<c$ be a Diophantine triple of positive integers, and let
$d_\pm=d_\pm(a,b,c)$ be the two integers in \eqref{wheel:extensions}.
Then $0\le d_-<c<d_+$ and $d_+>4abc$.
A positive extension is adjacent to all three labels. Moreover,
$d_-=0$ exactly for a regular triple. If $e=d_->0$,
then $c=d_+(a,b,e)$.
\end{lemma}
\begin{proof}
The identity $ad_{\pm}+1=(at\pm rs)^2$ and its cyclic variants
give the adjacency assertions, since a positive extension cannot
equal an existing label. If the integer $d_-$ were negative, then
$cd_-+1\le1-c<0$, contradicting the same square identity for $c$.
Thus $d_-\ge0$. The two values in \eqref{wheel:extensions}
are the roots in $d$ of
\begin{equation}\label{wheel:symm}
 2(a^2+b^2+c^2+d^2)-(a+b+c+d)^2-4abcd-4=0.
\end{equation}
The left side at $d=c$ is $(a-b)^2-4c(a+b)-4abc^2-4<0$.
This proves the strict ordering, and $rst>abc$ gives the stronger
lower bound on $d_+$. At $d=0$ the equation gives
$c=a+b\pm2r$, of which only the plus sign gives $c>b$.
Finally, by symmetry $c$ is one of the extensions of $a,b,e$.
It exceeds all three and must be the larger extension.
\end{proof}

Replacing the largest member of a nonregular triple by $d_-$
therefore leads uniquely to a regular triple in finitely many steps.
Reversing the procedure consists of adjoining $d_+$ and retaining
any two of the old labels. By \eqref{wheel:symm}, the omitted positive
label is the smaller extension of the resulting triple. Thus the
reversal produces nonregular triples. This argument uses no
assumption about the regularity of arbitrary Diophantine quadruples.

\subsubsection{The largest label}
For an edge $a<D$ put $S=\sqrt{aD+1}$. Call $\{b,c\}$ a pair
for $(a,D)$ if $\{a,b,c\}$ is a Diophantine triple and
$D=d_+(a,b,c)$. We refer to $\{a,b,c\}$ as the lower triple.
For every $b<D$ adjacent to both $a$ and $D$ there are two
possibilities. If $\{a,b,D\}$ is regular, then $b=D+a-2S$,
so there is at most one such $b$. Otherwise Lemma~\ref{wheel:descent}
places $b$ in a pair for $(a,D)$. The two members of each such pair
are adjacent.

\begin{proposition}\label{wheel:twocases}
If an induced $W_5$ has maximum label $D$, then there is an edge
$a<D$ such that, writing $S=\sqrt{aD+1}$, one of the following
properties holds.
\begin{enumerate}
\item There are two distinct pairs for $(a,D)$. The hub is $a$ or
$D$, and one member of each pair can be chosen to give two opposite
rim vertices.
\item The hub is $a$, and the rim can be written $(D,b,c,E)$, with
$E=D+a-2S$ and $S-a>a$. The label $b$ belongs to a pair for
$(a,D)$, and $c$ belongs to a pair for $(a,E)$.
\end{enumerate}
\end{proposition}
\begin{proof}
First suppose $D$ is the hub. Each rim vertex $a$ has two rim
neighbours. At most one of them forms a regular triple with $a,D$.
Thus every rim vertex belongs to a lower triple with upper extension
$D$. It is smaller than $D/12$ by Lemma~\ref{wheel:descent}, since the
other two labels in that triple have product at least three
(the only smaller product of distinct positive integers is $1\cdot2$,
and $1,2$ are not adjacent).
For every rim edge $\{u,v\}$ we now have
\[
 u+v+2\sqrt{uv+1}\le2(u+v)+2<D
\]
using $D\ge5$. Thus neither rim neighbour of $a$ forms a regular
triple with $a,D$. They cannot belong to a single pair, as opposite
rim vertices are nonadjacent. This gives the first case.

Suppose next that $D$ lies on the rim and the hub is $a$. If
neither rim neighbour forms a regular triple with $a,D$, the same
argument gives the first case. Otherwise write the rim as
$(D,b,c,E)$ with $\{a,D,E\}$ regular. Now $\{a,D,b\}$ is
nonregular. At the hub $a$ write $p=\sqrt{ab+1}$ and
$R=\sqrt{ac+1}$. As $D>a$, we have $S>a$. The alternative
$S=p+a$ would make $\{a,D,b\}$ regular, so Lemma~\ref{wheel:root} gives
\[
 S=pu+at\ge2p+2a,\qquad
 t=\sqrt{v_a(p)v_a(u)+1}\ge2.
\]
The root for $E$ is $S-a>a$. We have $R<S$. If $S-a<R<S$,
Lemma~\ref{wheel:root}, applied to the adjacent roots $S-a,R$,
would give either $R=S$ or $R\ge2(S-a)+2a>S$.
Thus $R<S-a$, so $c<E$ and $E>a$.

It remains to show that $\{a,E,c\}$ is nonregular. Otherwise
$R=S-2a=pu+a(t-2)\ge pu\ge2p$ and
$pu=\sqrt{(av_a(p)+1)(av_a(u)+1)}>a$. The rim edge $b,c$
allows us to apply Lemma~\ref{wheel:root} to $p,R$. Write
$R=pv+at'$ with $v=t'=1$ in the case $R=p+a$, and with $v,t'$
as in \eqref{wheel:child} otherwise. The inequalities $R<S$ and the
strict monotonicity in \eqref{wheel:child} give $1\le v<u$ and
$1\le t'<t$. Consequently
\[
 2a=S-R=p(u-v)+a(t-t')
\]
forces $t-t'=1$ and $p(u-v)=a$. This contradicts $p\ge2$ and
$\gcd(p,a)=1$. Hence $c$ belongs to a pair for $(a,E)$, proving
the second case.
\end{proof}

\subsection{Exhaustive enumeration}\label{wheel:sec:enum}

\subsubsection{Recovering regular lower triples}
Let $\{b,c\}$ be a pair for $(a,D)$ with $b<c$. Put
$x=\sqrt{ab+1}$, $y=\sqrt{ac+1}$. Then
$S=xy+a\sqrt{bc+1}$. If the lower triple is regular, the largest
of $a,b,c$ is either $c$ or $a$. In the first case $c=a+b+2x$,
so $y=x+a$. In the second case $a=b+c+2\sqrt{bc+1}$ gives
$x=b+\sqrt{bc+1}$ and $y=c+\sqrt{bc+1}$, so $x+y=a$.
The square identity of Lemma~\ref{wheel:root} now gives the following
tests.
\begin{center}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Relation & Root & Congruence & Discriminant\\
\midrule
$y-x=a$ & $S=2xy-1$ & $S\equiv 1\pmod{2a}$ & $(x+y)^2=a^2+2(S+1)$\\
$x+y=a$ & $S=2xy+1$ & $S\equiv-1\pmod{2a}$ & $(y-x)^2=a^2-2(S-1)$\\
\bottomrule
\end{tabular*}
\end{center}
Within each row, $a,S$ determine $x,y$ uniquely. The second row
requires $a\ge5$. An extension root $S$ in one row cannot equal an
extension root in the other, as this would give $2a\mid2$.
Nor can two extension roots for the same $a$
differ by $a$. Within a row their difference is a multiple of $2a$,
and across rows a difference of $a$ would give $a\mid2$.
Thus in either case of Proposition~\ref{wheel:twocases} at least one lower
triple is nonregular. It suffices to enumerate all such triples,
recovering regular ones by these tests and checking the resulting
labels in \eqref{wheel:extensions}.

\subsubsection{Bounding the enumeration}
Let $N$ bound the largest label. Start with a regular triple
$i<j<k=i+j+2r$, where $ij=r^2-1$. Its upper extension is
\[
 d=d_+(i,j,k)=4r(i+r)(j+r).
\]
Since $i+j\ge2\sqrt{r^2-1}>2r-1$, we have $k\ge4r$. The first
nonregular triple along a reversed descent consists of $d$ and two
labels from $i,j,k$. Its upper extension $e$ satisfies
\[
 e>4ijd>16(ij)^2k\ge64r(r^2-1)^2 .
\]
All later upper extensions are larger. For $N=10^{24}$, therefore,
it suffices to take $2\le r\le27\,464$. For each $r$ the
factorizations of $r-1$ and $r+1$ give all divisors $i<r$ of
$r^2-1$, with $j=(r^2-1)/i$. The algorithm follows all three branches
at each step. A branch is discarded as soon as the lower bound
$4abc$ for its next extension is at least $N$ or the extension
itself exceeds $N$. Lemma~\ref{wheel:descent} proves completeness.

\subsubsection{Testing the two cases}
Index each retained nonregular lower triple by its upper extension
$D$. For each choice of $a$ in this triple, form $S=\sqrt{aD+1}$.
Look up the potential partners at the roots $S,S-a,S+a$, with
upper labels $D,D+a-2S,D+a+2S$, respectively. In each lookup use
both the index and the two discriminant tests. Only roots greater
than $a$ and upper labels at most $N$ are needed. Both signs are
necessary because either lower triple may be the nonregular one.

For distinct pairs at the same root, choose one member of each,
say $b,c$, requiring them to be distinct and nonadjacent. Try each
of $a,D$ as hub and the other as a rim vertex. The missing vertex
must be smaller than $D$ and adjacent to the hub and to both $b,c$.
For pairs at consecutive roots, choose $b,c$ in the second case of
Proposition~\ref{wheel:twocases} and test the edge $b,c$.
In both cases test all ten unordered pairs on the five labels,
including both forbidden diagonals.

To find the missing vertex in the first case, it is enough to
enumerate all common neighbours of an edge $i<j$ up to $D-1$,
taking $i,j$ to be the hub and $b$ in increasing order. Below $j$
the possibilities are the positive value of $i+j-2\sqrt{ij+1}$
if it exists, and both members of every pair for $(i,j)$.
For a common neighbour above $j$, repeated application of $d_-$
with $i,j$ fixed gives a strictly decreasing sequence until it
reaches zero or a common neighbour below $j$. Reversing the sequence
uses $z\mapsto d_+(i,j,z)$, starting at each of the listed
values and at zero, with $d_+(i,j,0)=i+j+2\sqrt{ij+1}$.
This proves that all necessary completions are tested.

\subsubsection{Counts and checks}
Table~\ref{wheel:tab:wheel} reports the enumeration. Its middle columns
count pairs of distinct lower triples at the same root and pairs
at roots differing by the hub parameter $a$, before testing the
remaining rim conditions. The original program \texttt{wheels.py} uses integer arithmetic, and its
log lists the candidates individually. For $N=10^{24}$ the four
equal-root cases occur at
\[
 \begin{aligned}
 &(1,1124864520), &&(120,10778986831096),\\
 &(528,22929452257545400), &&(528,7062345445140145061720).
 \end{aligned}
\]
For each of the thirteen consecutive-root cases, all four possible
choices of $b,c$ fail the test that $bc+1$ be a square.
\begin{table}[htbp]
\caption{Search for induced square pyramids. The triple count includes
only nonregular lower triples with $d_+\le N$.}\label{wheel:tab:wheel}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$N$&Largest $r$ tested&Triples&Equal roots&Consecutive roots&$W_5$\\
\midrule
$10^6$&6&31&0&1&0\\
$10^{12}$&109&2\,207&1&6&0\\
$10^{24}$&27\,464&1\,515\,985&4&13&0\\
\bottomrule
\end{tabular*}
\end{table}

At $N=10^{12}$ a second enumeration retained all regular lower
triples as well, using only $d>16r(r^2-1)$ for the initial cutoff.
It generated $59\,046$ quadruples and gave the same two lists of
candidates. At $N=4000$ the lists of common neighbours agreed with
direct intersections for all $18\,478$ edges. A direct search at
$N=10^6$ built the graph on the neighbours of every possible hub
and tested each for an induced four-cycle. It counted $7\,974\,990$
edges, $3\,488\,117$ triangles and $384\,953\,743$ pairs of
neighbours over all hubs, with no induced $W_5$.

\subsection{Local conditions and the unresolved case}

A direct description of the remaining problem uses simultaneous
Pell equations. If $A$ is the hub and $b,c$ are opposite rim
vertices, each of the other two vertices $z$ must give
\[
 X^2=Az+1,\qquad bX^2-AY_b^2=b-A,\qquad
 cX^2-AY_c^2=c-A .
\]
Here $z=(X^2-1)/A$ must be a positive integer. Conversely, for
nonadjacent neighbours $b,c$ of $A$, two distinct such labels
$z_1,z_2$ with $z_1z_2+1$ nonsquare give the required wheel.

For example, the first two equations imply
$(bX)^2-AbY_b^2=b(b-A)$. The analogous equation with $b$ replaced
by $c$ has to use the same value of $X$. Even two such common
solutions would still require the nonsquare test for $z_1z_2+1$.

Testing square residues for a fixed finite collection of moduli
cannot by itself rule out this configuration. Take their least
common multiple together with $3$, and write it as $3^e L$ with
$3\nmid L$. Let the hub be zero modulo $3^e L$ and every rim label
zero modulo $L$. Prescribe the cyclic residues $1,-1,1,-1$ modulo
$3^e$ on the rim. Distinct positive representatives exist by the
Chinese remainder theorem. Every required product plus one is a
square modulo $3^e L$, whereas both diagonals give $2$ modulo $3$.
Computation~\ref{wheel:wheelsearch} restricts a possible realization
to labels with maximum exceeding $10^{24}$. Neither this finite
calculation nor the local congruences settle unrestricted existence.

\section{An excluded family of apex-one pyramids}\label{sec:pyramids}

An \emph{induced pyramid} is a graph on five vertices consisting of a
cycle of length four and one further vertex adjacent to all four cycle
vertices. We call the latter vertex the \emph{apex} and the cycle the
\emph{rim}. Each rim edge, together with the apex, forms an
\emph{apex triangle}. Two such triangles are adjacent when their rim
edges share a vertex, and opposite when their rim edges are disjoint.
We prove the following uniqueness statement and deduce an exclusion
for pyramids whose apex has label $1$.

\begin{theorem}[Computer-assisted]\label{thm:apex-one-common}
For every integer $s\ge3$, the only positive integer $x$ for which
\[
 x+1,\qquad s(s-2)x+1,\qquad s(s+2)x+1
\]
are all squares of integers is $x=s^2-1$.
\end{theorem}

The proof below is computer-assisted. A complete recurrence
parametrization reduces the problem to squares in a sequence.
Polynomial inequalities exclude every index $1\le n\le30$ other
than $n=2$, uniformly in $s$. The simultaneous approximation theorem of Saradha and Sharma
\cite[Theorem~1.1]{SaradhaSharma} bounds the remaining indices for
$s\ge97$. For $3\le s\le96$, Matveev's theorem
\cite{Matveev}, in the real-field formulation of
\cite[Theorem~9.4]{BMS}, gives an initial bound, which an explicit
integer-distance argument reduces to the same thirty indices.
All remaining finite calculations use exact integers, rational
polynomials, or rigorously enclosing intervals. The certificate
format and independent checkers are specified below; this is not a
proof-assistant formalization.

\subsection{The graph interpretation}
For a Diophantine triple of distinct positive integers $a,b,c$, define
its \emph{lower regular completion} by
\[
 d_-(a,b,c)=a+b+c+2abc
       -2\sqrt{(ab+1)(ac+1)(bc+1)}.
\]
The square root is a positive integer. The value $d_-$ is allowed to
be zero, although zero is not a vertex of our graphs. Every neighbor
of $1$ has a unique expression $a^2-1$ with an integer $a\ge2$.
For such integer roots put
\begin{equation}\label{eq:pyramid-root-product}
 F(a,b)=(a^2-1)(b^2-1)+1.
\end{equation}

\begin{lemma}\label{lem:pyramid-zero}
Let $a,b\ge2$ be distinct integers such that $F(a,b)=j^2$ for a
positive integer $j$. Then
\begin{equation}\label{eq:pyramid-lower-root}
 d_-(1,a^2-1,b^2-1)=(ab-j)^2-1.
\end{equation}
This completion is zero if and only if $|a-b|=1$.
\end{lemma}
\begin{proof}
Substituting the three square roots $a,b,j$ in the definition of
$d_-$ and using $j^2=a^2b^2-a^2-b^2+2$ gives
\eqref{eq:pyramid-lower-root}. Since
$a^2b^2-j^2=a^2+b^2-2>0$, the integer $ab-j$ is positive.
Thus $d_-=0$ is equivalent to $j=ab-1$. Finally,
\[
 (ab-1)^2-F(a,b)=(a-b)^2-1,
\]
which proves both directions.
\end{proof}

\begin{corollary}\label{thm:pyramid-adjacent-zero}
An induced Diophantine pyramid with apex $1$ cannot have two adjacent
apex triangles whose lower regular completions are both zero.
Equivalently, it cannot have three consecutive rim labels
\[
 s(s-2),\quad s^2-1,\quad s(s+2)\qquad(s\ge3).
\]
\end{corollary}
\begin{proof}
Let the two triangles share the rim vertex $s^2-1$.
Lemma~\ref{lem:pyramid-zero} makes the roots at the two neighboring
rim vertices consecutive to $s$. Since the vertices are distinct,
these roots must be $s-1$ and $s+1$, and their positivity as vertex
roots requires $s\ge3$. The fourth rim vertex would be a common
neighbor of $1,s(s-2),s(s+2)$ different from $s^2-1$, contrary to
Theorem~\ref{thm:apex-one-common}, proved below.
\end{proof}

\subsection{A complete recurrence parametrization}
For a fixed integer $s\ge3$ define
\begin{equation}\label{eq:pyramid-recurrence}
 U_0(s)=0,\qquad U_1(s)=1,\qquad
 U_{n+1}(s)=sU_n(s)-U_{n-1}(s)\quad(n\ge1).
\end{equation}
The index $n$ refers to this sequence, not to a position on the rim.
When $s$ is fixed we omit it from the notation.

\begin{lemma}\label{lem:pyramid-parametrization}
The positive integer common neighbors of $s(s-2)$ and $s(s+2)$ are
exactly
\begin{equation}\label{eq:pyramid-xn}
 x_n(s)=\frac{U_n(s)U_{n+1}(s)}s\qquad(n\ge1).
\end{equation}
They satisfy
\begin{align}
 s(s-2)x_n+1&=(U_{n+1}-U_n)^2,\label{eq:pyramid-minus-square}\\
 s(s+2)x_n+1&=(U_{n+1}+U_n)^2.\label{eq:pyramid-plus-square}
\end{align}
The sequence $x_n$ strictly increases for $n\ge1$, and
\begin{equation}\label{eq:pyramid-growth}
 x_n\ge(s-1)^{2n-2},\qquad
 s\sqrt{x_n+1}>s(s-1)^{n-1}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose that $A^2=s(s-2)x+1$ and $B^2=s(s+2)x+1$ with positive
integers $A,B,x$. Then $B>A$, and $B^2-A^2=4sx$ makes $A,B$ have
the same parity. The integers
$H=(A+B)/2$ and $J=(B-A)/2$ therefore satisfy $H>J>0$ and
\[
 HJ=sx,\qquad H^2+J^2=s^2x+1,\qquad H^2+J^2-sHJ=1.
\]
We classify the positive integer solutions of the last equation
with $H>J$. If $J=1$, then $H=s$. If $J>1$, put $K=sJ-H$.
The equation gives
\[
 K=\frac{J^2-1}{H},\qquad 0<K<J.
\]
The pair $(J,K)$ satisfies the same equation. Each repetition
strictly decreases its smaller positive entry, so the procedure
terminates at $(s,1)$. The reverse step is uniquely
$(J,K)\mapsto(sJ-K,J)$. Reversing all steps therefore gives precisely
$(H,J)=(U_{n+1},U_n)$ for $n\ge1$.

For the converse, the expression
$U_{n+1}^2+U_n^2-sU_nU_{n+1}$ equals $1$ at $n=1$ and is unchanged
when the recurrence replaces $(U_{n+1},U_n)$ by
$(sU_{n+1}-U_n,U_{n+1})$. Thus it always equals $1$.
Modulo $s$, the recurrence is $U_{n+1}\equiv-U_{n-1}$, so every
term with even index is divisible by $s$. The quotient in
\eqref{eq:pyramid-xn} is consequently an integer. Expanding the
squares proves \eqref{eq:pyramid-minus-square} and
\eqref{eq:pyramid-plus-square}.

Starting from $U_1=1$ and $U_2=s$, the recurrence proves successively
that $U_{n+1}>U_n>0$ for $n\ge1$ and
$U_{n+1}\ge(s-1)U_n$. In particular,
$U_n\ge(s-1)^{n-1}$ and $U_{n+1}\ge s(s-1)^{n-1}$.
Their product proves \eqref{eq:pyramid-growth}; positivity and strict
increase prove the corresponding assertion about $x_n$.
\end{proof}

It remains to show that $x_n(s)+1$ is square precisely at $n=2$.
The first two values are $x_1+1=2$ and $x_2+1=s^2$.
For the finite calculations it is useful that
\begin{equation}\label{eq:pyramid-xrec}
 x_0=0,\qquad x_1=1,\qquad
 x_{n+2}=(s^2-2)x_{n+1}-x_n+1\quad(n\ge0).
\end{equation}
To verify this identity, substitute \eqref{eq:pyramid-xn} and
$U_{n+2}=sU_{n+1}-U_n$; after collecting terms, the remaining
constant is $U_{n+1}^2+U_n^2-sU_nU_{n+1}=1$.

\subsection{The first thirty indices, uniformly in the parameter}

\begin{lemma}\label{lem:pyramid-initial-indices}
For every integer $s\ge3$ and every $1\le n\le30$, the number
$x_n(s)+1$ is an integer square if and only if $n=2$.
\end{lemma}
\begin{proof}[Computer-assisted proof]
The cases $n=1,2$ were computed above. For $3\le n\le30$, put
$f_n(s)=x_n(s)+1$. The recurrence \eqref{eq:pyramid-xrec} makes
$f_n$ a monic polynomial in $\Z[s]$ of degree $2n-2$.
Let $P_n\in\mathbb Q[s]$ be the polynomial of degree $n-1$ with
leading coefficient $1$ such that
$\deg(f_n-P_n^2)<n-1$. Its coefficients are obtained successively
by matching the coefficients of $s^{2n-3},s^{2n-4},\ldots,s^{n-1}$
in $P_n^2$ and $f_n$; each step is a linear equation with coefficient
$2$ for the next unknown coefficient. Thus $P_n$ is determined
uniquely using rational arithmetic.

For each index the supplement records a positive integer $D_n$
clearing the denominators of $P_n$, a sign $\epsilon_n\in\{-1,1\}$,
and an integer $M_n\ge3$. It verifies that the three polynomials
\begin{equation}\label{eq:pyramid-poly-cert}
 P_n-\frac1{D_n},\qquad
 \epsilon_n(f_n-P_n^2),\qquad
 \epsilon_n\bigl((P_n+\epsilon_n/D_n)^2-f_n\bigr)
\end{equation}
have strictly positive constant coefficient and nonnegative other
coefficients after replacing $s$ by $t+M_n$.
Consequently all three expressions are positive for real $s\ge M_n$.
They imply respectively
\[
 \begin{cases}
 P_n(s)<\sqrt{f_n(s)}<P_n(s)+1/D_n,&\epsilon_n=1,\\
 P_n(s)-1/D_n<\sqrt{f_n(s)}<P_n(s),&\epsilon_n=-1.
 \end{cases}
\]
The first polynomial in \eqref{eq:pyramid-poly-cert} ensures that
both endpoints are positive. For integral $s$, the endpoints are
consecutive multiples of $1/D_n$, so neither open interval contains
an integer. This excludes every $s\ge M_n$.

The thresholds used in these certificates are as follows.
\begin{center}
\small
\begin{tabular}{c|rrrrrrr}
$n$&3&4&5&6&7&8&9\\
$M_n$&3&3&3&3&3&6&3\\\hline
$n$&10&11&12&13&14&15&16\\
$M_n$&48&3&96&6&384&6&768\\\hline
$n$&17&18&19&20&21&22&23\\
$M_n$&24&6144&48&12288&48&49152&96\\\hline
$n$&24&25&26&27&28&29&30\\
$M_n$&98304&192&786432&384&1572864&768&6291456
\end{tabular}
\end{center}
For each index the finitely many integers $3\le s<M_n$ are tested
by evaluating \eqref{eq:pyramid-xn} and comparing $x_n+1$ with the
square of its integer square root. All $8\,819\,451$ tests are
negative. The rational coefficient checks and these finite tests
constitute the certificates for the assertion.

For a small example that can be checked directly,
\[
 f_5=s^8-7s^6+16s^4-13s^2+4,\qquad
 P_5=s^4-\frac72s^2+\frac{15}{8}.
\]
Here
\[
 f_5-P_5^2=\frac{s^2}{8}+\frac{31}{64}>0,\qquad
 (P_5+1/8)^2-f_5=\frac{s^2(s^2-4)}4>0
\]
for every $s\ge3$, while $P_5(s)\in\frac18\Z$ for integral $s$.
The other indices are checked by exactly the same coefficient
criterion, with the thresholds displayed above.
\end{proof}

\subsection{Simultaneous approximation for large parameters}
We state explicitly the specialization of the external approximation
result needed here. Saradha and Sharma \cite[Theorem~1.1]{SaradhaSharma}
apply their theorem to $(1-a/N)^\nu,(1+a/N)^\nu$. With
$a=2$, $\nu=1/2$ and $N=s$, their constants are $e'=4/3$, $e''=168$.
For every integer $s\ge97$, every $A,B\in\Z$ and every integer
$Q\ge1$, the conclusion is
\begin{equation}\label{eq:pyramid-ss-input}
 \max\left\{\left|\sqrt{1-2/s}-A/Q\right|,
             \left|\sqrt{1+2/s}-B/Q\right|\right\}
 >c_s Q^{-\lambda_s},
\end{equation}
where
\begin{align}
 \lambda_s&=1+\frac{\log(8\sqrt3s+32)}
                         {\log(81(s^2-4)/512)},\label{eq:pyramid-lambda}\\
 c_s&=\frac{\sqrt{1-2/s}}{89600s}
       \left(1+\frac4{s\sqrt3}\right)^{-3/2}
       \left(\frac{567s}{s-2}\right)^{1-\lambda_s}.
       \label{eq:pyramid-cs}
\end{align}
The source requires $N\ge6.794(e')^2a^3$ and at least one irrational
target. The numerical threshold is less than $97$.
Furthermore $s(s-2)=(s-1)^2-1$ lies strictly between consecutive
integer squares for $s\ge3$, so $\sqrt{1-2/s}$ is irrational.
No coprimality condition on $A,B,Q$ is required.

\begin{lemma}\label{lem:pyramid-large-s}
For every integer $s\ge97$, $x_n(s)+1$ is an integer square only
when $n=2$.
\end{lemma}
\begin{proof}
Suppose $x_n+1=q^2$ with $q\in\N$, and take
$A=U_{n+1}-U_n$, $B=U_{n+1}+U_n$ and $Q=sq$.
Writing $\theta_\pm=\sqrt{1\pm2/s}$, the square identities give
\[
 \theta_-^2-(A/Q)^2=\frac{\theta_-^2-s^{-2}}{q^2}>0,
 \qquad
 \theta_+^2-(B/Q)^2=\frac{\theta_+^2-s^{-2}}{q^2}>0.
\]
Factoring these differences bounds the errors respectively by
$\theta_-/q^2$ and $\theta_+/q^2$, hence their maximum is less than
$2s^2/Q^2$.

To bound the constants in \eqref{eq:pyramid-ss-input}, set
$H_s=14s+32$ and $J_s=81(s^2-4)/512$.
We have $8\sqrt3s+32<H_s<J_s$ for $s\ge97$: the second inequality,
after multiplication by $512$ and substitution $s=97+t$, is
$81t^2+8546t+50125>0$. Thus $1<\lambda_s<2$.
The three factors in \eqref{eq:pyramid-cs} other than $(89600s)^{-1}$
exceed respectively $9/10$, $9/10$, and $1/600$.
Indeed $(1+4/(s\sqrt3))^{-3/2}>(1+4/s)^{-2}>9/10$,
and $1<567s/(s-2)<600$ while $-1<1-\lambda_s<0$.
It follows that $c_s>1/(10^8s)$, and comparison of the two error
bounds proves
\begin{equation}\label{eq:pyramid-Q-upper}
 Q^{2-\lambda_s}<2\cdot10^8s^3.
\end{equation}

First take $s\ge2000$. Then $H_s\le15s$, $J_s>(3/20)s^2$, and
\[
 \frac{(15s)^5}{((3/20)s^2)^4}=
       \frac{1500000000}{s^3}<1.
\]
Consequently $\lambda_s<9/5$, so
$Q^{1/5}<2\cdot10^8s^3$. By
Lemma~\ref{lem:pyramid-initial-indices}, a solution other than
$n=2$ has $n\ge31$. The growth bound
\eqref{eq:pyramid-growth} then gives
$Q>s(s-1)^{30}>s^{31}/2^{30}$.
These inequalities imply
\[
 s^{16}<(12800000000)^5,
\]
contradicting $2000^{16}>(12800000000)^5$.

For each of the $1903$ integers $97\le s<2000$, choose an integer
$M\ge2$ for which $H_s^M<J_s^{M-1}$; such a choice exists because
$1<H_s<J_s$. It proves $\lambda_s<2-1/M$, and hence
$Q<(2\cdot10^8s^3)^M$ by \eqref{eq:pyramid-Q-upper}.
Choose an integer $N\ge2$ satisfying
\begin{equation}\label{eq:pyramid-large-cert}
 s(s-1)^{N-1}\ge(2\cdot10^8s^3)^M.
\end{equation}
The growth bound excludes every $n\ge N$. Both inequalities for
$M,N$ are checked with rational or integer arithmetic.
For each parameter, the supplement tests every $1\le n<N$ exactly
using \eqref{eq:pyramid-xn}. There are $77\,185$ such tests, the
largest tested index is $776$, and every square occurs at $n=2$.
These finite calculations exhaust the remaining parameter range.
\end{proof}

\subsection{The remaining ninety-four parameters}
Fix an integer $3\le s\le96$ and suppose that $x_n+1=q^2$ for
$n\ge31$. Put
\[
 b=s(s-2),\quad N=b-1,\quad C=s(s^2-4),\qquad
 \alpha=\frac{s+\sqrt{s^2-4}}2,\quad \beta=s-1+\sqrt b.
\]
These are fixed for the present parameter, and $\beta>\alpha>s-1\ge2$.
The first square identity gives a positive integer $A$ satisfying
$A^2=bq^2-N$.

\begin{lemma}\label{lem:pyramid-seeds}
There are integers $m\ge0$, $A_0\ge1$, and $1\le q_0\le s-2$ such
that
\begin{equation}\label{eq:pyramid-seeds}
 A+q\sqrt b=(A_0+q_0\sqrt b)\beta^m,
 \qquad A_0^2=b(q_0^2-1)+1.
\end{equation}
The seed $\gamma=A_0+q_0\sqrt b$ can be chosen in the interval
$[\sqrt N,\beta\sqrt N)$.
\end{lemma}
\begin{proof}
The number $\eta=A+q\sqrt b$ has norm $-N$ and exceeds $\sqrt N$,
since its conjugate is $-N/\eta$ and
$A=(\eta-N/\eta)/2>0$.
The number $\beta$ has norm $1$, with inverse $s-1-\sqrt b$.
Choose the unique integer $m\ge0$ for which
$\gamma=\eta\beta^{-m}\in[\sqrt N,\beta\sqrt N)$.
Multiplication by $\beta^{-1}$ preserves integer coefficients in
$\Z[\sqrt b]$, so write $\gamma=A_0+q_0\sqrt b$ with $A_0,q_0\in\Z$.
Its norm remains $-N$, giving
\[
 A_0=\frac{\gamma-N/\gamma}{2}\ge0,
 \qquad q_0=\frac{\gamma+N/\gamma}{2\sqrt b}>0.
\]
On $[\sqrt N,\infty)$ the function $u+N/u$ is increasing, and hence
\[
 q_0<\frac{(\beta+\beta^{-1})\sqrt N}{2\sqrt b}
       =(s-1)\sqrt{N/b}<s-1.
\]
The norm equation is the second equation of
\eqref{eq:pyramid-seeds}; it prevents $A_0=0$, since then
$bq_0^2=b-1$. This proves all assertions. The argument does not
require $\beta$ to be a fundamental unit.
\end{proof}

We next obtain an exponentially small, nonzero expression to which
Matveev's theorem applies. For the seed arising in
Lemma~\ref{lem:pyramid-seeds}, define
\begin{gather*}
 \kappa=\frac{s+2}{4},\qquad \gamma_3=\kappa\gamma^2,
 \qquad X=\alpha^{2n+1},\qquad Z=\gamma_3\beta^{2m},\\
 T=\kappa N=\frac{s^3-5s-2}{4},\qquad
 D=\frac{s^3-5s+2}{2}.
\end{gather*}
The closed expression
$U_n=(\alpha^n-\alpha^{-n})/(\alpha-\alpha^{-1})$ follows by
checking its two initial values and the recurrence. Its product gives
\[
 x_n=\frac{X+X^{-1}-s}{C}.
\]
On the other hand, \eqref{eq:pyramid-seeds} gives
$q=(\gamma\beta^m+N\gamma^{-1}\beta^{-m})/(2\sqrt b)$.
Squaring this equality and multiplying by $C$ yields
\[
 Cq^2=Z+T^2/Z+2T.
\]
Comparison with $q^2=x_n+1$ therefore gives the exact identity
\begin{equation}\label{eq:pyramid-exact-Z}
 Z+T^2/Z=X+X^{-1}+D.
\end{equation}

For $s\ge3$ and $n\ge2$, one has
$X>(s-1)^5>s^3$, $0<T<s^3/4$, and $s^3/4<D<s^3/2$.
For completeness, the two non-immediate polynomial inequalities here
follow on writing $s=t+3$, because
\[
 (s-1)^5-s^3=t^5+10t^4+39t^3+71t^2+53t+5>0,
\]
and $s^3-10s+4=t^3+9t^2+17t+1>0$.
Since $Z\ge T$ and $u+T^2/u$ is strictly increasing for $u>T$,
while $T^2/X<s^3/16<D$, equation \eqref{eq:pyramid-exact-Z}
implies $Z>X$. It follows that
\begin{equation}\label{eq:pyramid-small-linear}
 0<\Lambda:=\frac ZX-1<\frac{s^3}{X},\qquad
 0<L:=\log(Z/X)<\Lambda.
\end{equation}
In particular, nonvanishing has been proved, not assumed.
Also $Z<2X$, $\gamma_3>1$, and $\beta>\alpha>2$ imply
$\alpha^{2m}<2\alpha^{2n+1}$, and therefore $m\le n$.
Here $m>0$: if $m=0$, then $q=q_0\le s-2$, whereas monotonicity of
$x_n$ gives $q^2=x_n+1\ge x_2+1=s^2$.

\paragraph{An initial bound from Matveev's theorem.}
For a nonzero algebraic number $z$ of degree $e$, with conjugates
$z_1,\ldots,z_e$ and primitive integer minimal polynomial of positive
leading coefficient $a_0$, its absolute logarithmic height is
\[
 h(z)=\frac1e\left(\log a_0+
                    \sum_{i=1}^{e}\log\max(1,|z_i|)\right).
\]
We use the following real-field form of Matveev's estimate
\cite[Theorem~9.4]{BMS}, derived there from \cite{Matveev}.
For positive real algebraic numbers $g_1,g_2,g_3$ in a real number
field of degree $d$, integer exponents $e_1,e_2,e_3$, and
$g_1^{e_1}g_2^{e_2}g_3^{e_3}-1\ne0$, choose
\[
 B_0\ge\max(1,|e_1|,|e_2|,|e_3|),\qquad
 H_i\ge\max(dh(g_i),|\log g_i|,0.16).
\]
Then
\begin{equation}\label{eq:pyramid-matveev}
 \log|g_1^{e_1}g_2^{e_2}g_3^{e_3}-1|
 >-1.4\cdot30^6\cdot3^{9/2}d^2(1+\log d)
                 (1+\log B_0)H_1H_2H_3.
\end{equation}

Apply this with $(g_1,g_2,g_3)=(\beta,\alpha,\gamma_3)$ and
$(e_1,e_2,e_3)=(2m,-(2n+1),1)$. Their field
$\mathbb Q(\sqrt b,\sqrt{s^2-4})$ is real of degree at most $4$.
The units $\alpha,\beta$ have heights
$\frac12\log\alpha,\frac12\log\beta$, and satisfy
$\alpha<s$, $\beta<2s$.
Both conjugates of the algebraic integer $\gamma$ have absolute
value less than $2s^2$: indeed $q_0<s$,
$A_0<q_0\sqrt b<s^2$, and the conjugate is $A_0-q_0\sqrt b$.
Thus $h(\gamma)<\log(2s^2)$. The elementary height inequalities
$h(uv)\le h(u)+h(v)$ and $h(u^2)=2h(u)$ give
\[
 h(\gamma_3)<2\log(2s^2)+\log(s+2)<5\log(2s).
\]
Also $1<\gamma_3<2s^5$, so $|\log\gamma_3|<5\log(2s)$.
For $s\le96$, the choices
\[
 H_1=22,\qquad H_2=19,\qquad H_3=211,\qquad B_0=4n
\]
therefore meet every hypothesis. For example,
$4\log192<22$, $4\log96<19$, and $40\log192<211$
are deliberately generous bounds for the height requirements.
The product $22\cdot19\cdot211=88198<10^5$, and
\[
 1.4\cdot30^6\cdot3^{9/2}\cdot16(1+\log4)<2\cdot10^{13}.
\]
Consequently \eqref{eq:pyramid-matveev} implies
\[
 \log\Lambda>-2\cdot10^{18}(1+\log(4n)).
\]
The upper bound in \eqref{eq:pyramid-small-linear}, together with
$\alpha>2$, gives $\log\Lambda<17-n$. Hence
\[
 n<17+2\cdot10^{18}(1+\log(4n)).
\]
This is impossible for $n\ge10^{21}$: the left side minus the right
side is increasing there, and at the endpoint
$1+\log(4\cdot10^{21})<52$ and
$17+2\cdot10^{18}\cdot52<10^{21}$.
We have proved
\begin{equation}\label{eq:pyramid-index-bound}
 n<10^{21},\qquad 0\le m\le M:=10^{21}+3.
\end{equation}
The interval checker also verifies the elementary numerical
logarithmic inequalities just used.

\paragraph{Reduction to thirty indices.}
Set
\[
 \tau=\frac{\log\beta}{\log\alpha},\qquad
 \mu=\frac12\left(\frac{\log\gamma_3}{\log\alpha}-1\right).
\]
Dividing the bound on $L$ in \eqref{eq:pyramid-small-linear} by
$2\log\alpha$ gives, with a larger convenient constant,
\begin{equation}\label{eq:pyramid-distance-upper}
 0<|m\tau-n+\mu|<4s^3\alpha^{-2n}.
\end{equation}
The next elementary lemma is the part of the Baker--Davenport
reduction method \cite{BakerDavenport,DujellaPetho} used here.
We include its proof so that the certificates do not depend on a
particular continued-fraction implementation.

\begin{lemma}\label{lem:pyramid-distance}
Let $\tau,\mu\in\mathbb R$, let $M\ge0$ be real, and let
$p,k,j$ be integers with $k>0$ and $j$ a nearest integer to $k\mu$.
If
\[
 \epsilon=|k\mu-j|-M|k\tau-p|>0,
\]
then $|k(m\tau-n+\mu)|\ge\epsilon$ for all integers
$m,n$ with $0\le m\le M$.
\end{lemma}
\begin{proof}
For a real $z$, let $\|z\|=\min_{h\in\Z}|z-h|$.
Subtracting the integer $mp-kn$ and using
$\|u+v\|\ge\|u\|-|v|$ gives
\[
 |k(m\tau-n+\mu)|\ge\|k\mu+m(k\tau-p)\|
 \ge\|k\mu\|-m|k\tau-p|\ge\epsilon.
\]
The nearest-integer assumption identifies $\|k\mu\|$ with
$|k\mu-j|$.
\end{proof}

For every integer $3\le s\le96$, enumerate every
$1\le q_0\le s-2$ for which $b(q_0^2-1)+1=A_0^2$ with
$A_0\in\N$. These lists contain all seeds from
Lemma~\ref{lem:pyramid-seeds}, possibly with additional seeds;
there are $201$ entries in total.
For each entry, the supplement gives integers $p,k,j$, and verifies
by rigorous intervals that
\begin{equation}\label{eq:pyramid-small-cert}
 |k\mu-j|<\tfrac12,\qquad
 |k\mu-j|-M|k\tau-p|>4s^3k\alpha^{-62}>0.
\end{equation}
The first inequality proves that $j$ is a nearest integer to $k\mu$.
The second, by Lemma~\ref{lem:pyramid-distance}, contradicts
\eqref{eq:pyramid-distance-upper} for every $n\ge31$.
All $201$ certificates pass; thus no index $n\ge31$ occurs for any
of the ninety-four parameters.
For completeness, the checker separately evaluates every
$1\le n\le30$ for each parameter. In these $2820$ exact tests,
the only square is $x_2+1=s^2$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:apex-one-common}]
Lemma~\ref{lem:pyramid-parametrization} represents every prospective
$x$ as $x_n(s)$ with $n\ge1$. Lemma~\ref{lem:pyramid-large-s}
excludes every $n\ne2$ for $s\ge97$. The finite seed argument,
Matveev bound and certificates \eqref{eq:pyramid-small-cert}
exclude every $n\ge31$ for $3\le s\le96$, and the remaining
indices have been checked exactly. Hence in every case $n=2$ and
$x=s^2-1$. Conversely, for this value the three required squares
are $s^2$, $(s^2-s-1)^2$, and $(s^2+s-1)^2$, respectively.
\end{proof}

\subsection{Certificates and scope}
The accompanying source supplement contains the directory
\path{supplement/pyramids/}. Its three independent checkers can be
run from the manuscript directory as follows:
\begin{quote}\small\ttfamily
python3 supplement/pyramids/check\_indices.py --finite\\
python3 supplement/pyramids/check\_large\_parameters.py\\
sage -python supplement/pyramids/check\_small\_parameters.py
\end{quote}
The first two use only Python's standard library. The third uses
SageMath's Arb real balls, with $768$ bits of precision. The original
small-parameter proposals were produced with $512$-bit MPFI
intervals; their approximate continued fractions only suggest the
integers $p,k$. The independent checker reads these integers and
recomputes every root, logarithm and inequality. It does not accept
an unverified floating-point comparison or a saved numerical
approximation as proof.

The files have the following roles.
\begin{itemize}
\item \path{apex_one_index_certificates.json} records, for
$3\le n\le30$, the coefficients of $f_n,P_n$, the denominator $D_n$,
the sign $\epsilon_n$, and the shifted coefficients in
\eqref{eq:pyramid-poly-cert}. The checker reconstructs $f_n$
from \eqref{eq:pyramid-recurrence}, verifies all rational identities
and coefficient signs, and with \texttt{--finite} repeats the
$8\,819\,451$ exact integer tests below the thresholds.
\item \path{saradha_sharma_certificate.json} records $M,N$ for each
$97\le s<2000$. The checker verifies the rational power inequality
$H_s^M<J_s^{M-1}$, the integer bound
\eqref{eq:pyramid-large-cert}, and all $77\,185$ remaining square
tests, reconstructing the terms from the $U_n$ recurrence.
\item \path{small_parameters_interval_certificate.json} records
$p,k,j$ for each of the $201$ seeds. The checker recomputes the
complete seed lists with integer square roots and verifies both
inequalities in \eqref{eq:pyramid-small-cert} using enclosing
intervals. Specifically, the interval for $k\mu$ must lie inside
$(j-1/2,j+1/2)$, and the lower endpoint for
$|k\mu-j|-M|k\tau-p|$ must exceed the upper endpoint for
$4s^3k\alpha^{-62}$. It also verifies the numerical constants in
\eqref{eq:pyramid-index-bound} and repeats the $2820$ small-index
tests.
\end{itemize}
Every square test on an integer $z\ge0$ compares $z$ with
$\lfloor\sqrt z\rfloor^2$, using an exact integer square-root
algorithm. The analytic bounds prove that the finite lists being
checked are exhaustive. Independent execution checks the arithmetic
and the written certificates; it does not formally verify the
external theorems or the whole mathematical argument.

Theorem~\ref{thm:apex-one-common} excludes a specified infinite family.
It gives no reduction from an arbitrary pyramid to that family.
In particular, it does not exclude every apex-one pyramid, and the
case of two opposite zero-completion faces requires a different
argument.

\section{Opposite zero-completion faces}\label{sec:opposite-faces}

Corollary~\ref{thm:pyramid-adjacent-zero} excludes two adjacent
zero-completion faces of an apex-one pyramid. Two opposite such faces
lead to a different problem, which remains open. We give an exact
two-variable formulation and show why replacing the two larger rim
labels by their lower regular completions does not give a descent.
The latter statement concerns this particular replacement operation;
it is not a nonexistence theorem for the original pyramid.

We retain the root notation
\[
 F(a,b)=(a^2-1)(b^2-1)+1.
\]
Thus an integer root $a\ge2$ represents the positive label $a^2-1$,
and two different roots represent adjacent labels precisely when
$F(a,b)$ is an integer square. In particular,
\begin{equation}\label{eq:opposite-consecutive}
 F(a,a+1)=(a(a+1)-1)^2\qquad(a\ge2).
\end{equation}

\subsection{An exact two-square formulation}

The following elementary observation will ensure that the required
four-cycle is induced.

\begin{lemma}\label{lem:consecutive-root-nonneighbor}
Let $a,b$ be integers with $2\le a\le b$. The two integers
$F(a,b)$ and $F(a,b+1)$ cannot both be squares.
\end{lemma}
\begin{proof}
For real $z\ge a$, put
\[
 g_a(z)=\sqrt{(a^2-1)z^2-a^2+2}.
\]
We prove that $a-1<g_a'(z)<a$ throughout this interval. Write
$D=a^2-1$ and $E=a^2-2$, both positive. Differentiating gives
\[
 g_a'(z)=\frac{Dz}{\sqrt{Dz^2-E}}>\sqrt D>a-1.
\]
Since the terms being compared are positive, the inequality
$g_a'(z)<a$ is equivalent, after squaring, to
$Dz^2>a^2E$. This follows from $z\ge a$ and $D>E$.
The mean-value theorem now gives
\[
 a-1<g_a(b+1)-g_a(b)<a.
\]
If both values were integers, their difference would be an integer
strictly between consecutive integers, which is impossible.
\end{proof}

\begin{proposition}\label{prop:opposite-square-systems}
An induced Diophantine pyramid with apex $1$ and two opposite faces
whose lower regular completions are zero exists if and only if there
are integers $u\ge2$ and $v\ge u+3$ satisfying one of the following
two systems:
\begin{align}
 &u\not\equiv v\pmod2,
 &&F(u,v)\text{ and }F(u+1,v+1)\text{ are squares};
 \label{eq:opposite-parallel}\\
 &u\equiv v\pmod2,
 &&F(u,v+1)\text{ and }F(u+1,v)\text{ are squares}.
 \label{eq:opposite-crossed}
\end{align}
In either case its five labels are
\[
 1,\quad u^2-1,\quad (u+1)^2-1,\quad
 v^2-1,\quad (v+1)^2-1.
\]
No additional nonsquare conditions on these labels are necessary.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:pyramid-zero}, the two opposite zero-completion
faces give two disjoint consecutive pairs of roots. Ordering these
pairs, write them as $u,u+1$ and $v,v+1$, where $u\ge2$ and
$v\ge u+2$. If $v=u+2$, the four roots are consecutive. The three
edges between successive roots form a path, by
\eqref{eq:opposite-consecutive}. In an induced four-cycle these must
be three of its cycle edges, and hence two adjacent faces have lower
completion zero. Corollary~\ref{thm:pyramid-adjacent-zero} excludes
this possibility. Thus $v\ge u+3$.

To complete a cycle containing the two prescribed pair edges, the
other two edges must be one of the two matchings between the pairs.
Two even roots cannot be adjacent: if $a,b$ are even, then
$F(a,b)\equiv2\pmod4$. Each consecutive pair has one even and one
odd root. If $u,v$ have opposite parity, this rules out the crossed
matching and leaves \eqref{eq:opposite-parallel}; if they have the
same parity, it rules out the parallel matching and leaves
\eqref{eq:opposite-crossed}. In the surviving matching every edge
joins roots of opposite parity.

Conversely, either displayed system, together with
\eqref{eq:opposite-consecutive}, supplies four cycle edges. Apply
Lemma~\ref{lem:consecutive-root-nonneighbor} with $a=u$ and then
with $a=u+1$, in both cases with $b=v$. Each smaller root is
adjacent to at most one member of the larger pair. Since its required
cross edge is already present, its other cross pair is a nonedge.
These are exactly the two diagonals. The four labels therefore induce
a four-cycle. They are distinct, positive, and different from $1$;
each is adjacent to $1$. Finally, the two consecutive-root edges have
lower completion zero by Lemma~\ref{lem:pyramid-zero}.
\end{proof}

The proposition isolates the remaining difficulty: it is necessary
to exclude the two simultaneous square conditions themselves. The
diagonal nonedges supply no further restrictions, since they already
follow from those conditions.

\subsection{The lower completions do not close a smaller cycle}

Given either system in Proposition~\ref{prop:opposite-square-systems},
denote its cross pairs by $(u,B)$ and $(u+1,C)$, so that
$\{B,C\}=\{v,v+1\}$. The direct lower regular completions of the
two corresponding apex triangles are positive. When $j^2=F(a,b)$,
expansion gives the square identities
\begin{align*}
 F(a,ab-j)&=\bigl(aj-(a^2-1)b\bigr)^2,\\
 F(b,ab-j)&=\bigl(bj-(b^2-1)a\bigr)^2.
\end{align*}
Together with \eqref{eq:pyramid-lower-root},
they show that each completion is adjacent to its two triangle labels.
This suggests retaining the smaller pair
and replacing the larger pair by these completions. The next
proposition proves that the edge needed between the replacements
is always absent.

\begin{proposition}\label{prop:opposite-completion-nonedge}
Let $u,v$ be integers with $u\ge2$ and $v\ge u+3$. Suppose that
$\{B,C\}=\{v,v+1\}$ and that
\[
 j^2=F(u,B),\qquad k^2=F(u+1,C)
\]
for positive integers $j,k$. Define
\[
 t=uB-j,\qquad t'=(u+1)C-k.
\]
Then $t,t'$ are odd integers and
\begin{equation}\label{eq:completion-root-ratio}
 3\le t'<t<\frac{70}{27}t'<3t'.
\end{equation}
Moreover,
\begin{equation}\label{eq:completion-consecutive-squares}
 (tt'-2)^2<F(t,t')<(tt'-1)^2.
\end{equation}
Consequently, the labels $t^2-1$ and $t'^2-1$ are nonadjacent, and
replacing the two larger rim labels by these direct lower regular
completions cannot produce an induced apex-one pyramid.
\end{proposition}
\begin{proof}
We first compare the two completion roots, then bound their ratio,
and finally locate $F(t,t')$ between consecutive squares.

The parity argument in Proposition~\ref{prop:opposite-square-systems}
shows that both cross pairs join roots of opposite parity. Their
products are even and $j,k$ are odd, so $t,t'$ are odd.
For any integers $2\le a<b$, one has $F(a,b)<a^2b^2$;
thus $ab-\sqrt{F(a,b)}>0$ whenever $F(a,b)$ is a square.
Furthermore,
\[
 F(a,b)=(ab-1)^2-((b-a)^2-1).
\]
The lower root $ab-\sqrt{F(a,b)}$ equals $1$ exactly when
$b-a=1$. Both cross-pair gaps exceed $1$, so $t,t'\ge3$.

For a pair with product $P=ab$ and gap $g=b-a>1$, its lower root
is
\[
 H(P,g)=1+(P-1)-\sqrt{(P-1)^2-(g^2-1)}.
\]
Where the radicand is positive and $P>1$, this expression strictly
decreases with $P$ at fixed $g$ and strictly increases with $g$ at
fixed $P$. Indeed its partial derivatives are
\[
 1-\frac{P-1}{\sqrt{(P-1)^2-(g^2-1)}}<0,
 \qquad
 \frac{g}{\sqrt{(P-1)^2-(g^2-1)}}>0.
\]
In the parallel matching the second pair has the same gap and a
larger product. In the crossed matching it has a smaller gap and a
larger product. In that case first decrease the gap and then
increase the product; both changes keep the radicand positive.
Hence $t>t'$ in both cases.

To obtain a ratio bound, put $A=u^2-1$. The first square equation
gives
\[
 u^2j^2-A^2B^2
 =AB^2-u^2(u^2-2)\ge u^2>0,
\]
where we used $B\ge u$. Since all terms are positive, $uj>AB$,
and therefore
\[
 B-ut=uj-AB>0.
\]
In particular, $B>3u$. Also
\[
 j^2-(u-1)^2B^2=2(u-1)B^2-u^2+2>0,
\]
again using $B\ge u\ge2$. Rationalizing the expression for $t$
and using $j>(u-1)B$ gives
\[
 t=\frac{u^2+B^2-2}{uB+j}
   <\frac{u^2+B^2}{(2u-1)B}.
\]
Similarly, $k<(u+1)C$ and $(u+1)^2>2$ imply
\[
 t'=\frac{(u+1)^2+C^2-2}{(u+1)C+k}
    >\frac{C}{2(u+1)}.
\]
Combining these inequalities yields
\[
 \frac{t}{t'}<
 \frac{2(u+1)}{2u-1}\frac{B}{C}
 \left(1+\frac{u^2}{B^2}\right).
\]
The first factor is at most $2$, and the last is less than $10/9$.
If $B<C$, the middle factor is less than $1$. Otherwise $B=C+1$;
the integer inequality $B>3u$ then gives $C\ge3u$, whence
$B/C\le1+1/(3u)\le7/6$. This proves
\eqref{eq:completion-root-ratio}.

The positive difference $t-t'$ is even, so it is at least $2$.
The identities
\begin{align*}
 F(t,t')-(tt'-1)^2&=1-(t-t')^2<0,\\
 F(t,t')-(tt'-2)^2
 &=2t'^2-2+(t-t')(3t'-t)>0
\end{align*}
now prove \eqref{eq:completion-consecutive-squares}.
Here $tt'-2$ and $tt'-1$ are positive consecutive integers.
Thus $F(t,t')$ is not a square.

By \eqref{eq:pyramid-lower-root}, the two direct lower completions
are precisely $t^2-1,t'^2-1$. The retained smaller labels
$u^2-1,(u+1)^2-1$ remain adjacent. In any induced four-cycle on
these two labels and the two replacements, this retained edge would
be a cycle edge, and the two replacement vertices would have to
form its opposite edge. That edge is absent. If any labels coincide,
there are not four distinct rim vertices in the first place.
\end{proof}

The obstruction is the missing edge, not the failure of the new roots
to remain consecutive. An infinite descent among arbitrary apex-one
pyramids would not have to preserve zero-completion faces, but it
would have to preserve an induced pyramid at every step. The
replacement in Proposition~\ref{prop:opposite-completion-nonedge}
fails this requirement. Whether either system in
Proposition~\ref{prop:opposite-square-systems} has a solution remains
unresolved.

\section{Five-chromatic Diophantine graphs}
\label{sec:chromatic}
The density theorem concerns arbitrarily large graphs. We also give a
finite improvement to the example in \cite[Theorem~2.6]{BHP}, where a
Diophantine graph on 80 vertices with chromatic number five was exhibited.
A graph is \emph{vertex-critical of chromatic number five} if its chromatic
number is five and deleting any one of its vertices gives a graph that
can be properly colored with four colors. This property does not assert
that the graph has minimum possible order among all five-chromatic
Diophantine graphs. We give two vertex-critical examples: one on 66
vertices, and one on 86 vertices with the additional restriction that
it contains no complete graph on four vertices.

\subsection{A 66-vertex example}

\begin{theorem}[Computer-assisted]\label{thm:graph66}
Let
\[
\begin{split}
V=\{&1,2,3,4,5,6,7,8,9,10,11,12,15,16,18,20,21,24,\\
&28,30,32,33,34,35,36,39,40,48,55,56,60,68,69,84,88,\\
&90,104,105,120,132,140,150,152,156,165,168,182,195,\\
&240,264,280,312,364,420,440,520,552,660,760,840,952,\\
&1092,1520,4560,5460,14280\}.
\end{split}
\]
Then $|V|=66$, the graph $D(V)$ has 241 edges, and $\chi(D(V))=5$.
Moreover, $D(V)$ is vertex-critical of chromatic number five.
\end{theorem}

The verification has two different parts. Explicit colorings establish
all upper bounds. A finite exhaustive branching tree excludes a
four-coloring of $D(V)$. We first describe the data and the logical
meaning of that tree, so that its computational check has a specified
mathematical conclusion.

The following five sets are the color classes of a proper coloring:
\[
\begin{split}
C_1={}&\{1,2,5,6,9,10,18,21,30,33,34,69,90,105,150,165,182\},\\
C_2={}&\{3,4,7,11,15,28,35,36,39,55,68,88,364,520,760,952,4560\},\\
C_3={}&\{8,12,16,20,32,40,56,104,152,280,552,840,1520,14280\},\\
C_4={}&\{24,48,60,120,140,156,168,240,264,420,440,5460\},\\
C_5={}&\{84,132,195,312,660,1092\}.
\end{split}
\]
They partition $V$, and for every two different entries $a,b$ in the
same class, $ab+1$ is not a square. The supplied checker verifies these
claims by integer arithmetic. In particular, $\chi(D(V))\le5$.
For each $v\in V$, the file
\path{supplement/vertex_deletion_colorings66.json} similarly lists four
independent sets partitioning $V\setminus\{v\}$. These are explicit
witnesses for all 66 vertex-deletion claims, rather than reports of a
solver's success.

We next explain the obstruction to a four-coloring. The clique
normalization and forced-color branching method follow the verification
approach of \cite[Section~5]{BHP}; the smaller example and its explicit
portable certificate are the contribution here. Enumerate the
vertices increasingly as $v_0,\ldots,v_{65}$ and use colors $0,1,2,3$.
The four labels $1,3,8,120$ form a complete graph: the six products
increased by one are respectively $4,9,121,25,361,961$. In any proper
four-coloring they therefore have four different colors. A permutation
of the four colors allows us to prescribe the colors $0,1,2,3$ to these
four labels in that order. Thus this prescription loses no possible
four-coloring.

A state of the verification assigns to each vertex a subset of
$\{0,1,2,3\}$ of allowed colors. Initially only the four clique colors
are prescribed. If a vertex has exactly one allowed color, that color
is removed from the allowed sets of all its neighbors. This operation
preserves every proper coloring compatible with the current state.
We repeat it until some allowed set is empty or there is no further
newly forced vertex. An empty allowed set is a contradiction.

The certificate in \path{supplement/non4coloring66_tree.json} is a finite
rooted tree. A leaf is encoded by the integer $0$ and is accepted only
when the propagation just described produces a contradiction. An
internal node is encoded by $[i,\mathrm{children}]$, where $i$ is a
vertex index with at least two allowed colors. Its children correspond,
in increasing order, to \emph{every} color still allowed at $v_i$.
The state for that child fixes $v_i$ to the corresponding color.
Neither a missing branch nor an unsubstantiated contradiction is
accepted by the checker.

For completeness, the logical justification is induction on the height
of this finite tree. At a leaf, the computed empty allowed set excludes
all compatible proper colorings. At an internal node, any compatible
proper coloring assigns one of the enumerated colors to $v_i$, and
would therefore induce a compatible coloring in the corresponding
child state. The induction hypothesis excludes that child coloring.
Consequently the root excludes every normalized four-coloring and hence,
by the clique normalization, every four-coloring of $D(V)$.

\begin{proof}[Verification of Theorem~\ref{thm:graph66}]
The accompanying program \path{supplement/verify66.py} reconstructs the
whole graph by testing all $\binom{66}{2}=2145$ unordered pairs.
For each pair it computes the integer square root of $ab+1$ and tests
whether its square equals $ab+1$. It obtains exactly 241 edges and
checks the corresponding square-root witnesses listed in
\path{supplement/edges66.json}. It then checks the five color classes
above and all 66 vertex-deletion colorings.

Finally it replays the complete obstruction tree using sets of allowed
colors. The tree has 1595 nodes, including 798 contradiction leaves;
the maximum number of branch steps from root to leaf is 16. Every
branch is covered, and each leaf is verified by the propagation rule.
The induction above therefore gives $\chi(D(V))\ge5$. Together with
the explicit five-coloring and the deletion colorings, this proves all
the asserted chromatic properties.
In fact every vertex-deleted graph has chromatic number exactly four:
if one admitted a coloring with at most three colors, assigning a new
fourth color to its missing vertex would give a four-coloring of
$D(V)$, which has just been excluded.
\end{proof}

The graph has minimum degree 4 and maximum degree 14. It contains
83 triangles and exactly the following five four-vertex cliques:
\[
\{1,3,8,120\},\quad
\{1,15,24,1520\},\quad
\{2,4,12,420\},\quad
\{2,4,420,14280\},\quad
\{6,8,28,5460\}.
\]
These statistics are also reconstructed by the checker. In particular,
the improved order does not arise by increasing the clique number.

\paragraph{Reproducibility and scope.}
The source archive contains the labels, edge witnesses, colorings,
complete obstruction tree, and checker in \path{supplement/}. To check
the finite claims, run the following commands from the archive root:
\begin{verbatim}
python3 supplement/check_package.py
python3 supplement/verify66.py
\end{verbatim}
Python 3.9 or later and its standard library suffice. The first command
checks file hashes, which establish file identity only. The second
performs the mathematical checks and uses neither a SAT solver nor
any external data. Both programs resolve their input files relative to their own locations.
The second program's last line is
\begin{verbatim}
PASS: all 66-vertex graph certificates.
\end{verbatim}
The earlier search used a SAT solver to explore candidate graphs, but
the verification supplied here is independent of that solver. This is a
finite exact computer-assisted proof, not a proof-assistant
formalization. We do not claim that 66 is
the smallest possible order.

\subsection{A \texorpdfstring{$K_4$}{K4}-free example}
\label{subsec:k4free86}
The five four-vertex cliques in the preceding example raise a natural
question: can a Diophantine graph require five colors even when it has
no four-vertex clique? The next example answers this question affirmatively.
As usual, a graph is \emph{$K_4$-free} if no four of its vertices are
pairwise adjacent.

\begin{theorem}[Computer-assisted]\label{thm:graph86}
Let
\[
\begin{split}
W=\{&1,2,3,4,5,6,7,8,9,10,11,12,13,14,15,16,18,20,21,22,\\
&23,24,26,28,30,32,33,34,35,36,39,40,44,46,48,52,56,60,\\
&70,72,78,80,84,88,90,96,104,132,136,140,152,154,156,165,\\
&168,180,204,220,228,240,264,280,312,315,336,360,380,408,\\
&440,455,456,462,552,560,645,660,728,840,1140,1144,1560,\\
&2184,2280,2856,3720,4488\}.
\end{split}
\]
Then $D(W)$ is a $K_4$-free graph on 86 vertices with 336 edges and
chromatic number five. It is vertex-critical of chromatic number five.
It has 89 triangles, minimum degree 5, and maximum degree 15.
\end{theorem}

\paragraph{Construction.}
Here is a way to obtain a graph containing this example while retaining
$K_4$-freeness throughout the growth stage. Start with
$S_0=\{1,\ldots,419\}\setminus\{120\}$, whose induced graph has
418 vertices, 1326 edges, and no $K_4$. Adjoin the numbers
\[
\begin{split}
&440,455,456,462,552,560,645,660,728,840,\\
&1140,1144,1560,2184,2280,2856,3720,4488.
\end{split}
\]
Each has at least five neighbors already in $S_0$. Their union with
$S_0$ induces a $K_4$-free graph with 436 vertices and 1540 edges. 
Only after making all the
additions, take the \emph{4-core}: repeatedly delete vertices of current
degree less than four until none remains. This leaves 284 vertices and
1195 edges, and all the vertices of $W$ remain. 
Then another series of computer-assisted pruning finds the vertex-critical example $W$ in Theorem~\ref{thm:graph86}.
The supplement records each addition and the core-deletion sequence.
This describes a reproducible construction of the example, rather than
the order of the exploratory search that found it.

\paragraph{Exhaustive four-coloring check.}
We use the same propagation and exhaustive branching method as for
Theorem~\ref{thm:graph66}. The labels $1,3,8$ form a triangle, since
$1\cdot3+1=2^2$, $1\cdot8+1=3^2$, and $3\cdot8+1=5^2$.
Any proper four-coloring gives these three vertices different colors.
Permuting the four colors therefore allows us to fix their colors
as $0,1,2$, respectively, without losing a possible coloring.

Initially every other vertex may receive any of $0,1,2,3$.
Whenever a vertex has just one available color, remove that color
from the available sets of all its neighbors. Repeat this propagation
until a vertex has no available color, giving a contradiction, or
no further color is forced. In the latter case, choose the smallest
integer label whose color is not yet uniquely determined and branch
on each of its available colors, in increasing order. Each child
then repeats the same propagation and branching procedure.
A state in which every vertex has one available color and no
contradiction remains would give a proper four-coloring; the exhaustive
search finds no such state.

The certificate in \path{supplement/k4free86/non4coloring86_tree.json}
uses exactly the tree format described above for the 66-vertex graph:
a contradiction leaf is $0$, and an internal node lists the index of
the chosen vertex and one child for each available color. Indices
refer to the increasing order of $W$, starting at zero. The checker
reconstructs every available-color set, verifies the choice of the
smallest unresolved label, and checks every branch and every
contradiction. The induction on tree height already given for
Theorem~\ref{thm:graph66} proves that an accepted tree excludes every
four-coloring with the prescribed triangle colors, hence every
four-coloring of $D(W)$.

\begin{proof}[Verification of Theorem~\ref{thm:graph86}]
The program \path{supplement/k4free86/verify.py} reconstructs all edges
by exact integer-square-root tests on the $\binom{86}{2}=3655$
unordered pairs of labels. It verifies the edge and degree counts and
enumerates all triangles and all four-vertex cliques. There are 89
triangles and no four-vertex clique.

The explicit five color classes in
\path{supplement/k4free86/five_coloring.json} partition $W$ into
independent sets. The file
\path{supplement/k4free86/vertex_deletion_colorings.json} similarly supplies,
for every $w\in W$, four independent sets partitioning
$W\setminus\{w\}$. The verifier checks these partitions and every
edge, proving the upper bound five and all the deletion claims.

Finally, it replays the exhaustive four-coloring tree. The tree has
15\,443 nodes, including 9017 contradiction leaves; its maximum
number of branch steps on a root-to-leaf path is 20. Every leaf is
verified to be a contradiction and every available color occurs in
a branch. The soundness argument above therefore gives
$\chi(D(W))\ge5$. Together with the checked colorings this proves the
theorem. As in Theorem~\ref{thm:graph66}, each vertex-deleted graph
in fact has chromatic number exactly four.
\end{proof}

\paragraph{Reproducibility.}
The data, exhaustive tree, and checker are supplied in
\path{supplement/k4free86/}. From the manuscript directory, run
\begin{verbatim}
python3 supplement/k4free86/verify.py
\end{verbatim}
Python 3.9 or later with its standard library suffices. The program
also checks the growth and core-deletion data described above.
The result is an exact finite computer-assisted verification.
Vertex-criticality precludes obtaining a smaller five-chromatic graph
by deleting vertices from this example; it does not establish minimum
order among all $K_4$-free Diophantine graphs of chromatic number five.

\section{Further questions}\label{sec:concluding}
Theorem~\ref{thm:main} leaves open whether one can prove
$F(n)\ge c n(\log n)^2$ for an absolute constant $c>0$ and all
sufficiently large $n$, or even for arbitrarily large $n$.
In Proposition~\ref{prop:extraction}, the loss $4\delta\log2$ comes
from using the extreme endpoint weights across the selected window.
The present extraction does not control this loss well enough to
obtain a fixed positive coefficient at exponent exactly $2$.

In the other direction, Theorem~\ref{thm:explicit-upper-intro} gives
$F(n)\le132^{1/4}n^{7/4}/2+3n/2$ and explicit complete bipartite
exclusions. A substantial gap remains between the lower and upper
bounds. The label-dependent bounds in Theorem~\ref{bip:three} do
not yet give an absolute bound for the common neighbors of three fixed vertices, and the
existence of $K_{3,3}$ remains unresolved. Proposition~\ref{bip:cond}
identifies one sufficient height hypothesis for a uniform bound,
which would give the exponent $5/3$ instead of $7/4$.

Theorem~\ref{thm:pointwise} identifies every individual positive integer
by a first-order property of the infinite graph. Two natural questions
remain. Can the four-block bound in
Proposition~\ref{prop:rigidity-prefix} be reduced? More substantially,
can addition or multiplication be defined by a single formula in the
graph language, uniformly for all inputs? Defining a separate formula
for each integer does not provide such a uniform arithmetic definition.

The finite recognition problem \cite[Problem~6.6]{BHP} also remains
open. For a finite simple graph $G$ on the indexed vertices
$1,\ldots,m$, a Diophantine representation is expressed by the
existential sentence
\[
 \exists x_1\cdots\exists x_m\left(
 \bigwedge_{i<j}x_i\ne x_j\ \wedge\!
 \bigwedge_{\substack{i<j\\\{i,j\}\in E(G)}}E(x_i,x_j)\ \wedge\!
 \bigwedge_{\substack{i<j\\\{i,j\}\notin E(G)}}\neg E(x_i,x_j)
 \right).
\]
Here $E(G)$ is the edge set of $G$, and all the quantified variables
range over the positive integers. The indices of the variables are
syntactic indices, not constants in the graph language. Our use of
unique common neighbors requires universal quantifiers over $\Dinf$;
replacing them by tests inside a finite candidate representation would
change the condition. Thus the effective elimination of constants from
full first-order sentences in Corollary~\ref{cor:rigidity-parameters}
does not supply a decision procedure for these existential sentences.

Theorem~\ref{thm:wheel-intro} settles the existence of induced wheels
for every rim length except four. The reported bounded searches in
Sections~\ref{wheel:sec:enum} and~\ref{bip:sec:search} concern this
remaining pyramid case and the complete bipartite graph $K_{3,3}$,
respectively; they do not prove the unrestricted exclusions.

The finite chromatic problem is separate. The 66-vertex graph is
vertex-critical, so merely deleting its vertices cannot produce a
smaller graph of chromatic number five. This leaves open whether a
different choice of integer labels can do so. The accompanying
certificates provide a reproducible reference example for that search.
The 86-vertex graph in Theorem~\ref{thm:graph86} shows that chromatic
number five is also attainable under the additional restriction of
$K_4$-freeness. This graph is likewise vertex-critical, and finding a
smaller $K_4$-free example requires a different choice of labels.

Theorem~\ref{thm:apex-one-intro} excludes two adjacent zero-completion
faces in an apex-one pyramid. The opposite-face equations in
Section~\ref{sec:opposite-faces} remain unresolved. The replacement
obstruction proved there shows that replacing the two larger rim
labels by their lower regular completions does not produce a smaller
pyramid: the required edge between the new labels is absent.
A descent proof would therefore require a different replacement
whose entire induced cycle can be verified.

\appendix
\section{Integer certificates for the exclusions}\label{bip:app:cert}

Each entry of Table~\ref{bip:weights} is a positive integer weight
followed by an inequality. The arguments of $\BipD(r,i,j)$ are the
order and the two ending indices. For the other rows the subscript
specifies the fixed class. The arguments are the number of fixed
labels and the upper neighbour index in $\BipG(r,i)$, the parameters
of Table~\ref{bip:params} in $\BipB(r,j)$, and the multiplicity and
starting index in $\BipT(k,i)$. The row $\BipP_b(36)$ is $B_{36}\ge5$.
All indices start at one.

\begin{table}[!ht]
\centering
\caption{Positive multiples of the inequalities for the four
asymmetric exclusions. Each column is summed separately.}\label{bip:weights}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}r@{\;}lr@{\;}lr@{\;}lr@{\;}l@{}}
\toprule
\multicolumn{2}{c}{$K_{7,10}$}&\multicolumn{2}{c}{$K_{6,13}$}&
\multicolumn{2}{c}{$K_{5,24}$}&\multicolumn{2}{c}{$K_{4,133}$}\\
\midrule
1 & $\BipB_a(4,2)$ & 36 & $\BipG_a(3,11)$ & 540 & $\BipG_a(3,21)$ & 5333 & $\BipG_a(3,129)$\\
39 & $\BipG_b(3,4)$ & 2 & $\BipB_a(4,2)$ & 180 & $\BipG_a(3,22)$ & 1778 & $\BipG_a(3,130)$\\
18 & $\BipG_b(4,5)$ & 130 & $\BipT_a(2,2)$ & 10 & $\BipB_a(4,2)$ & 89 & $\BipB_a(3,3)$\\
4 & $\BipG_b(6,6)$ & 274 & $\BipG_b(4,4)$ & 2923 & $\BipT_a(2,11)$ & 30748 & $\BipT_a(3,116)$\\
1 & $\BipB_b(7,1)$ & 39 & $\BipG_b(7,5)$ & 2388 & $\BipT_a(5,1)$ & 21460 & $\BipT_a(4,113)$\\
21 & $\BipD(4,4,5)$ & 5 & $\BipB_b(9,1)$ & 673 & $\BipT_a(5,2)$ & 12741 & $\BipT_a(7,97)$\\
22 & $\BipD(4,4,6)$ & 418 & $\BipD(3,3,6)$ & 1633 & $\BipG_b(3,2)$ & 24204 & $\BipT_a(7,99)$\\
18 & $\BipD(4,5,8)$ & 296 & $\BipD(3,3,8)$ & 4584 & $\BipG_b(7,4)$ & 1102 & $\BipT_a(7,100)$\\
 &  & 108 & $\BipD(4,4,10)$ & 268 & $\BipB_b(14,1)$ & 10553 & $\BipT_a(8,93)$\\
 &  &  &  & 11093 & $\BipD(3,3,16)$ & 19639 & $\BipT_a(14,67)$\\
 &  &  &  & 6480 & $\BipD(3,3,17)$ & 29606 & $\BipT_a(15,59)$\\
 &  &  &  & 6480 & $\BipD(3,3,18)$ & 29719 & $\BipT_a(24,1)$\\
 &  &  &  & 1620 & $\BipD(3,3,20)$ & 9499 & $\BipT_a(26,1)$\\
 &  &  &  &  &  & 12088 & $\BipT_a(27,1)$\\
 &  &  &  &  &  & 12151 & $\BipT_a(29,1)$\\
 &  &  &  &  &  & 15446194 & $\BipP_b(36)$\\
 &  &  &  &  &  & 770460 & $\BipG_b(3,2)$\\
 &  &  &  &  &  & 268038 & $\BipG_b(8,3)$\\
 &  &  &  &  &  & 99550 & $\BipB_b(22,1)$\\
 &  &  &  &  &  & 98225 & $\BipD(3,3,125)$\\
 &  &  &  &  &  & 63992 & $\BipD(3,3,126)$\\
 &  &  &  &  &  & 15998 & $\BipD(3,3,127)$\\
 &  &  &  &  &  & 15998 & $\BipD(3,3,128)$\\
\bottomrule
\end{tabular*}
\end{table}

For each inequality move the constant to the right, leaving the
coefficients of the logarithms on the left. The right sides of
$\BipD,\BipG,\BipB,\BipT,\BipP$ are respectively $8$ or $10$, $6$, $-2U$,
$-6k$, and $\lfloor\BipLog i\rfloor$. For comparison, the balanced
proof uses $\BipB_a(4,2)+\BipB_b(4,2)$, sixteen times each of
$\BipG_a(4,6),\BipG_b(4,6)$, and $82\BipD(4,5,5)+2\BipD(4,6,6)$.

\begin{table}[htbp]
\caption{Weighted right sides, grouped by inequality, and their sum.}
\label{bip:totals}\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
$(m,n)$ & $\BipD$ & $\BipG$ & $\BipB$ & $\BipT$ & $\BipP$ & $b_0$\\\midrule
$(8,8)$   &840&192&$-864$&0&0&168\\
$(7,10)$  &610&366&$-640$&0&0&336\\
$(6,13)$  &6\,792&2\,094&$-2\,224$&$-1\,560$&0&5\,102\\
$(5,24)$  &205\,384&41\,622&$-120\,096$&$-126\,906$&0&4\\
$(4,133)$ &1\,553\,704&6\,273\,654&$-67\,736\,720$&$-17\,321\,148$&77\,230\,970&460\\
\bottomrule
\end{tabular*}
\end{table}

For clarity, the following recurrence gives the entire sign check.
Initialize integers $u_1,\ldots,u_m,v_1,\ldots,v_n,b_0$ to zero.
For an entry of weight $w$ with coefficient lists $\alpha,\beta$
and right side $d$, add $(w\alpha,w\beta,wd)$ to $(u,v,b_0)$.
After the last entry set $U_{m+1}=V_{n+1}=0$ and compute backwards
\[
 U_i=U_{i+1}+u_i,\qquad V_j=V_{j+1}+v_j .
\]
For $(7,10)$ this gives
\[
 U=(-2,-3,0,-2,0,0,0),\qquad
 V=(-22,-4,-3,-56,-61,0,-8,0,0,0).
\]
The same additions give the extrema in Table~\ref{bip:suffix}.
For the longest list, $U=(-61,-38,-9,0)$ and the maxima over the
thirteen consecutive blocks of ten entries of $V_1,\ldots,V_{130}$
are, in order,
\[
 \begin{gathered}
 -1003,\ -40871840,\ -17120500,\ -2152348,\ -440814,\ -465,\ -299,\\
 -181,\ -89,\ -44,\ -2,\ -20,\ -2.
 \end{gathered}
\]
The last three entries vanish. The supplementary program
\texttt{supplement/bipartite/verify.py} reads the weights directly from
this appendix, constructs the coefficient lists from
\eqref{bip:D}, \eqref{bip:G}, \eqref{bip:B}, \eqref{bip:T} and
\eqref{bip:P}, and checks the weighted right sides and all suffix sums
using exact integer arithmetic. These finite additions verify the
linear combinations once the stated inequalities have been proved;
no optimization software is required.

\begin{table}[htbp]
\caption{Extrema of the suffix sums. The last column counts strictly
negative entries in the two lists together.}\label{bip:suffix}
\centering\small
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
$(m,n)$&$\min U_i$&$\max U_i$&$\min V_j$&$\max V_j$&Negative entries\\
\midrule
$(8,8)$&$-202$&0&$-202$&0&6\\
$(7,10)$&$-3$&0&$-61$&0&9\\
$(6,13)$&$-2\,408$&0&$-656$&0&10\\
$(5,24)$&$-60\,776$&0&$-35\,682$&0&19\\
$(4,133)$&$-61$&0&$-82\,445\,296$&0&133\\
\bottomrule
\end{tabular*}
\end{table}

\section{Comparison with the genus-two method}
\label{sec:edge-upper}

For comparison with the explicit bound in Corollary~\ref{bip:edges},
we retain a geometric route to the exponent $7/4$. Four square
conditions give a genus-two quotient, and uniform Mordell bounds
its rational points independently of the integer labels. The resulting
common-neighbor constant is unspecified. The explicit bound $132$
in the main text is proved independently of this arithmetic input;
none of the other results of the paper depends on this appendix.

The exponent and this extremal-graph strategy already occur in
Pineda Montoya \cite[Lemma~10.1 and the proof of Theorem~10.2]{PinedaMontoya},
under the uniformity hypotheses used there:
the smooth projective model of his full four-square-root cover has
genus five, and uniform Mordell in that genus gives the exponent $7/4$.
His argument using only
genus-two uniformity instead uses five square conditions and gives
the exponent $9/5$ \cite[Lemma~5.2]{PinedaMontoya}. Here we use a
genus-two quotient of the four-condition curve, a specialization of
Stoll's construction \cite[Section~7]{Stoll}, so that genus-two
uniformity suffices for the exponent $7/4$. We supply the full reduction
and apply the new uniform Mordell theorem of Alp\"oge, an anonymous
collaborator and Claude \cite{AACUniform}. Thus we do not claim the
exponent $7/4$, the quotient construction, or the common-neighbor
counting strategy as new.

\subsection{The arithmetic input}
For a curve $C$ defined over $\mathbb Q$, write $C(\mathbb Q)$ for its
set of rational points. A curve is geometrically integral if it remains
irreducible and reduced after extending the field to an algebraic
closure. We use the following specialization of uniform Mordell.

\begin{theorem}[Uniform Mordell in genus two \cite{AACUniform}]
\label{thm:uniform-mordell-two}
There is an absolute integer $B_2\ge4$ such that every smooth projective
geometrically integral curve $C$ of genus two over $\mathbb Q$ satisfies
\[
 \#C(\mathbb Q)\le B_2.
\]
\end{theorem}

The cited result is \nolinkurl{UniformMordellCountSharp.Count}; its proof
entry is \nolinkurl{UniformMordellCountSharpProofC.theoremProved} in the
readable edition maintained by Sutherland \cite{AACUniform}.
It bounds the number of rational points on a smooth proper
geometrically integral curve over a number field in terms of its
genus and the degree of that field alone. Taking the field to be
$\mathbb Q$ and the genus to be two gives the displayed theorem;
projective curves are proper. In particular, $B_2$ is independent of
the coefficients of equations for $C$. Sutherland's verification report
\cite[item~38]{SutherlandVerification} covers this proof entry.
The bibliography fixes an immutable source version. Acceptance by a
formal proof kernel and verification that a formal statement expresses
the intended mathematical assertion are distinct checks; the external
arithmetic input used here is precisely the displayed statement.
We use the theorem as an external arithmetic input, without reproducing
its formal proof. Fix such a $B_2$ for the rest of this section and put
\begin{equation}\label{eq:common-neighbor-constant}
 M=\left\lfloor\frac{B_2}{4}\right\rfloor.
\end{equation}

\subsection{Four square conditions and a genus-two curve}
The next lemma is purely geometric. Its role is to place the common
neighbors of four labels on a curve to which
Theorem~\ref{thm:uniform-mordell-two} applies.
The quotient is an instance of the construction using even coordinate
sign changes in \cite[Section~7]{Stoll}; the calculation below makes
its specialization to the four square conditions explicit.
To explain the choice of equations, take four pairwise distinct positive
integers $a,b,c,d$ and an indeterminate $T$, and consider the full system
$W_s^2=sT+1$ for $s\in\{a,b,c,d\}$. The four linear factors have
independent square classes in $\overline{\mathbb Q}(T)$, since the
parity of the order at $T=-1/s$ detects the exponent of the factor
$sT+1$ in a product of them. Thus
$\mathbb Q(T)(W_a,W_b,W_c,W_d)$ has degree sixteen over
$\mathbb Q(T)$. The products $U=W_aW_bW_d$ and $V=W_cW_d$ have
squares $(aT+1)(bT+1)(dT+1)$ and $(cT+1)(dT+1)$, respectively.
Thus the field generated by $T,U,V$ is a subfield of the function
field of the full system, giving a quotient map between their smooth
projective models. The lemma proves directly that this smaller field
has genus two.

\begin{lemma}\label{lem:four-label-genus-two}
Let $a,b,c,d$ be pairwise distinct positive integers, let $T$ be an
indeterminate, and define
\[
 f(T)=(aT+1)(bT+1)(dT+1),\qquad
 g(T)=(cT+1)(dT+1).
\]
The function field
\[
 L=\mathbb Q(T)\bigl(\sqrt{f(T)},\sqrt{g(T)}\bigr)
\]
has degree four over $\mathbb Q(T)$. Its smooth projective model $C$
is geometrically integral and has genus two. The morphism
$\pi:C\longrightarrow\mathbb P^1$ defined by $T$ has exactly five
geometric branch values:
\[
 -1/a,\quad -1/b,\quad -1/c,\quad -1/d,\quad\infty.
\]
Above each of them there are two geometric points, both of
ramification index two.
\end{lemma}

\begin{proof}
We first check that the two square roots give a geometrically integral
degree-four cover. We then determine all its ramification and apply
the Riemann--Hurwitz formula. All orders and ramification calculations
below are over the algebraic closure $k=\overline{\mathbb Q}$.

Suppose that $f^\epsilon g^\delta$ is a square in $k(T)$, where
$\epsilon,\delta\in\{0,1\}$. At $T=-1/a$, its order of vanishing is
$\epsilon$: the factor $aT+1$ occurs once in $f$ and not in $g$, and
the other factors do not vanish there. The order of a square is even,
so $\epsilon=0$. At $T=-1/c$, the same argument gives $\delta=0$.
Thus the square classes of $f$ and $g$ are independent in
$k(T)^\times/k(T)^{\times2}$. Consequently
$k(T)(\sqrt f,\sqrt g)$ is a field of degree four over $k(T)$,
with the four automorphisms given by independent sign changes of
the two square roots. The same degree holds over $\mathbb Q(T)$.

More concretely, the affine equations
\begin{equation}\label{eq:genus-two-affine}
 U^2=f(T),\qquad V^2=g(T)
\end{equation}
define an integral curve even over $k$: their coordinate ring is free
over $k[T]$ on $1,U,V,UV$, and these four elements are independent
in the degree-four function field just obtained. Normalize its
projective closure, that is, replace the local rings by their integral
closures in the function field. This gives the smooth projective
model $C$ over $\mathbb Q$; in characteristic zero the nonsingular
projective model is smooth. The function-field correspondence for
curves \cite[Section~53.2]{StacksCurves} gives the degree-four map
$\pi$ associated with $\mathbb Q(T)\subset L$. The preceding
calculation over $k$ shows that $C$ is geometrically integral.
It is the smooth model that is needed here: the affine equations
\eqref{eq:genus-two-affine} are singular above their shared root
$T=-1/d$.

To compute ramification, take a local parameter $z$ at a point of
$\mathbb P^1_k$. The completed local field is $k((z))$. Every unit
in $k[[z]]$ is a square: choose a square root of its nonzero constant
coefficient in $k$, and then determine each successive coefficient
of a square root by a linear equation with nonzero coefficient twice
that constant square root. It follows that the square class of a
nonzero Laurent series is determined by the parity of its order in
$z$. The possible nonzero orders of $f$ and $g$ are as follows;
negative orders mean poles.
\begin{center}
\begin{tabular}{c@{\qquad}rr}
\toprule
Point of $\mathbb P^1_k$ & $\operatorname{ord}(f)$ & $\operatorname{ord}(g)$\\
\midrule
$-1/a$ & $1$ & $0$\\
$-1/b$ & $1$ & $0$\\
$-1/c$ & $0$ & $1$\\
$-1/d$ & $1$ & $1$\\
$\infty$ & $-3$ & $-2$\\
\bottomrule
\end{tabular}
\end{center}
The four finite points are distinct by the hypotheses. At infinity
we use $z=1/T$, so the orders are the negatives of the degrees of
$f$ and $g$.

At each of the five listed points, at least one of the two orders is
odd. At every point of $C$ above it, the completed local field is
therefore isomorphic over $k((z))$ to $k((z))(\sqrt z)$, an extension
of ramification index two. In
particular, at the shared root both orders are odd but the two
local square classes coincide; they do not give ramification index
four. At every other point both $f$ and $g$ are units and hence
local squares, so there is no ramification. Since the cover is
Galois of degree four and the residue field $k$ is algebraically
closed, each listed branch value has $4/2=2$ points above it, each
with ramification index two.

For a degree-$h$ separable map $C\longrightarrow\mathbb P^1$ of
smooth projective curves in characteristic zero, the
Riemann--Hurwitz formula is
\[
 2g(C)-2=h\bigl(2g(\mathbb P^1)-2\bigr)
             +\sum_{P\in C(k)}(e_P-1),
\]
where $e_P$ is the ramification index and unramified points contribute
zero; see \cite[Section~53.12]{StacksCurves}. Here the map is separable
because the characteristic is zero, $h=4$, and $g(\mathbb P^1)=0$.
The ramification calculation gives
\[
 2g(C)-2=4(-2)+5\cdot2\cdot(2-1)=2.
\]
Thus $g(C)=2$, as claimed.
\end{proof}

\begin{corollary}\label{cor:four-common-neighbors}
For any four pairwise distinct positive integers $a,b,c,d$, at most
$M$ positive integers $x$ satisfy all four conditions
\begin{equation}\label{eq:four-square-conditions}
 ax+1,\quad bx+1,\quad cx+1,\quad dx+1
 \quad\hbox{are integer squares}.
\end{equation}
Consequently, a Diophantine graph contains no $K_{4,M+1}$ as a
subgraph, whether induced or otherwise.
\end{corollary}

\begin{proof}
Fix $a,b,c,d$ and the curve $C$ of
Lemma~\ref{lem:four-label-genus-two}. For any positive integer $x$
satisfying \eqref{eq:four-square-conditions}, let
$s_a,s_b,s_c,s_d$ be the positive integer square roots of the four
expressions, respectively. Then
\[
 u=s_as_bs_d>0,\qquad v=s_cs_d>0
\]
satisfy $u^2=f(x)$ and $v^2=g(x)$. Thus
$(x,\epsilon u,\delta v)$, for $\epsilon,\delta\in\{1,-1\}$,
are four distinct rational points on the affine curve
\eqref{eq:genus-two-affine}.

These points are smooth. Indeed, the Jacobian matrix of its two
defining equations, in the coordinates $T,U,V$, is
\[
 \begin{pmatrix}
  -f'(T)&2U&0\\
  -g'(T)&0&2V
 \end{pmatrix},
\]
and the last two columns have nonzero determinant $4UV$ at each
of the four points. Normalization is an isomorphism at a smooth
point of a curve, so each gives a unique rational point of $C$.
Different $x$ give disjoint fibers of $\pi$. Therefore every finite
set of $h$ solutions of \eqref{eq:four-square-conditions} gives
$4h$ distinct points of $C(\mathbb Q)$. The curve is smooth,
projective, geometrically integral, defined over $\mathbb Q$, and
of genus two by the lemma. Theorem~\ref{thm:uniform-mordell-two}
applies and gives $4h\le B_2$. There are consequently at most
$\lfloor B_2/4\rfloor=M$ solutions.

If a Diophantine graph contained a $K_{4,M+1}$, the four labels on
its first side would have the $M+1$ labels on its second side as
common neighbors. This contradicts the bound just proved; additional
edges within either side do not affect the argument.
\end{proof}

\subsection{Counting edges}
For completeness, we give the elementary K\H{o}v\'ari--S\'os--Tur\'an
counting argument \cite{KST}, keeping track of the constant supplied
by \eqref{eq:common-neighbor-constant}.

\begin{theorem}\label{thm:edge-upper}
For every finite set $V$ of $n\ge1$ distinct positive integers,
\begin{equation}\label{eq:edge-upper}
 e(D(V))\le \frac{M^{1/4}}{2}\,n^{7/4}+\frac32 n,
\end{equation}
where $M$ is the absolute integer in
\eqref{eq:common-neighbor-constant}. In particular,
$F(n)=O(n^{7/4})=o(n^2)$ as $n\longrightarrow\infty$.
\end{theorem}

\begin{proof}
Write $G=D(V)$. For $v\in V$, let $N_G(v)$ be its set of neighbors
and let $d_v=|N_G(v)|$ be its degree. Count pairs $(v,S)$ with
$v\in V$ and $S$ a four-element subset of $N_G(v)$. Counting first
by $v$ and then by $S$ gives
\begin{equation}\label{eq:four-neighbor-count}
 \sum_{v\in V}\binom{d_v}{4}
 =\sum_{\substack{S\subseteq V\\|S|=4}}
       \left|\bigcap_{s\in S}N_G(s)\right|
 \le M\binom n4,
\end{equation}
by Corollary~\ref{cor:four-common-neighbors}. Binomial coefficients
are taken to be zero when their upper nonnegative integer argument
is smaller than four.

Put $y_v=\max\{d_v-3,0\}$. If $d_v\ge4$, each factor in
$d_v(d_v-1)(d_v-2)(d_v-3)$ is at least $d_v-3$, while if $d_v<4$
both $y_v$ and $\binom{d_v}{4}$ vanish. Thus
\[
 y_v^4\le24\binom{d_v}{4},\qquad
 \sum_{v\in V}y_v^4\le24M\binom n4\le Mn^4.
\]
Since $d_v\le3+y_v$, the degree-sum identity and H\"older's
inequality now give
\begin{align*}
 2e(G)=\sum_{v\in V}d_v
 &\le3n+\sum_{v\in V}y_v\\
 &\le3n+n^{3/4}\left(\sum_{v\in V}y_v^4\right)^{1/4}\\
 &\le3n+M^{1/4}n^{7/4}.
\end{align*}
Dividing by two proves \eqref{eq:edge-upper}. Its constants do not
depend on the labels in $V$, so it also bounds their maximum $F(n)$.
Finally, $n^{7/4}/n^2=n^{-1/4}\longrightarrow0$, proving the last
assertion.
\end{proof}

\section*{Acknowledgment}
Lajos Hajdu was supported in part by the HUN-REN Hungarian Research
Network and the NKFIH grants 128088 and 130909.
Andr\'as Pongr\'acz was supported by the NRDI grant KKP~138270.

\end{document}